\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\newcommand{\proofat}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}

\title[Simple prime divisors of equal powers]{Simple prime divisors of equal powers\\ and short orders in powerful sums}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\dedicatory{Research manuscript}
\date{December 23, 2026}
\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Simple prime divisors of equal powers and short orders in powerful sums},pdfsubject={Height estimates and exact finite computations}}

\allowdisplaybreaks[2]
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}

\begin{document}
\begin{abstract}
Let $a>b\ge1$ be coprime integers. We ask whether each of
$a^m+b^m$ and $a^m-b^m$ has a prime divisor of multiplicity one
for every $m\ge5$. At $m=5$ we use two degree-$24$ covers, the elliptic
parametrization of the square cyclotomic factor, two congruence
searches and a signed sieve for $a<2^{24}$. For $m\ge6$ a dihedral height
estimate reduces the question to a finite range that we check
directly. Both arguments use the unrestricted-weight theorem
of OpenAI for nonrational marks and exact finite tests.
For $4\le r\le s$ with $r+s\ge10$, two results for full integers
and the equal-power theorem leave only $(4,7)$ and $(4,6)$ to
consider, subject to the comparison, local and finite inputs of
the respective results. The exclusion at seven and a separate
orientation lemma at six then leave only the positive difference
$a^4-b^6$ with odd coprime bases. A powerful difference of this
form would have an odd prime divisor of multiplicity two.
Independently of the height estimates,
two-isogeny descent gives restrictions on the squarefree parts of
sums and differences of cubes and sixth powers. A local determinant
test detects the divisibility of $v_p(N)$ by $p$ and gives an
exclusion for integral logarithmic arithmetic derivatives by a
second application of the cyclic spectral inequality.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For a prime $p$, $v_p$ denotes additive order normalized by
$v_p(p)=1$, with $v_p(0)=+\infty$. Write $p^e\parallel N$ for
$v_p(N)=e$. We use natural logarithms unless the base is specified,
and $t_+=\max(t,0)$.
For a positive integer $N$ define its simple part and minimum order by
\[
 \operatorname{sp}(N)=\prod_{v_p(N)=1}p,\qquad
 \mu(N)=\min_{p\mid N}v_p(N),\qquad \mu(1)=+\infty .
\]
The empty product is one. An integer is $k$-full if $\mu(N)\ge k$.
Thus $\operatorname{sp}(N)=1$ characterizes powerful integers, those
that are $2$-full. A primitive weak sum with thresholds
$(2,k,\ell)$ consists of coprime $k$-full $A$ and $\ell$-full $C$
whose sum or positive absolute difference $J$ is powerful. All three
entries are positive, and any two are coprime.

Can a sum or difference of two coprime fifth powers be powerful?
The positive-base sum occurs in
\href{https://mathoverflow.net/questions/151126}{MathOverflow question 151126}.
At exponent four, both signs admit examples. The first identity
in Section~\ref{fifth:large} was studied by Elkies and Goel
\cite{eg}. The second appears in \cite[Proposition~5.4]{w15:simple}.
In that preprint the author proves the assertion for both signs
when $m\ge11$ and reports an unconditional finite verification
for $m\ge5$ and $a^m\le 2^{105}$ \cite[Theorems~B(b) and V(a)]{w15:simple}.
Theorem~V(b) there also gives a conditional argument at all heights
under a proposed truncated-radical inequality.
For $m\ge140$ Ercan \cite[Theorem~5]{ercan} gives the stronger
quantitative conclusion
\[
 \prod_{\substack{p\parallel a^m\pm b^m\\p\nmid6ab(a^2-b^2)}}p
 \ \ge\ a^{m/2000}
\]
for coprime integers $a>b\ge1$. The main question here is how far the spectral
estimates take us for $5\le m\le10$. At five the signed sieve
reaches $a^5<2^{120}$. From six onwards our direct check stays
within the earlier finite range and covers the uniform bound
needed for the dihedral argument.

Two distinctions determine the scope of the results.
An odd order can be
three, whereas a simple order must equal one. Likewise, a five-full
integer such as $64$ need not be a fifth power.

\subsection{Main results}
The fifth-power proof first applies a dihedral estimate to
exclude a rational mark on one of the two covers. Its only
other global inputs are the absolute spectral comparison and
the quadratic case of Liu's cyclotomic classification.
For mixed powers, the minimum orders of the two inputs let us
choose the arithmetic exclusion separately for each exponent pair.

\begin{introtheorem}[Equal powers]\label{fronta}
Using \cite[Theorem~3.3]{ASH9}, the square case at five of
\cite[Theorem~1.1 and Section~7]{pw:liu} and the finite tests below,
for coprime integers $a>b\ge1$ and every $m\ge5$ one has
\[
 \operatorname{sp}(a^m+b^m)>1,\qquad
 \operatorname{sp}(a^m-b^m)>1 .
\]
The elliptic input is used only at $m=5$.
Without height estimates, the finite ranges used here are $a<2^{24}$
for $m=5$ and $a^m<2^{67}$ for $m\ge6$. Both finite tests have been run separately from the analytic estimates.
\proofat{fifth:large}
\end{introtheorem}

When the exponent is prime, Corollary~\ref{pw:orders} gives
the precise order of a simple divisor under a condition on
the linear factor. For unequal exponents it matters which power is larger.
Even for $r\le s$ there is no prescribed order on $a^r,b^s$.
The next statement treats both directions of subtraction.

\begin{introcorollary}[Mixed powers]\label{frontb}
Let $a,b$ be coprime positive integers and let $4\le r\le s$
be integers with $r+s\ge10$. Use the inputs of any one applicable
case of Lemma~\ref{hyp:m}. The two pairs outside that lemma
have separate requirements. For $(4,7)$ use only the
corresponding part of \cite[Theorem~B]{reflection} with its
inputs. For $(4,6)$ use the inputs of
\cite[Lemma~2.2, Orientation for exact powers]{reflection},
together with \cite[Theorem~4.1]{zelator12} and
\cite[Corollary~7.3]{Beal9} for the output.
Then $\operatorname{sp}(a^r+b^s)>1$. If $J=|a^r-b^s|>0$
is powerful, then
\[
 (r,s)=(4,6),\qquad J=a^4-b^6>0,\qquad 2\nmid ab.
\]
Moreover $J$ is nonsquare and $v_p(J)=2$ for some odd prime
$p$. In particular $J$ is not cube-full. Neither positive
signed value can be a perfect power of exponent at least two.
This last assertion also follows from
\cite[Theorem~1.4]{Hotta9} independently of the mixed exclusions.
\proofat{mixed}
\end{introcorollary}

A different conclusion at six is available without the height
hypotheses. Descent detects an odd multiplicity on a cyclotomic
factor and also fixes a congruence class for its prime.

\begin{introtheorem}[Odd valuations at six]\label{frontc}
For distinct coprime positive $u,v$, without height comparisons or
large searches, there are primes $p,q$ with
\[
 \begin{aligned}
 p&\equiv1\pmod{12}, & v_p(u^6+v^6)&\equiv1\pmod 2,\\
 q&\equiv1\pmod3, & v_q(|u^6-v^6|)&\equiv1\pmod 2 .
 \end{aligned}
\]
\proofat{six:sec}
\end{introtheorem}

The dihedral proof at six depends on the orders of individual
prime powers. This lets us admit smaller orders when division by
the corresponding prime costs no logarithmic derivative.

\begin{introtheorem}[Orders divisible by their primes]\label{frontd}
With the same dihedral comparison and the enlarged finite test
of Lemma~\ref{r5:common}, let $A,C$ be coprime positive integers
satisfying
\[
 p^e\parallel AC,\ e>0\quad\Longrightarrow\quad e\ge6\ \text{or}\ p\mid e.
\]
Then
\[
 J\in\{A+C,|A-C|\},\ J>0\quad\Longrightarrow\quad
 \operatorname{sp}(J)>1 .
\]
In particular this holds when both logarithmic arithmetic derivatives
$\partial A/A,\partial C/C$ are integral, where
$\partial N=N\sum_{p\mid N}v_p(N)/p$.
\proofat{extra:six}
\end{introtheorem}

The condition $p\mid v_p(N)$ can be tested in a two-dimensional
space of truncated series. Keeping additional coefficients gives
an exact higher-order version of the same test.

Fix $N\in\Q^\times$, a prime $p$ and an integer $b\ge1$.
To specify the defect, put $n=b+1$ and use the columns $v_i$ of
multiplication by $\prod_{\ell\ {\rm prime}}(1+T/\ell)^{v_\ell(N)}$
on $\Q[T]/(T^n)$ in increasing powers of $T$. For nonempty subsets
$I$ of the columns, set
$d_I=\|\bigwedge_{i\in I}v_i\|_p/\prod_{i\in I}\|v_i\|_p$
using maximum norms. Take nonnegative $z_I$ with
$\sum_{I\ni i}z_I=1/n$ and put $u_j=\sum_{|I|\ge j}z_I$.
The defect, with $0\log0=0$, is
\[
 \mathcal D_{p,b}(N)=\log n-\max_z
 \left(-\sum_{j=1}^n u_j\log u_j+\sum_I z_I\log d_I\right).
\]

\begin{introproposition}[A local test at every depth]\label{fronte}
For $N\in\Q^\times$, an integer $b\ge1$ and a prime $p$, the
normalized exterior defect of truncated multiplication at the
uniform mean, defined in Section~\ref{cb16:sec}, satisfies
\[
 \mathcal D_{p,b}(N)=0\quad\Longleftrightarrow\quad
 v_p(v_p(N))\ge\max_{1\le i\le b}(i+v_p(i)),
 \qquad v_p(0)=+\infty .
\]
This equivalence is unconditional.
\proofat{cb16:sec}
\end{introproposition}

Only the first coefficient is needed for the following alternative
proof. Here the global comparison is cyclic, and the search at the
end is over products of prime powers $p^p$.

\begin{introtheorem}[A cyclic alternative]\label{frontf}
For coprime integers $A>C\ge1$ with
$A\mid\partial A$, suppose either $C\mid\partial C$ or
$\gcd(A,6)=1$ and every $p^e\parallel C$ with $e>0$ satisfies
$e\ge6$ or $p\mid e$. Then the cyclic comparison of
Proposition~\ref{hyp:c} and the finite check of
Section~\ref{cb16:extra} give
\[
 \operatorname{sp}(A+C)>1,\qquad \operatorname{sp}(A-C)>1.
\]
\proofat{cb16:extra}
\end{introtheorem}

The conclusion also follows directly from Theorem~\ref{frontd}.
Indeed $N\mid\partial N$ is equivalent to $p\mid v_p(N)$ for
each $p\mid N$, as only the summand at $p$ can have a denominator
divisible by $p$. The cyclic proof is independent of the dihedral one.

\section{Notation, comparisons and hypotheses}\label{inputs}
We write $\log_2$ for the binary logarithm.
Finite decimals in inequalities denote rational numbers. For any
statement $P$ write $[P]$ for its indicator.
The letters $x,y$ denote signed fifth-power bases in the first
argument and local coordinates in the last argument. Heights and
order parameters are local to the section in which they occur.
In particular $q$ in the fifth-power argument is a squarefree
integer, while $q>1$ in the cyclic comparison is a real parameter.
We reserve $\partial N$ for the arithmetic derivative and
$\partial_{\rm W}$ for first coefficients of local Witt lifts.
The first proposition states the reduction needed for the
cyclotomic search. Its proof uses two readings of a sextic
and a separate test of the smallest squarefree parts.

\begin{prop}[Fifth powers]\label{hyp:f}
Let $x>|y|>0$ be coprime integers and put $J=x^5+y^5$,
$h=5\log_2 x$. Let $q$ be the squarefree part of $J/(x+y)$
after removing its possible factor five. Suppose $J$ is powerful.
Using \cite[Theorem~3.3]{ASH9}, the quadratic case
\cite[Theorem~1.1]{pw:liu} and the finite tests of
Section~\ref{integrated:bridge}, one has $h<135$.
Moreover, the estimates \eqref{pw:forward} and \eqref{pw:reverse}
hold in their respective ranges. The proof of $h<135$ uses
neither the progression search for $q\ge211$ nor the signed
test at $x<2^{24}$.
\proofat{integrated:bridge}
\end{prop}

For higher exponents one comparison suffices. Its local
formulas also determine the normalization used at five.

\begin{prop}[Dihedral comparison]\label{hyp:d}
For the fibre \eqref{dh:fibre} suppose every mark $P_U$ is
nonrational. With the profile, metric and finitely supported
weights of Section~\ref{dh:sec}, the comparison \eqref{dh:ash}
holds, including the isolated and joint readings described there.
The external input is \cite[Lemmas~2.2, 2.4 and Theorem~3.3]{ASH9}.
\proofat{dh:sec}
\end{prop}

Two mechanisms apply to mixed powers. A common divisor of the
exponents lets us change the bases. A lower bound on each prime
order instead lets us use a theorem about full integers. The
second argument only requires the result at the indicated pair
of thresholds.

\begin{lem}[Reduction to two exponent pairs]\label{hyp:m}
Let $a,b$ be coprime positive integers and $4\le r\le s$
integers with $r+s\ge10$. Each of the following cases implies
\[
 J\in\{a^r+b^s,|a^r-b^s|\},\quad J>0
 \quad\Longrightarrow\quad \operatorname{sp}(J)>1
\]
under the inputs specified in that case alone.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\gcd(r,s)\ge5$. Use Theorem~\ref{fronta} at the common
divisor. In particular $(5,5)$ needs only the result at five.
\item $r\ge4$, $s\ge8$. Use the rational comparison and local rules of
\cite[Theorem~8.2]{reflection}, including its six-full height
comparison. The two searches at eight cover all parities and
the lower box for five against six excludes the rational-mark
exception.
\item $r\ge5$, $s\ge6$. Use the rational comparison and local rules of
\cite[Theorems~13.5 and~14.7]{reflection}. When $b^s>a^r$,
also use its relative comparison over $\Q(\sqrt5)$.
\end{enumerate}
The only exponent pairs left outside all three cases are
$(4,6)$ and $(4,7)$.
\end{lem}
\begin{proof}
Put $A=a^r$ and $C=b^s$. These are coprime. If $A=C$ then
$A=C=1$ and the only positive output is two. Otherwise, for
$d=\gcd(r,s)\ge5$ write $A=(a^{r/d})^d$ and $C=(b^{s/d})^d$.
Order the new bases by size and apply Theorem~\ref{fronta}.

For the other two cases observe that
\[
 \mu(A)=r\mu(a)\ge r,\qquad \mu(C)=s\mu(b)\ge s
\]
with the convention at one. The cited results apply in either
orientation, at thresholds $(4,8)$ in case \textup{(ii)} and
$(5,6)$ in case \textup{(iii)}. Each gives a prime of order one
in either positive output. Finally, $s=5$ forces $r=5$,
and for $6\le s\le7$ only $r=4$ escapes case \textup{(iii)}.
\end{proof}

Cases \textup{(ii)} and \textup{(iii)} use separate parts of
\cite[Theorem~B]{reflection}. Their finite tests have been
recomputed on the indicated domains. The mixed-power corollary
of \cite{reflection} uses Theorem~\ref{fronta} in the other
direction. At five the proof of Theorem~\ref{fronta} uses the
independent six-full test of Lemma~\ref{lem:r5box} to exclude
rational marks. Neither mixed-power corollary enters that test.
The next comparison concerns a different set of marks.

\begin{prop}[Cyclic comparison]\label{hyp:c}
For the signed square roots and the two ratios of
Section~\ref{cyclic:frame}, the inequality
\eqref{eq:cyclic-global} holds for every $q>1$ and every
finitely supported family of normalized gains passing the cap
and local tests there. These tests allow both the ordinary
constructors of \cite{w15:oai} and the direct flag witnesses
used for the sharper coefficients.
\proofat{cyclic:frame}
\end{prop}

\section{Proof strategy and dependencies}
The signed fifth-power search works only after the linear factor
has been restricted. Above exponent five the valuations of both
inputs are large enough to use a single height estimate. The two
routes meet at Theorem~\ref{fronta}. The lower part of the
diagram records the separate alternatives for mixed powers.
Each exponent pair uses just one applicable route.

\tikzset{nodebox/.style={draw=black!70,rounded corners=1.5pt,align=center,text width=6.3cm,minimum height=1.03cm,inner sep=3pt},
 main/.style={nodebox,fill=black!5,very thick},
 ext/.style={nodebox,dashed,draw=citeblue},
 cond/.style={nodebox,dashed,draw=BrickRed,fill=BrickRed!3},
 arr/.style={-{Stealth[length=1.8mm]},semithick,draw=black!75}}
\begin{center}
\begin{tikzpicture}[font=\small]
\node[ext] (a) at (-3.65,0) {Proposition~\ref{hyp:f} from \cite{ASH9,pw:liu}\\and the small-part tests};
\node[nodebox] (b) at (-3.65,-1.65) {Lemma~\ref{integrated:factor}, progressions\\and the signed test};
\node[ext] (c) at (3.65,0) {Proposition~\ref{hyp:d} from \cite{ASH9}\\and Lemma~\ref{hot19:pair}};
\node[nodebox] (d) at (3.65,-1.65) {Proposition~\ref{dh:prop}, Theorem~\ref{dh:height}\\and the $67$-bit test};
\node[main] (e) at (0,-3.42) {Theorem~\ref{fronta} for $m=5$ and $m\ge6$};
\node[cond] (u) at (-3.65,-5.08) {Full-integer inputs in \cite{reflection}\\at $(4,8)$ or $(5,6)$};
\node[nodebox] (f) at (3.65,-5.08) {Lemma~\ref{hyp:m}\\three alternatives};
\node[cond] (v) at (-3.65,-6.80) {Remaining inputs in \cite{reflection}\\at $(4,7)$ or $(4,6)$};
\node[main] (g) at (3.65,-6.80) {Corollary~\ref{frontb}\\one residual direction};
\draw[arr](a)--(b);\draw[arr](c)--(d);
\draw[arr](b)--(e);\draw[arr](d)--(e);
\draw[arr](d.north west)--(a.south east);
\draw[arr](e)--(f);\draw[arr](u)--(f);
\draw[arr](f)--(g);\draw[arr](v)--(g);
\end{tikzpicture}
\end{center}

The following deductions complement the equal-power result.
The descent in Lemma~\ref{glob18:descent} also gives an independent
test for cube pairs in Corollary~\ref{glob18:cubes}.
The two routes to divisible orders have different premises. The
cyclic one needs stronger conditions on the input support, but
uses smaller finite sets.

\begin{center}
\begin{tikzpicture}[font=\small]
\node[ext] (a) at (-3.65,0) {Two-isogeny descent\\and Nagell--Lutz \cite{glob18:st}};
\node[nodebox] (b) at (-3.65,-1.6) {Lemma~\ref{glob18:descent} and\\Proposition~\ref{glob18:six}};
\node[main] (c) at (-3.65,-3.2) {Theorem~\ref{frontc}\\a prime of odd order};
\node[ext] (d) at (3.65,0) {Proposition~\ref{hyp:d}, Theorem~\ref{dh:height}\\and Lemma~\ref{lem:r5box} with extended tests};
\node[nodebox] (e) at (3.65,-1.6) {Theorems~\ref{r5:six} and~\ref{r5:bsix}\\four short orders};
\node[main] (f) at (3.65,-3.2) {Theorem~\ref{frontd}\\symmetric exclusion};
\node[main] (g) at (-3.65,-5) {Theorem~\ref{cb16:cut} proves\\Proposition~\ref{fronte}};
\node[ext] (h) at (3.65,-5) {Proposition~\ref{hyp:c} and the tests\\of Section~\ref{cb16:extra}};
\node[nodebox] (i) at (-3.65,-6.7) {Lemma~\ref{cb16:jet}, Theorem~\ref{cb16:local}\\and Corollary~\ref{cb16:tame}};
\node[main] (j) at (3.65,-6.7) {Theorem~\ref{cb16:derivative} proves\\Theorem~\ref{frontf}};
\draw[arr](a)--(b);\draw[arr](b)--(c);\draw[arr](d)--(e);\draw[arr](e)--(f);
\draw[arr](g)--(i);\draw[arr](h)--(j);\draw[arr](i)--(j);
\draw[arr](h.south west)--(i.north east);
\end{tikzpicture}
\end{center}
\noindent\small Heavy borders mark introductory results. Thin borders
mark intermediate arguments. Dashed blue borders mark applications of external
theorems and dashed red borders identify the arithmetic inputs
for the indicated cases. The final assertion about the output
at $(4,6)$ also uses \cite{zelator12,Beal9}. Arrows point to
consequences. Lemma~\ref{cb16:table} and Theorem~\ref{cb16:local}
also imply Corollary~\ref{cb16:even}. Proposition~\ref{glob18:wild}
and Corollary~\ref{glob18:opt} refine the latter local calculation
independently of Theorem~\ref{frontf}.\normalsize

\section{A finite test for both signs at exponent five}\label{integrated:fifth}

The linear factor limits the number of second bases that must be
considered. We use the same test for the full range and two control
ranges. Fix $B\in\{7,8,24\}$. Let $N=2^B$ and $0<|y|<x<N$. Put
\[
 d=x+y,\qquad D=x^4-x^3y+x^2y^2-xy^3+y^4,\qquad
 W=D/5^{[5\mid d]}.
\]
For a primitive pair, $D\equiv5x^4\pmod d$ and $x$ is a unit
modulo $d$. If $5\mid d$, expansion at $y=d-x$ gives
$D\equiv5x^4\pmod{25}$, so $v_5(D)=1$. Otherwise
$D\equiv d^4\not\equiv0\pmod5$. Thus $(d,W)=1$ and $5\nmid W$.
Every prime $p\mid W$ is prime to $xy$ and the order of $-x/y$
modulo $p$ is exactly five. Consequently $p\equiv1\pmod5$.

\begin{lem}\label{integrated:factor}
For a primitive pair the positive integer $x^5+y^5$ is powerful if and only if $W$
is powerful and $d$ is powerful away from five. In that case
\[
 d=f a^2 b^3,\quad f\in\{1,5\},\qquad
 W=s^2t^3,\quad p\mid st\Longrightarrow p\equiv1\pmod5 .
\]
\end{lem}
\begin{proof}
The two factors $d$ and $D$ have disjoint support except for
five. At five their product has order either zero or at least two.
For each remaining positive exponent, put one cube aside if the
order is odd and split the rest into a square. A single factor
five on $d$ can be assigned to $f$ if its order is one.
This proves both directions.
\end{proof}

Generate and deduplicate the values of $d$ with $1\le d<2N-1$
by the displayed representation. Since $2N\le 2^{25}$, $b<512$
suffices. The exact search interval for $x$ is
\[
       1+\lfloor d/2\rfloor\le x<N,\qquad x\ne d .
\]
The signed second input is recovered as $y=d-x$. In particular
a single pass covers both signs and both orders after normalization.
The omissions for common factors $2,3,5$ are safe before the full
coprimality check. Put $r=x(x-d)$, which can have either sign.
Expansion gives the particularly useful formula
\[
 W=\begin{cases}
 d^4+5r(r+d^2),&5\nmid d,\\
 d^2(d^2/5)+r(r+d^2),&5\mid d .
 \end{cases}
\]
Even in the second case no division of a multiword value is needed.
The second factor $r+d^2$ is positive, since $r\ge-d^2/4$.
Each product is formed in two unsigned limbs of 64 bits, with
explicit carry or borrow. Both operands fit in one limb since
$d<2^{25}$, $|r|<2^{48}$ and $r+d^2<2^{51}$.

\subsection{A necessary character test followed by exact roots}
To avoid factoring each quartic, we bound the smaller of its two
putative factors. If $W=s^2t^3$ then
$\min(s,t)^5\le W<5N^4\le5\cdot 2^{96}<L^5$ with $L=2^{20}$.
List all integers in $[1,L)$
supported on primes $1$ modulo five, including one. This can be
done by striking the multiples of every prime outside this class.
The common list has $29048$ entries.

For the small $t$ alternative, at each test prime $p$ compare
$W^{(p-1)/2}$ and $t^{(p-1)/2}$ modulo $p$. For small $s$ compare
$W^{(p-1)/3}$ and $(s^2)^{(p-1)/3}$ at $p\equiv1\bmod3$.
All test primes are odd, at most $127$, and outside the classes
$0,1$ modulo five, so all arguments are units on primitive pairs.
The equalities follow by raising $W=s^2t^3$ to these powers.
We use the $22$ eligible quadratic primes below $127$ and
the $12$ eligible cubic primes through $127$, in increasing order.

Sort the lists by their vectors of character values. In each
matching block require divisibility by the proposed small factor.
A necessary hit is retained if either block passes. On the host
recompute the gcd and $W$ from the original powers. In the first
block check exact division by $t^3$ and an exact square root.
In the second check exact division by $s^2$ and an exact cube root.
Integer square root and integer bisection are sufficient. A
passing primitive pair would contradict the reported exclusion.
No factorization heuristic enters the decision.

\subsection{Execution and boundary checks}
To check coverage before arithmetic filtering, we count each
interval independently. For every $d$ in the generated list its
contribution is $N-1-\lfloor d/2\rfloor-[d<N]$. The two test
ranges overlap the full one.
\[
\begin{array}{r|r|r|r|r|r}
 B&\#d&\text{positions}&\text{returned}&\text{coprime}&
 \text{powerful}\\\hline
7&34&2649&243&237&0\\
8&49&8019&303&262&0\\
24&16091&179066769394&891652&757618&0
\end{array}
\]
The full count splits as $53137684274$ positions with $y>0$
and $125929085120$ with $y<0$. The independent count generates
$d$ by increasing primes, permitting every positive exponent at
five and every exponent at least two elsewhere.

We regenerated the support using the CUDA wheel and compared
the whole prime array through $2^{20}$ with a CPU sieve.
Direct trial division of the signed sums on both small boxes
gave the same empty final list. At $B=24$ the host retained
$757618$ primitive candidates. We reconstructed their
quotients $W$ by exact division of the original signed powers
and checked both root conditions. None passed. The new run
uses groups of at most $96$ values of $d$. Thus fewer than
$96\cdot2^{24}<2^{31}$ threads can report a hit in one group.
The two-million-entry buffer and the arithmetic error counter
were checked after every group. This also covers the $B=23$
box by inclusion.
This proves the finite assertion of Theorem~\ref{fronta} subject to correctness
of the elementary computation.

\section{A dihedral comparison with two poles of order six}\label{dh:sec}

When both high entries may have prime orders as low as six, a
single pole of order twelve can cost a positive fraction of the
height. Splitting this pole into two poles of order six removes
that cost. The price is paid on the measured branches. The order
of contact there is halved, and the estimate must therefore work
with the parameter three. We use the dihedral parametrization
underlying the cyclic frame of \cite{glob18:beal,w15:oai},
the order profiles and row metric following \cite{Hotta9,prior17:delise},
and the absolute height comparison of OpenAI
\cite[Theorem 3.3]{ASH9}. The latter is an external input to this
section. The ensuing bounds use its joint local volume, including
the two successive measurements used in Lemma~\ref{hot19:pair}.

\subsection{The fibre and its cost at infinity}

The six targets occur in pairs over the parameter zero, so their
multiplicities can be read from a quadratic equation. For
coprime positive integers $A,C$, let $Y=\pm A$,
$y=Y/C$ and $J=|C-Y|>0$. Put
\begin{equation}\label{dh:fibre}
 T=U^6,\quad F(U)=C(T-1)^2+4YT,\quad
 y=-\frac{(T-1)^2}{4T},\qquad 1-y=\frac{(T+1)^2}{4T}.
\end{equation}
The polynomial has twelve distinct nonzero roots. In fact the
quadratic discriminant in $T$ is $16Y(Y-C)$ and the roots
$T_1,T_2$ have product one. We use a primitive cube root $\zeta$ and the row
$P_U=[1-U:\zeta-\zeta^2 U]$ and the six rational targets $P_\omega$
for $\omega^6=1$. None of the marks
equals a target. If $P_U$ is rational, inversion of this fractional
linear change gives $U\in\Q(\zeta)$. Conjugation sends $P_U$
to $P_{1/\overline U}$, hence $|U|=1$ and
$y=(2-T-T^{-1})/4\in[0,1]$. In particular, \emph{all} marks
are nonrational when $A>C$, for either sign.

The paired measurements on the related degree $24$ cover
follow the earlier work of Hotta and DeLise cited above.
For the unit-gap question, DeLise \cite{prior17:delise} and
justin \cite{prior17:justin} give the conditional classification
of a cube-full integer and a powerful neighbour, the latter using
a different degree $48$ cover. The present estimate concerns a
variable powerful output between two highly full inputs.

\subsection{Metric, local scores and scalar cost}
The choice of metric makes the two coordinate rows orthogonal.
It determines both the cost at infinity and the charges attached
to the six rational targets. Fix a common finite Galois field containing the roots and $\zeta$.
Denote the field by $E$. At $v\mid p$ use $\nu(p)=1$ and $n_v=[E_v:\mathbb Q_p]/[E:\mathbb Q]$.
Use the metric with Gram matrix
$2\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)/\sqrt3$
of determinant one. Choose a real matrix of determinant one whose product with its transpose is this Gram matrix, for example its positive square root. The rows $(1,\zeta)$ and $(1,\zeta^2)$
are orthogonal, of squared norm $\sqrt3$. At the six roots of unity
$\omega^6=1$ the targets $P_\omega$ are rational, with three primitive
rows of each height
\[
 S_0=\tfrac12\log2-\tfrac14\log3,\qquad S_1=S_0+\tfrac12\log3
\]
according as $\omega^3=1,-1$. The corresponding triples of rows, up to sign, are
\[
 (0,1),\ (1,-1),\ (1,0)\qquad\text{and}\qquad (2,-1),\ (1,1),\ (1,-2).
\]
Both heights are positive, so the charge cap in the cited theorem
does not change them. The minimum of the two local valuations of
the marked row is $\min(0,\nu U)+\delta_v(U)$, where
$\delta_v(U)=\min(1/2,\nu(1-U))$ if $p=3$ and $U$ is integral
and is zero otherwise. This follows by subtracting $\zeta^2$ times
the first entry from the second.

For $1<a<b<L<5$ take the measurement order
$o(z)=\mathbf1_{[1,L)}(z)+\mathbf1_{[a,b)}(z)$ and put
\[
 R=1-1/L+1/a-1/b,\qquad \lambda=(1/a-1/b)/R.
\]
The measure is $dz/z^2$. At each place and mark choose a primitive
rational target row, complete it to a unimodular basis and use
a weight $w\log p$, $w\ge0$. We use only finitely many positive
weights. Write $D_v^0$ for the joint pivot integral before
subtracting scalar contacts, and put
\[
 H_v(U)=\delta_v(U)+\frac{D_v^0}{R\log p}-\frac{w S}{R},
\]
where $S$ is the target height.

Use the conventions of \cite[Section 2]{ASH9}.
In $W(\mathcal O_{\mathbb C_p^\flat})$ put $\theta_s=\theta\varphi^s$
for Fontaine evaluation after Witt Frobenius, and
$\xi=p-\langle p\rangle$ for a generator of $\ker\theta$.
Brackets denote Teichm\"uller representatives from compatible roots.
For algebraic integral $t$, let $\widetilde t$ be the algebraic lift
modulo $\xi^2$ after inverting $p$, and set
$\partial_{\rm W} t=\theta((\widetilde t-\langle t\rangle)/\xi)$.
For $t\ne0$ write $\mathcal L(t)=\partial_{\rm W} t/t$, allowing ratios
by multiplicative extension. Brackets of the same nonzero element
differ by a unit with evaluation one. Thus $\mathcal L$ is well-defined
modulo integral errors, and satisfies the logarithmic product rule
there. For integral arguments the ordinary rules for sums and products
hold modulo integral errors by lifting the relation and subtracting the
bracket relation, whose error belongs to $\xi W(\mathcal O_{\mathbb C_p^\flat})$.
This also treats division by units. Unramified integers have integral
first coefficients by differentiating their separable residue equations
and expanding in an integral unramified basis. In a tame field of
ramification index $e$ the bounds for integral $t\ne0$ are
\[
 \nu(\mathcal L(t))\ge-1,\qquad
 \nu(\partial_{\rm W} t)\ge\max\{\nu(t)-1,1/e-1\}.
\]
Indeed, after unramified enlargement expand in powers of $p^{1/e}$.
The logarithmic coefficient of this uniformizer has valuation at
least $-1$ since $e$ is a unit. This gives the second lower bound
$1/e-1$ in the expansion. Factoring out the uniformizer power
gives the logarithmic bound and hence $\nu(t)-1$.

For order one or two and coordinate
$t$ in this basis with $\nu(t)\ge c\ge0$ and $\nu(\partial_{\rm W} t)\ge d$,
$d\le c$, the isolated lower bounds in units of $\log p$ at $x=wz$ are
\[
 I_1(x;c,d)=\min(x/2,c-x/2),\qquad I_2(x;c,d)=\min(x,d,2c-x).
\]
These are the bounds of \cite[Lemma~2.4]{ASH9}, after
division by $\log p$. Indeed both the frequency times the weight
and the two valuation bounds in that lemma are scaled by
$\log p$ in its convention. The isolated functions are homogeneous
of degree one in these three arguments.
Integrating the corresponding bounds gives a lower bound on
$D_v^0/\log p$, since imposing more kernels restricts the possible
outputs. At zero weight this contributes at least $-\lambda(-d)_+$
after division by $R$.

Write $f(x)=x\log x$ with $f(0)=0$ and use the intervals in
reciprocal frequency with their orders
\[
 (l,h,i)\in\{(1/L,1/b,1),(1/b,1/a,2),(1/a,1,1)\}.
\]
For a second interval use $(r,t,j)$. With
$\gamma$ Euler's constant and
$\Gamma=\gamma+\log(2\pi)$ the upper cost $2R\Phi$ equals
\begin{align*}
 &\sum \tfrac{i^2}{2}\big[f(h)-f(l)-f(h-l)-(h-l)\Gamma\big]\\
 &-\sum_{h\le r}\tfrac{ij}{2}
   \big[f(t-l)-f(r-l)-f(t-h)+f(r-h)\big]\\
 &+\sum \tfrac{ij}{4}
   \big[f(h+t)-f(h+r)-f(l+t)+f(l+r)\big]\\
 &+\sum ij\sum_{p^e\le L,\ e\ge1}\log p\,
      \big[\min(h,t/p^e)-\max(l,r/p^e)\big]_+ .
\end{align*}
The last two sums run over ordered pairs. These expressions follow
from the scalar contact and archimedean formulas of
\cite[Section 2.1]{ASH9} as in \cite[Section 8.3]{Hotta9}.
In reciprocal frequency the two cross kernels integrate by
$f''(x)=1/x$ at the difference and the sum. The difference term
has the minus sign because the mark is constant. The contact
integral measures the overlap with the rescaled second interval.
All contacts remain charged when we improve a pivot below.

The additional savings at two and three come from evaluating
consecutive frequencies on the same pair of inputs. We specify
how the joint layers of \cite[Section~2.2]{ASH9} enter the
proof of Proposition~\ref{hyp:d}.

Write a frequency as $p^s u$ with $1\le u<p$. The joint reading
of a zero-weight row $(1,t)$ uses common integral Witt inputs $(V,W)$.
At slot $s$, the first reading is $\theta_s V+t\theta_s W$.
In its kernel transport by $\varphi^s$ to slot zero. The second
reading is
\[
 \theta\big((\varphi^s V+\langle t\rangle\varphi^s W)/\xi\big)
   +(\partial_{\rm W} t)\theta_s W.
\]
Indeed the slot generator $\xi_s=\varphi^{-s}\xi$ is carried
to $\xi$ by $\varphi^s$, and the unique algebraic lift travels
with the same evaluation. Substituting
$\widetilde t=\langle t\rangle+\xi Z$ with $\theta Z=\partial_{\rm W} t$
in the layer of \cite[Section~2.1]{ASH9} gives the two
formulas. The first vanishing makes the displayed quotient
integral. Changes of primitive representative by a unit preserve
each pivot because earlier layers vanish. At zero weight we may
choose a rational unimodular basis with unit first coordinate
for the marked row, interchanging the coordinate axes up to sign
if necessary. Lemma~2.2 there gives a minimum on each preceding
kernel and independence of the interleaving preserving the order
at each slot. The lower bound in (2.7) there permits isolating
groups of slots while keeping the full scalar subtraction.
The mass of a pivot at slot $s$ is
$p^{-s}du/u^2$ in the unnormalized integral.

For $1<a<b<L<5$ put
\[
 Q_2=\frac{1/2-1/L+1/(2a)-1/b}{R},\qquad
 Q_3=\frac{1/3-1/(2b)-1/(2L)}{R}
\]
when
\[
 1<L/4<a<b/2<2,\qquad 1<b/3<L/3<a .
\]
Outside these inequalities set $Q_2=Q_3=0$. Either
saving can also be discarded. We retain all scalar contact charges.

\begin{lem}\label{hot19:pair}
Consider a zero-weight coordinate $t$ with
$\nu(t)\ge c\ge0$ and $\nu(\partial_{\rm W} t)\ge-D$.
At two, if $D\ge1$, the normalized joint contribution apart from
$\delta_v$ is at least $-\lambda D+Q_2$.
At three, if $c,D\ge1/2$, it is at least $-\lambda D+Q_3$.
\end{lem}
\begin{proof}
It suffices to consider profiles satisfying the two displayed
inequalities. Write $d=(-\nu(\partial_{\rm W} t))_+\le D$. In the first kernel
$\nu(\theta_s V)\ge c+\nu(\theta_s W)$, and in the second
kernel $\nu(\theta_s W)\ge d$ by integrality of the other summand.
For any integral input $Z$, reduction modulo $p$ gives
\[
 \min(1,\nu(\theta_{s+1}Z))=\min(1,p\nu(\theta_s Z)).
\]
For the two orders $11$ read the lower slot first and save
$\min(1,c)$ in upper units. For $12$ read the upper first.
The lower first pivot in upper units is then at least
$\min(1,c+d,pc+\min(1,d))=\min(1,c+d)$, while the upper
second pivot saves $D-d$. For $21$ read the lower first and
obtain $\min(1,c+pd)+p(D-d)$. Thus for $11,12,21$ the
respective savings are at least
\[
 \min(1,c),\qquad\min(1,c+D),\qquad\min(1,c+pD).
\]
For $121$ read the middle slot first, then the lower one. The
two first kernels imply $(t-t^p)\theta_1 W\equiv0\pmod p$.
Since the truncated valuation of $\theta_2 W$ is at least
that of $\theta_1 W$, the last first reading is also zero
modulo $p$, saving one further unit. Hence the total in last
units is at least $2\min(1,c+D)+1$.

It remains to consider $22$ at two with $D\ge1$.
Here we recover the two-frequency gain in
\cite[Section 12.2]{Hotta9}, derived there from OpenAI's pair
comparison, by the following elementary reading argument.
Read the lower slot in full.
Its second pivot saves at least $2(D-d)$ in upper units. In the
common kernel the second input at the lower slot has valuation
at least $d$. The first input has valuation at least $c+d$.
Reduction modulo two gives valuation at least $\min(1,2d)$
for each input at the upper slot. The first pivot there therefore
saves $\min(1,2d)$. On its kernel the second output is integral
plus a multiple of the second input by $\partial_{\rm W} t$, so this pivot
saves at least $D-(d-1)_+$. For $d\ge1$ the total is at least two.
For $d\le1$ it is at least $3-2d+\min(1,2d)\ge2$.

For $1\le u<2$ the orders at consecutive slots, separated at
$L/4,a,b/2$, are $121,12,22,21$. The savings in last-slot units
are at least $3,1,2,1$, respectively. Thus the gain before division
by $R$ is at least
\[
 \tfrac34(1-4/L)+\tfrac12(4/L-1/a)
       +(1/a-2/b)+\tfrac12(2/b-1/2)=R Q_2.
\]
For $1\le u<3$, the pairs $12,11$ occur on $[1,b/3),[b/3,L/3)$
respectively. Their savings are at least $1,1/2$ in upper units.
On the rest there is a single slot. The integrated gain is at least
$(1-3/b)/3+(3/b-3/L)/6=R Q_3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hyp:d}]
Take one mark $P_U$ at a time with the same order function
$o$ on every interval. The field $E$ is finite Galois.
The flag at each of its finite places is rational, the metric
comes from one real matrix of determinant one and only
finitely many weights are positive. Since $P_U$ is nonrational,
\cite[Theorem~3.3, (3.8)]{ASH9} applies without a stability
test. The charge cap is inactive since $S_0,S_1>0$.
Writing $C^0_p$ for (2.2) there, the resulting inequality is
\[
 \sum_{p,v\mid p} n_v\big(D_v^0-wS\log p\big)
 \le R h(P_U)+
 \tfrac12\left(C_{P_U}(o)+D_{P_U}(o)+\sum_p C^0_p(o)\right)
 \le R\big(h(P_U)+\Phi\big).
\]
Here the contact term has moved to the right once, since
$\sum_{v\mid p}n_v=1$. In (2.3) the mark is constant and in
(2.4) the sign can be bounded above by $+1$. Thus the three
terms in parentheses are bounded by exactly the expression
for $2R\Phi$ above. Divide by $R$, move the extra finite
contents to the left and sum. This gives
\begin{align}
 \sum_{p,v\mid p}n_v\log p\sum_{F(U)=0}H_v(U)
 &\le \mathcal A-\log\gcd(C,4)+3\log3+12\Phi,\label{dh:ash}\\
 \mathcal A&=\log C+3\sum_{i=1}^2\log(1+|T_i|^{1/3}).\notag
\end{align}
To evaluate the height sum, note that the leading coefficient is $C$, the content is
$\gcd(C,4Y)=\gcd(C,4)$, and every embedding permutes the roots.
At infinity each of the six roots above $T_i$ contributes
$\frac14\log3+\frac12\log(1+|T_i|^{1/3})$ to the log norm
of the displayed row. The finite contents beyond the ordinary
coordinates occur on the left in $H_v$. Equivalently one may
factor the primitive polynomial and add the metric correction
to the sum of ordinary heights. The upper bound for the
reflection in the scalar formula gives the same scalar
cost $\Phi$ for each of the twelve marks.
\end{proof}

We now impose both profile inequalities preceding Lemma~\ref{hot19:pair}
so that both joint savings are available. We keep $L<5$.

Write $M=\max(A,C)$. We have
\begin{equation}\label{dh:infty}
 \mathcal A\le\log M+6\log(21/10).
\end{equation}
To see this, put $u=\max_i|T_i|^{1/2}\ge1$. Then
$\mathcal A=\log C+6\log(u^{1/3}+u^{-1/3})$.
The roots are squares of sums of signed square roots of
$1-y$ and $-y$, whence
$u\le(\sqrt{C+A}+\sqrt A)/\sqrt C$.
The function $u^{1/3}+u^{-1/3}$ is increasing for $u\ge1$.
Since $(\sqrt{C+A}+\sqrt A)(\sqrt{C+A}-\sqrt A)=C$,
we get
\[
 \exp(\mathcal A/6)\le
 (\sqrt{C+A}+\sqrt A)^{1/3}
 +(\sqrt{C+A}-\sqrt A)^{1/3}.
\]
Both terms increase with $C$. For fixed $C$ their product
is constant and the larger increases with $A$, so the sum
also increases. Taking $C=A=M$ bounds the right side by
$M^{1/6}x$, where $x=(\sqrt2+1)^{1/3}+(\sqrt2-1)^{1/3}$.
Now $x\ge2$, $x^3-3x=2\sqrt2$ and
$((21/10)^3-3(21/10))^2>8$, proving \eqref{dh:infty}.

\subsection{The price of the halved contacts}

We give a version that retains the effect of fifth orders, so the
role of each of the two high entries can be seen separately.
Fix $h\ge5/2$ with $2h$ an integer. Require $A$ to be
$2h$-full and $C$ to be five-full. For $w_0,w_1>0$ put
\[
 g_i=\frac{\int_1^L I_{o(t)}(w_i t;1,1-1/h)\,dt/t^2-S_i w_i}{R},
 \qquad s=3(g_0+g_1),
\]
\[
 D_6(C)=\sum_{\substack{p\ge5,\ n=v_p(C)>0\\p\nmid n}}
             (6-n)_+\log p .
\]
Use $m=v_p(A),\,n=v_p(C)$ in each local formula. Set
\begin{align*}
 B_2&=
 \begin{cases}
 12\lambda-12Q_2 &m=n=0,\\
 12\lambda(1+\one_{2\nmid m}-m/(2h))_+ &m>0,\\
 (14+4\one_{n=5})\lambda-12Q_2-2 &n>0,
 \end{cases}\\
 B_3&=
 \begin{cases}
 (6+2\one_{n=5})\lambda-12Q_3 &m=0,\\
 9g_0+3g_1+12\lambda/h-3 &m>0 .
 \end{cases}
\end{align*}

\begin{prop}[Dihedral estimate]\label{dh:prop}
Suppose $J$ is powerful and all marks in \eqref{dh:fibre} are
nonrational. Then
\begin{equation}\label{dh:ineq}
 s\log A
 \le \mathcal A+3\log3+12\Phi+B_2\log2+B_3\log3
            +2\lambda D_6(C).
\end{equation}
\end{prop}
\begin{proof}
We calculate in the normalization $\nu(p)=1$. Write $\mathcal L(t)=\partial_{\rm W} t/t$
for nonzero $t$ by multiplicative extension. For rational
$t$ of nonzero order $b$ one has
$\nu(\mathcal L(t))\ge-\one_{p\nmid b}$ by factoring out $p^b$.
For a measured target of type $i$
with contact $d>0$ use weight $dw_i$. At derivative bound
$d-d/h$ the integrated isolated score beyond the row content
is $dg_i$, by homogeneity. A bound $d-e$ instead costs at
most $\lambda(e-d/h)_+$ because only the order-two minimum
can decrease and its normalized mass is $\lambda$.

\smallskip\noindent
\emph{Primes $p\ge5$.}
The six centres $U^6=1$ each have index two above $y=0$.
The six centres $U^6=-1$ have index two above $y=1$.
The poles at zero and infinity have index six.
These are tame at $p$. At any of the centres write the
parameter $y,1-y$ or $1/y$ as $t^e H(t)$ where $t$
is a difference coordinate or $1/U$, $e=2$ or $6$, and
$H$ is an unramified unit function. If the parameter has order
$b>0$, each of the $e$ branches has depth $b/e$. In fact
substitution of $p^{b/e}$ times a unit gives a simple-root
equation after unramified enlargement. The logarithmic product
rule gives
\[
 \mathcal L(t^eH(t))
 \equiv (e+tH'(t)/H(t))\mathcal L(t)\pmod{\mathcal O_{\C_p}},
\]
whose multiplier is a unit. Thus
$\nu(\partial_{\rm W} t)\ge b/e-\one_{p\nmid b}$. An unramified
integral change of coordinate preserving the centre has the
form $t$ times a unit and retains this bound. Off the centres,
the quadratic in $T$ and the sixth roots are simple modulo $p$,
giving unramified coordinates.

For $m>0$ the contact at each of the six targets is $m/2$ on
two branches, since the determinant multiplier $\zeta-\zeta^2$
is a unit. The sum of the scores is at least $sm$ because
$m/2\ge h$. At $p\mid J$ each depth is at least one and
zero weight loses nothing. At $n>0$ both poles contribute,
each on six branches of depth $n/6$ with zero weight.
The combined cost is at most
$2\lambda(6-n)_+\one_{p\nmid n}$. This explains the factor
two in \eqref{dh:ineq}.

\smallskip\noindent
\emph{Local coordinates at two and three.}
Every root can be written
\[
 U^3=z+w,\qquad z^2=1-y,\quad w^2=-y,
\]
using appropriate signs. Indeed $z+w$ and $z-w$ have product one,
and squaring gives the two quadratic roots. At a pole $n>0$ it
is more convenient to put $W=U$ or $1/U$, choosing the integral
one. In the equation $W^6=-C(W^6-1)^2/(4Y)$ the unknown $W^6$
has a unique solution of positive valuation by simple lifting
at zero. The other root is its inverse. Consequently
\begin{equation}\label{dh:pole}
 W^6\in\Q_p,\qquad \nu W=(n-v_p(4))/6,\qquad
 \nu(\mathcal L(W))\ge -1-\one_{p\nmid(n-v_p(4))}.
\end{equation}
The last inequality uses the logarithmic product rule for the
sixth power and $v_p(6)=1$. The rational-order rule used here
holds also in $\Q_p$ for algebraic arguments: its unit factor
is unramified.

At two the row change is integral and invertible over an
unramified extension. On a zero-weight branch with integral
$W$ (take $W=U$ for units), a unit denominator in the row chart
therefore gives derivative valuation at least
$\min(0,\nu(\partial_{\rm W} W))$. At three, if $W$ does not reduce
to one, subtract one from the second-to-first ratio, using
\[
 t=\frac{\zeta-\zeta^2W}{1-W}-1\quad\text{or}\quad
 t=\frac{\zeta W-\zeta^2}{W-1}-1
\]
as appropriate. Then
$\nu t\ge 1/2$ and
$\nu(\partial_{\rm W} t)\ge\min(-1/2,1/2+\nu(\partial_{\rm W} W))$,
since the derivative multiplier has numerator
$\pm(\zeta-\zeta^2)$ and the two coefficients
$\zeta,\zeta^2$ are tame units with first coefficients of
valuation at least $-1/2$.

\smallskip\noindent
\emph{The prime two, away from the measured targets.}
For odd $A,C$ the order $j=v_2(J)$ is at least two by
powerfulness. Thus $\nu z=j/2$, $\nu w=0$,
$\nu(\partial_{\rm W} z)\ge j/2-2\ge-1$ and
$\nu(\partial_{\rm W} w)\ge-1$. The latter follows from $w^2$
being a rational unit. As $U$ is a unit, cubing costs
nothing at two and we may take $D=1$ in
Lemma~\ref{hot19:pair}. The total cost is
$12\lambda-12Q_2$.
At $n>0$ use \eqref{dh:pole}. The isolated loss parameter
is at most $(1+\one_{2\nmid n}-(n-2)/6)_+$.
We may round it up to $7/6$ for $n\ge6$ or $3/2$ for $n=5$.
Lemma~\ref{hot19:pair} applies in both cases. Subtract
two for the content in \eqref{dh:ash}. This gives the
stated value of $B_2$ for even $C$.

\smallskip\noindent
\emph{The prime two, at the measured targets.}
If $m>0$ then $m\ge5$, and the two square roots $z$ of
$1-y$ lie in $\Q_2$ by lifting at one, since $m>2$.
Choose $\delta\in\{1,-1\}$ with $\nu(z-\delta)=m-1$,
using the product $(z-1)(z+1)=-y$. Write $d=m/2$ and
$e=1+\one_{2\nmid m}$. Then
\[
 \nu(\partial_{\rm W}(z-\delta))\ge m-2,\qquad
 \nu w=d,\qquad \nu(\partial_{\rm W} w)\ge d-e .
\]
Here the estimate for $w$ follows by dividing its logarithmic
coefficient equation by two. In particular $d-e\ge0$.
Since $\nu(z-\delta)>d$, one has
\[
 \nu(U^3-\delta)=d,\qquad \nu(\partial_{\rm W}(U^3-\delta))\ge d-e .
\]
For the positive derivative bound, factor
$U^3-\delta=w(1+(z-\delta)/w)$. The logarithmic rule
bounds the derivative of $(z-\delta)/w$ below by
$(m-1)-d-e$ in valuation. After adding one its derivative
has valuation at least $\min(0,(m-1)-d-e)\ge-e$.
This proves the assertion without discarding a positive
order through the integral error in addition.

There is a unique cube root $\omega$ of $\delta$ with the
same reduction as $U$, since three is invertible at two.
In $(U^3-\delta)=(U-\omega)(U^2+\omega U+\omega^2)$
the cofactor is a unit with integral derivative. Indeed
$\partial_{\rm W} U$ is integral by differentiating $U^3=z+w$,
and $\omega$ is unramified. Thus $U-\omega$ has the
same depth and derivative bound as $U^3-\delta$ by the
logarithmic product rule. The measured coordinate at
$P_\omega$ is again this difference times a unit with
integral derivative. Each target occurs twice, once for
each choice of the sign of $w$ at the appropriate sign of
$z$. The loss from $sm$ is at most $12\lambda(e-d/h)_+$.

\smallskip\noindent
\emph{The prime three, away from the measured targets.}
For $m=n=0$ the square roots $z,w$ have integral
derivatives. A unit square root is unramified, and a positive
order of $1-y$ is at least two. Therefore $U^3$ is a unit
with integral derivative, so $\nu(\partial_{\rm W} U)\ge-1$.
Also $U$ cannot reduce to one, by the formula for $y$.
The translated chart gives $D=1/2$. At $n>0$,
\eqref{dh:pole} gives $\nu(\partial_{\rm W} W)\ge n/6-2$,
so we may use $D=1/2$ for $n\ge6$ and $D=2/3$ for $n=5$.
The chart depth is always at least $1/2$. Applying
Lemma~\ref{hot19:pair} to all twelve branches gives the
first value of $B_3$.

\smallskip\noindent
\emph{The prime three, at the measured targets.}
Let $m>0$ and put $d=m/2$. Choose $\delta=\pm1$ with
$\nu(z-\delta)=m$. Then $\nu(U^3-\delta)=d$.
The extension generated locally by $z,w$ is tame, being
a compositum of quadratic extensions. In it the equation
$X^3=z+w$ has a root $V$ near $\delta$ by Hensel's lemma,
since $d\ge5/2>2\nu(3\delta^2)$. The root satisfies
$\nu(V-\delta)=d-1$ by the expansion of the cube at
$\delta$. The other two roots are obtained by multiplying
by the cube roots of unity, again a tame extension. Thus
each target $\omega$ occurs on two branches at depth
$\nu(U-\omega)=d-1$.

The determinant has valuation $d-1+1/2$ before removing
the two row contents. At the three short targets, where
$\omega^3=1$, both rows have content $1/2$ in valuation,
since $d-1>1/2$ and $\nu(1-\omega)\ge1/2$.
At the three long targets the contents are zero.
The respective contacts are $d-3/2$ and $d-1/2$.
Their derivative valuations are at least contact minus one
by tameness. Relative to $sm$ the linear deficits are
$9g_0+3g_1$. As $d\ge h$, the total extra cost at order two
is at most $6\lambda(3/(2h)+1/(2h))=12\lambda/h$.
The six short marked rows contribute an additional three
on the left via their finite contents. This proves the other
value of $B_3$. Summing the local estimates, using
$\sum_{v\mid p}n_v=1$, now gives \eqref{dh:ineq}.
\end{proof}

\subsection{A uniform bound for two six-full entries}

For the symmetric application one comparison suffices. The
choice of the larger entry as numerator ensures nonrationality
and makes the inactive term in \eqref{dh:infty} harmless.

\begin{thm}[Dihedral height bound at six]\label{dh:height}
Let $A>C\ge1$ be coprime six-full integers. If $J=A+C$ or $J=A-C$ is
powerful then $\log_2 A<66.06$. More precisely,
the following are strict upper bounds.
\[
\begin{array}{c|r|r}
 \text{condition}&\text{upper bound on }B_2&\log_2 A\\ \hline
 v_2(A)=7 &10\lambda&66.06\\
 v_2(A)=9 &6\lambda&57.21\\
 v_2(A)=11 &2\lambda&48.36\\
 v_2(A)>0\text{ even or }v_2(A)\ge13&0&43.94\\
 A,C\text{ odd}&12\lambda-12Q_2&49.23\\
 C\text{ even}&14\lambda-12Q_2-2&41.88
\end{array}
\]
\end{thm}
\begin{proof}
Use $h=3$ and
\[
 (L,a,b,w_0,w_1)=(4.22,1.41,3.999,.412,.294).
\]
The two inequalities on the profile hold strictly and
$D_6(C)=0$. In the displayed formula for $2R\Phi$, let $\Phi^+$ denote the value obtained
by using $2.41509$ for $\gamma+\log(2\pi)$. This increases
the cost. Put $b_3=6\lambda-12Q_3$. The rational enclosures
below imply $B_3\le b_3$, using
$9g_0+3g_1+4\lambda-3<b_3$.
\[
\begin{array}{c|rr@{\qquad}c|rr}
 &\text{lower}&\text{upper}&&\text{lower}&\text{upper}\\ \hline
 g_0&.275381&.275382&g_1&.114575&.114576\\
 s&1.169871&1.169872&\lambda&.375683&.375684\\
 Q_3&.073489&.073490&\Phi^+&-.340148&-.340147\\
 12\lambda&4.508207&4.508208&b_3&1.372224&1.372225
\end{array}
\]
By \eqref{dh:infty} and \eqref{dh:ineq}, with $s>1$,
\begin{equation}\label{dh:budget}
 \log_2 A\le
 \frac{6\log(21/10)+12\Phi^++(3+b_3)\log3+B_2\log2}
      {(s-1)\log2}.
\end{equation}
At $m=v_2(A)>0$ the dyadic penalty is
$12\lambda(1+\one_{2\nmid m}-m/6)_+$.
This gives the first four rows. The last two use the
zero-weight savings in the local calculation. Direct
substitution gives the last column. Even replacing every
dyadic cost by $12\lambda$ gives an upper bound below
$70.49$.

We give details of the exact comparisons to specify the
numerical part of the proof. In the integral defining $g_i$,
split an order-one interval at $1/w_i$, and an order-two
interval at $(1-1/h)/w_i,(1+1/h)/w_i$, clipping to the
interval. Each piece is the integral of
$(b_0+b_1t)\,dt/t^2$, hence equals
$b_0(1/l-1/r)+b_1\log(r/l)$ on $[l,r]$.
In the scalar cost only the prime powers $2,3,4$ occur.
Reduce each logarithm to a multiple of $\log2$ and
$\log x$ with $1\le x\le2$. For $t=(x-1)/(x+1)$ use
\[
 0\le\log x-2\sum_{j=0}^{41}\frac{t^{2j+1}}{2j+1}
 \le\frac{2t^{85}}{85(1-t^2)} .
\]
Enclose these rational endpoints outwards at grid $10^{-28}$
before binary rescaling. A lower bound for $\gamma$ is
$H_N-\log N-1/N$ with $N=300000$, by integral comparison.
Round each harmonic summand down at grid $10^{-15}$.
The alternating series in
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with sixteen and five
terms gives $2\pi>6.283185307$. These lower bounds give
$\gamma+\log(2\pi)>2.41509$.
In the six applications of \eqref{dh:budget}, use the upper
endpoints in the numerator and the lower endpoint for $s-1$.
All comparisons with the displayed ceilings can then be made by
cross multiplication.
\end{proof}

\subsection{Precedents and the choice of coordinates}
The dihedral map admits two useful changes of coordinate.
With $z=\zeta_{24}U$, where $\zeta_{24}=\exp(2\pi i/24)$,
the identity in \eqref{dh:fibre} becomes
$z^6-z^{-6}=2i(1-2y)$, the form used in
\cite[Section 15.2, equation (15.3)]{g18:emw}.
The coordinate $r=(U^3-1)/(U^3+1)$ also gives
$y=-4r^2/(1-r^2)^2$, relating the two steps to the cyclic
parametrization in \cite[Section 3.1]{Beal9}.
Pham \cite[Theorem 1.4 and Section 7.1]{front:pham} treats
dihedral covers with a free fibre and gives a conditional height
estimate at six.
The issue here is whether the height bound can meet an exhaustive
test with both signs. We use the six double targets together,
including the joint readings at two and three, and give the
finite test explicitly. No priority for the cover, the comparison
principle or the classical perfect-power examples is asserted.
For comparison, with $H=\max(A,C,J)$, Pham's table gives
$H<10^{202.59}$ when the lower of the two high thresholds is
six, under the alternatives stated there. In the ordinary
six-full case Theorem~\ref{dh:height} gives $H<2^{67.06}$
before the finite calculation. These routes use different
spectral inputs. Neither numerical value alone is an exclusion.

\section{Two Gaussian comparisons at five}\label{pw:gauss}
For this section let $A,C$ be distinct coprime positive five-full integers
with $J=A+\sigma C>0$ powerful, $\sigma\in\{1,-1\}$. In particular the
estimates apply to any pair of distinct coprime positive fifth
powers. The transformation
\[
\begin{gathered}
 g=\gcd(2,J),\qquad N=J^2/g^2,\qquad P=4AC/g^2,\\
 Y=\sigma N,\qquad y=Y/P,\qquad L_* =|Y-P|=(A-\sigma C)^2/g^2
\end{gathered}
\]
produces three pairwise coprime entries. Indeed the odd part of
$AC$ is coprime to $J$, and if $J$ is even then $4\mid J$ and
$P$ is odd. Write $m_p=v_p(N)$, $n_p=v_p(P)$, $j_p=v_p(L_*)$.
At odd primes positive orders in the three entries are at least
$4,5,2$, respectively. At two either $m_2\ge2$ is even and
$n_2=0$, or $m_2=0$ and $n_2\ge7$.
Here $y$ denotes the signed ratio only in this section.

\subsection{The sextic and its two covers}
Both maps start from a degree-six function in the catalogue
of Adrianov et al.\ \cite[Figures~18 and~13]{hm9:catalog},
in the coordinate $1-v$. With $\iota^2=-1$, $a=3+4\iota$,
$b=3-4\iota$ and $H(v)=v^3-5v^2+15v+5$, use
\begin{equation}\label{sq10:coord}
\begin{aligned}
 y=f(v)&=-\frac{(v-1)^4(v-a)(v-b)}{256v},&
 1-f(v)&=\frac{H(v)^2}{256v},\\
 t&=-\frac{b(v-a)}{(a-b)v},&
 t-1&=-\frac{a(v-b)}{(a-b)v},\\
 t'&=\frac{t}{t-1}=\frac{b(v-a)}{a(v-b)},&
 t'-1&=\frac{-8\iota v}{a(v-b)}.
\end{aligned}
\end{equation}
The forward cover takes $U^4=t$ and maps $U$ to $y$.
The reverse cover takes $U^4=t'$ and maps $U$ to $1/y$.
In either cover use the line $[1-U:\iota(1+U)]$.
For $T=U^4$ put $W=b+(a-b)T$, $V=25(T-1)$, $W'=aT-b$.
The following integral polynomial pairs represent the maps.
\[
\begin{array}{c|ccc}
 &v & \mathcal P(T)&\mathcal Q(T)\\\hline
 + &25/W& -(25-W)^4T(1-T)/4 &W^5\\
 - &V/W' &(T-1)(W')^5 &(V-W')^4T/4
\end{array}
\]
Thus the equations are $P\mathcal P_+-Y\mathcal Q_+=0$
and $N\mathcal P_- -\sigma P\mathcal Q_-=0$.
The sign in the subscript designates a cover, independently of $\sigma$.
Both equations have degree $24$ in $U$.
The identity $2vH'-H=5(v-1)^3$ and the displayed factorizations
give the partitions at $0,1,\infty$, in this order,
\[
  (4^5 1^4,\ 2^{12},\ 5^4 4),\qquad
  (5^4 1^4,\ 2^{12},\ 4^6).
\]
The four simple zeros in each case are the measured lifts of $T=1$.
All centres remain distinct with these indices outside two and five,
since $ab=25$, $(a-b)^2=-64$, $H(0)=5$ and $H(1)=16$.
The indices account for $46$ units of ramification in each cover.
Since $y\notin\{0,1\}$ all the marks on our fibres are distinct.

\begin{lem}\label{pw:nonrat}
Every mark on these two fibres is nonrational.
\end{lem}
\begin{proof}
A rational mark $[r:s]$, with coprime integers $r,s$, gives
$U=(s-\iota r)/(s+\iota r)$, hence $\bar U=1/U$.
On the forward cover conjugating $f(v)=y$ gives
\[
 f(25/(b+(a-b)t))=f(25t/(at+b-a)).
\]
At the place of $17$ where $\iota$ reduces to $4$, a nonunit
$t$ would give a zero on one side and a pole on the other.
The residues at the four unit fourth powers are
\[
\begin{array}{c|rrrr}
t&1&4&13&16\\\hline
\text{left}&0&3&13&6\\
\text{right}&0&15&8&\infty
\end{array}
\]
The derivatives at one reduce to $8$ and $1$. Thus the
difference has exactly one zero in that disc, namely $t=1$,
where $y=0$.

On the reverse cover
\[
 t'-1=-8\iota rs(s^2-r^2)/(s+\iota r)^4.
\]
Here $D=rs(s-r)(s+r)\ne0$. At every odd $p\mid D$,
$r^2+s^2$ is a unit, $t'\equiv1$ and $W'\equiv8\iota$,
so $v_p(1/y)=v_p(D)$. This is at least five by the orders
in $P$. Each odd prime divides at most one form in $D$.
Take $u=r,w=s$ if both are odd and $u=r+s,w=r-s$
otherwise. Then $u,w$ are coprime and odd, $u^2,w^2$ are
distinct and six-full, and $|u^2-w^2|$ is powerful, since
its odd orders are at least five and it is divisible by eight.
This contradicts Theorem~\ref{dh:height} and the $(6,6,72)$ row
of Lemma~\ref{lem:r5box}. The latter is a direct finite
calculation independent of all spectral comparisons.
\end{proof}

\subsection{Charges and normalizations}
Use the identity metric and the formulas of Section~\ref{dh:sec}
for one mark at a time, over a common finite Galois splitting
field containing $\iota$. The four targets at $U^4=1$ are the
two axes and two diagonals, of heights $0$ and $(\log 2)/2$,
respectively. Both heights are nonnegative, so the maximum
in \cite[Theorem~3.3, (3.8)]{ASH9} leaves them unchanged.
The argument of Proposition~\ref{hyp:d} through its single-mark
inequality therefore applies by Lemma~\ref{pw:nonrat}.
We use a common order function for all places of a mark.
Let $\mathcal S_p$ denote the sum over the $24$ marks of the
primitive scores $D_v^0/(R\log p)-wS/R$, averaged over $v\mid p$
with weights $n_v$, plus the polynomial content and the additional
row contents at $p$. These contents are included only once.
If $B$ bounds the real contribution in excess of
$\log_2\max(P,N)+24$ as below, the resulting comparison is
\begin{equation}\label{pw:sum}
 \sum_p\mathcal S_p\log_2p
 \le \log_2\max(P,N)+B+24(1+\Phi/\log 2).
\end{equation}

Write $\partial_{\rm W}$ as $\partial$ in the local calculations
of this section. For orders $o=1,2,1$ cut at $a_0,b_0$
in $[1,L_0)$ put $R=1-1/L_0+1/a_0-1/b_0$,
$\lambda=(1/a_0-1/b_0)/R$. For a target of height $S_i=i(\log 2)/2$ let
\[
 g_{i,k}=\frac1R\left(\int_1^{L_0}
 I_{o(z)}(w_i z;1,1-1/k)\frac{dz}{z^2}-w_i S_i\right),\qquad
 s_k=2(g_{0,k}+g_{1,k}).
\]
The isolated inequalities of Section~\ref{dh:sec} and homogeneity
give at least $cs_k-4\lambda u$ on four lifts, one per target,
with contact at least $c$ and first coefficient of valuation
at least $c(1-1/k)-u$, $u\ge0$. Use weight $cw_i\log p$.
In particular the estimate does not require simultaneous
optimization at different orders. The following lower endpoints
for $s_k$ have error less than $10^{-9}$.
\[
\begin{array}{c|ccc|c|cc|c}
 &a_0&b_0&L_0&k&w_0&w_1&s_k\\\hline
 +&1.13&2.83&2.999&2&.54733&.33788&.782287472\\
 &&&&7/3&.52127&.36924&.880339965\\
 &&&&3&.53575&.43078&1.001251167\\
 &&&&4&.55021&.46266&1.088577030\\
 &&&&6&.56030&.47116&1.150627002\\
 -&1.193&2.760&2.9999&5&.553&.465&1.126446215
\end{array}
\]
At two the patterns $12,22,21$ on $[1,L_0/2)$ are cut at
$a_0,b_0/2$. The proof of Lemma~\ref{hot19:pair} for these
patterns gives the respective savings $1,2,1$ for a zero-weight
row with derivative valuation at least $-D$, $D\ge1$.
There is no third slot. Set
\[
 u_{12}=\frac{1-1/a_0}{2R},\quad
 u_{22}=\frac{1/a_0-2/b_0}{2R},\quad
 u_{21}=\frac{1/b_0-1/L_0}{R},\quad
 Q_2=u_{12}+2u_{22}+u_{21}.
\]
Thus the score is at least $Q_2-\lambda D$. This definition of
$Q_2$ uses the shorter support here. The constants in
\eqref{pw:sum} satisfy
\[
\begin{array}{c|ccc}
 &\lambda<&Q_2>&\Phi/\log2<\\\hline
 +&.443681441&.213391953&-.644029093\\
 -&.416524524&.195568075&-.638583277
\end{array}
\]
Also $g_{1,6}>.213253892$. For verification, split the integrals
at $1/w_i$ for order one and $(1\pm1/k)/w_i$ for order two.
Integrate each affine piece against $dz/z^2$. In the formula
for $2R\Phi$ of Section~\ref{dh:sec} only the prime power two
contributes. Use $\gamma+\log(2\pi)>2.41509$ as there. Reduce
logarithm arguments to $x\in[1,2]$ by powers of two. For
$z=(x-1)/(x+1)$ the error of $2\sum_{i=0}^{41}z^{2i+1}/(2i+1)$
lies between zero and $2z^{85}/(85(1-z^2))$.

\subsection{The real contribution}
To bound all the row heights at once, divide the defining
polynomial by its larger scalar coefficient in absolute value,
choosing the sign to give a polynomial $H_w=Q+wP_0$ with
$|w|\le1$. Here $Q,P_0$ denote one of the polynomial pairs
in either order. If $H_w(T)=b_*\prod_{j=1}^6(T-\rho_j)$,
the product of Euclidean row norms over each $\rho_j$ equals
$4(1+\sqrt{|\rho_j|})^2$. Including the leading coefficient of
the original polynomial, the archimedean product is therefore
$\max(P,N)2^{12}\mathcal W_2(H_w)$ with $\mathcal W_2$ defined
below. At each finite place the product of the norms of the
pairs $(1,U)$ times the leading coefficient norm is the
polynomial Gauss norm. The integral Gaussian rows reduce that
product by the additional contents. The leading coefficients
cancel by the product formula, proving \eqref{pw:sum} provided
$\log_2\mathcal W_2(H_w)-12\le B$.

Write $H(T)=b\prod_{j=1}^d (T-\rho_j)$ with $b\ne0$ and use the
multiplicative normalization of Mahler measure
$\mathcal M(H)=|b|\prod_j\max(1,|\rho_j|)$. For $m>0$ put
\[
 \mathcal W_m(H)=|b|\prod_{j=1}^d(1+|\rho_j|^{1/m})^m .
\]
The next estimate applies to arbitrary complex coefficients and
counts roots with multiplicity. Below, $\log$ denotes the natural
logarithm.

\begin{lem}[Reduction to finitely many radii]\label{dg9:method}
For integers $n\ge 2$ put $e_k=k^k(n-k)^{n-k}$ for $0\le k\le n$,
with $0^0=1$, and $r_k=(e_{k+1}/e_k)^m$ for $0\le k<n$. Then
\[
 0\le
 \log\mathcal W_m(H)-\frac1n\sum_{k=0}^{n-1}\log\mathcal M(H(r_k T))
 \le \frac{md}{2n-1}.
\]
In the resulting upper bound for $\mathcal W_m(H)$ each radius
may independently be rounded upwards.
\end{lem}

\begin{proof}
For $x>0$ set $p=x^{1/m}/(1+x^{1/m})$. For $0\le q\le1$ let
$H_0(q)=-q\log q-(1-q)\log(1-q)$, using continuity at the endpoints.
The difference
\[
 m\log(1+x^{1/m})-\big(q\log x+m H_0(q)\big)
 =m\left(q\log\frac q p+(1-q)\log\frac{1-q}{1-p}\right)
\]
is nonnegative. The right hand side has minimum zero at $q=p$,
as is seen by differentiating on $(0,1)$. By $\log t\le t-1$
it is at most $m(q-p)^2/(p(1-p))$, including the endpoints by
continuity. Choose the nearest $q$ from $0,1/n,\ldots,1$.
For $1/(2n)\le p\le1-1/(2n)$ the last bound is at most
$m/(2n-1)$ by $|q-p|\le1/(2n)$. Below this range take $q=0$
and use $p/(1-p)\le1/(2n-1)$. Above it use $q=1$ and the
symmetric inequality.

Write $z=\log x$. The consecutive affine functions
$(k/n)z+m H_0(k/n)$ intersect at $z=\log r_k$ by the formula
$H_0(k/n)=\log n-(\log e_k)/n$. Their intersections are in
increasing order by strict concavity of $H_0$. Their maximum
starts at zero and increases in slope by $1/n$ at each intersection.
Since $\prod_k r_k=1$, it equals
\[
 \frac1n\sum_{k=0}^{n-1}(z-\log r_k)_+
 =\frac1n\sum_{k=0}^{n-1}\log\max(x,r_k).
\]
The estimate extends to $x=0$ by continuity. Sum over
$x=|\rho_j|$ and add $\log|b|$, using
$\mathcal M(H(rT))=|b|\prod_j\max(r,|\rho_j|)$.
This last formula also gives the asserted monotonicity.
\end{proof}

\subsection{An interval certificate}

We use the classical root squaring of Graeffe and the estimate of
Landau for Mahler measure. For their use together see
D\'egot, Hohl and Jenvrin \cite{DHJ15}. The dependence on the
real fibre parameter is controlled by the convex hull property
of the Bernstein basis. We give the integer test explicitly.

Let $H_w=Q+wP_0$ have degree $d$ for the parameters in use, with
$P_0,Q$ of degree at most $d$ and $l2^{-s}\le w\le u2^{-s}$ for
integers $l<u$, $s\ge0$. Start with
\[
 B_0(T,z)=(2^s Q+lP_0)+z(2^s Q+uP_0).
\]
Thus $B_0(T,z)=2^s(1+z)H_w(T)$ at
$w=2^{-s}(l+uz)/(1+z)$, where $z\ge0$ covers the interval
up to its right endpoint. Define polynomials by
\[
 B_{h+1}(T^2,z)=B_h(T,z)B_h(-T,z).
\]
The product is even in $T$. For $G=2^g$ write
$B_g(T,z)=\sum_{i=0}^d\sum_{j=0}^G b_{ij}T^iz^j$ and put
\[
 D_i=\max_{0\le j\le G}
 \left\lceil |b_{ij}|^2\big/\binom{G}{j}^{\!2}\right\rceil.
\]
For every $r>0$ we have
\begin{equation}\label{dg9:circle}
 \log_2\mathcal M(H_w(rT))
 \le -s+\frac1{2G}\log_2\left(\sum_{i=0}^d D_i r^{2Gi}\right).
\end{equation}
Indeed the coefficient of $T^i$ in $B_g/(1+z)^G$ is the
weighted average of $b_{ij}/\binom{G}{j}$ with weights
$\binom{G}{j}z^j/(1+z)^G$. Its squared modulus is at most $D_i$,
including at the endpoint by taking the coefficient limit.
The roots in $T$ have been raised to the power $G$ and the
leading coefficient of $B_g/(1+z)^G$ has modulus
$(2^s|\operatorname{lc}(H_w)|)^G$. This follows directly from
the recurrence, one pair of opposite arguments at a time.
Consequently the Mahler measure of
$B_g(r^G T,z)/(1+z)^G$ equals
$2^{sG}\mathcal M(H_w(rT))^G$. By Jensen's formula its logarithm
is the mean of the logarithm of the modulus on the unit circle.
Concavity of the logarithm and integration of the squared modulus
bound this measure by the Euclidean norm of its coefficient vector.
The latter norm squared is at most $\sum_i D_i r^{2Gi}$.
This proves \eqref{dg9:circle}. The polynomial bounds allow
a degree drop at unused endpoints of the parameter interval.

For $d=6$ set
\[
 a_k=\left\lceil 2^{40}e_{k+1}/e_k\right\rceil,\qquad
 L_k=\sum_{i=0}^6 D_i a_k^{4Gi}2^{160G(6-i)}.
\]
Let $C_*$ be the sum of upper integer enclosures for
$256\log_2 L_k$ minus $256\cdot 160G\cdot6n$. To compute an
enclosure, write $L_k=2^h z$ with $1\le z<2$ and round $z$
up to the mesh $2^{-48}$. Square eight times, rounding up on
that mesh after every square. Each time replace $h$ by $2h$,
then if $z\ge2$ divide $z$ by two, round up again and increment
$h$. At the end $h+1$ is an upper bound. Lemma~\ref{dg9:method}
with $m=2$, the radii $(a_k/2^{40})^2$ and \eqref{dg9:circle}
give
\[
 \log_2\mathcal W_2(H_w)-12
 < \frac{C_*}{512Gn}-s-12+\frac{12000}{693(2n-1)}
\]
since $\log 2>.693$. The table lists $C_*$ for the indicated
$Q,P_0$. Its first four rows use $w=-P/Y$. On the reverse
cover divide by the larger entry, so the pair can occur in
either order.
\[
\begin{array}{cc|rrr|r|r}
 Q&P_0&(l,u,s)&G&n&C_*& B\\\hline
 \mathcal Q_+&\mathcal P_+&(-1,0,5)&16&256&60095918&11.725\\
 \mathcal Q_+&\mathcal P_+&(0,1,5)&16&256&60134669&11.725\\
 \mathcal Q_+&\mathcal P_+&(-1,1,2)&16&256&54920429&12.238\\
 \mathcal Q_+&\mathcal P_+&(-1,1,1)&64&2048&1711534135&12.509\\
 \mathcal Q_-&\mathcal P_-&(-1,0,0)&16&256&52996271&13.472\\
 \mathcal Q_-&\mathcal P_-&(0,1,0)&16&256&53314042&13.472\\
 \mathcal P_-&\mathcal Q_-&(-1,0,0)&16&256&52487711&13.472\\
 \mathcal P_-&\mathcal Q_-&(0,1,0)&16&256&53314042&13.472
\end{array}
\]

For use with general five-full inputs, the same certificate
also covers the following ratio intervals. In the forward rows
use $(Q,P_0)=(\mathcal Q_+,\mathcal P_+)$, $(G,n)=(64,2048)$,
and $(l,u,s)=(-j,j,s)$ for threshold $2^s/j$. In the reverse
rows take $(Q,P_0)=(\mathcal P_-,\mathcal Q_-)$,
$(G,n)=(16,256)$, and split $[-1,1]$ at zero before scaling
by $2^{-s}$. The two integers in each reverse row correspond
to the negative and positive intervals.
\[
\begin{array}{c|r|r|r}
&N/P\ge &C_*&B\\\hline
+&4096&2378043987&11.439846\\
+&1024&2245602647&11.466316\\
+&2048/3&2313481306&11.477787\\
+&256&2114741714&11.516336\\
-&4&55482694,\ 55808070&12.699\\
-&64&62716321,\ 62743412&11.968\\
-&256&66650951,\ 66658177&11.835
\end{array}
\]

\subsection{Orders away from two and five}
Every unmarked branch here has depth at least one whenever
a prime divides one of $P,N,L_*$. We make explicit why it
costs nothing. We also record the estimate for the wild
branch that will occur at five.

\begin{lem}[Bounded local degree]\label{r8:different}
Suppose $L/\Q_p$ has degree at most $b$ and ramification index $e$.
For $0\ne t\in\mathcal O_L$ one has
\[
 \nu(\partial t)\ge \nu(t)-1-v_p(e)
 \ge \nu(t)-D_p(b),\qquad D_p(b)=1+\lfloor\log_p b\rfloor .
\]
\end{lem}
\begin{proof}
Let $L_0$ be the maximal unramified subextension. A uniformizer $\pi$
has an Eisenstein equation $P$ of degree $e$ over $L_0$, since its
valuation $1/e$ forces degree at least $e$ and all conjugates have
that valuation. In $P'(\pi)$ the nonzero terms have distinct valuations
modulo $\Z$, with residues $(j-1)/e$ for $1\le j\le e$. Thus
$\nu(P'(\pi))\le v_p(e)+(e-1)/e$. The sum and product rules
modulo integral errors, and integrality of $\partial a$ for
$a\in\mathcal O_{L_0}$, give $P'(\pi)\partial\pi\in\mathcal O_{\C_p}$.
Write $t=\pi^j u$ with $u$ a unit. The expansion of $u$ in the basis
$1,\pi,\ldots,\pi^{e-1}$ has integral coefficients by the distinct
valuation residues of the terms. The product rule gives
$\nu(\partial u)\ge-\nu(P'(\pi))$. Applying the logarithmic rule
to $\mathcal L(t)$ now gives
$\nu(\mathcal L(t))\ge-\nu(P'(\pi))-1/e$, as claimed.
\end{proof}

At a prime outside two and five all ramification indices in
the displayed partitions are prime to $p$. Near a centre of
index $e$ choose an integral chart on source and target.
The local equation is a parameter to the power $e$ times
a unit with unramified coefficients. After adjoining the
$e$-th root of the prescribed value over an unramified
enlargement, simple lifting gives a tame branch, of depth
the order divided by $e$. Unramified centres have integral
first coefficients. Hence at depth at least one the tame
estimate gives integral first coefficient in a primitive
chart. Outside the three special fibres all lifts are
unramified. On the four measured branches over zero the
contact with the rational target is the whole numerator
order $c$, and its first coefficient has valuation at least
$c-1$ by the logarithmic rule.

Set $k_p=4$ for $m_p\le4$ and $k_p=6$ otherwise.
Use superscripts $+$ and $-$ to identify the two scores.
The preceding calculation gives, for $p\ne2,5$,
\[
 \mathcal S_p^+\ge m_ps_{k_p},\qquad
 \mathcal S_p^-\ge n_ps_5 .
\]
We need both comparisons with precisely their own profiles.
In particular all $s_k$ except $s_5$ refer to the forward profile.

\subsection{Contents and forward scores at two}
Both covers use the same dyadic row. Write $\nu(2)=1$ and
choose $V_0=U$ or $1/U$ integral. Its additional content is
$c_0=\min(1,\nu(1-V_0))$. For a defining polynomial $B_0(U)$
the sum of these contents and the polynomial content equals
the minimum coefficient valuation of $B_0(1+2T)$. Indeed
the linear factor $U-r$ gains
$\min(1,\nu(1-r))-\min(0,\nu(r))$, equal to the row content,
and Gauss norms multiply. Thus the total savings are at least
\begin{equation}\label{pw:disc}
 \min(n_2+5,m_2)\quad\text{and}\quad\min(m_2+18,n_2+10)
\end{equation}
respectively. In the table of maps $T-1$ after $U=1+2z$
has content at least three, $25-W$ at least one, and $W'$
and $V-W'$ at least three. These bounds give \eqref{pw:disc}.

When $\nu(\partial V_0)\ge-d$ put
$D=\max(1,d-1+2c_0)$. The primitive ratio has derivative
valuation at least $-D$. To see this choose the denominator
of smaller valuation in $(1+V_0)/(1-V_0)$ or its reciprocal.
Differentiate after clearing the denominator. The coefficient
of $\partial V_0$ after division has valuation $1-2c_0$,
and the integral error loses at most $c_0$. Multiplication
by $\pm\iota$ costs at most one since $2\mathcal L(\iota)$
is integral. The zero-weight score is at least $Q_2-\lambda D$.

\begin{lem}\label{sq10:two}
In the forward cover $\mathcal S_2^+\ge m_2s_{k_2}-D_2$.
One may take $D_2=9.812913$ for even $J$ and $10.407444$
for odd $J$. More precisely the following upper charges suffice.
\[
\begin{array}{c|l}
 n_2=7&35\lambda-24Q_2\\
 n_2\ge8&30\lambda-24Q_2\\
 m_2=2,4&m_2s_4+32\lambda-24Q_2-m_2\\
 m_2\ge6&5s_6+31\lambda-20Q_2-5-2g_{1,6}
\end{array}
\]
\end{lem}
\begin{proof}
Write $m=m_2$, $n=n_2$ and $V=V_0$ in this proof.

Suppose $m>0$, so $n=0$. With
$z=(v-1)/2$, $\alpha=1+2\iota$, $\beta=1-2\iota$, we have
\[
 z^4(z-\alpha)(z-\beta)=-4y(1+2z),\qquad
 t=-\frac{b(z-\alpha)}{4\iota(1+2z)} .
\]
The integral monic equation has four roots reducing to zero and
two reducing to one by coprime factor lifting. For the first
four, $\nu(z)=(m+2)/4\ge1$. Take logarithmic coefficients in
\[
 z^4(z^2-2z+5)/(1+2z)=-4y .
\]
The right side has integral logarithmic coefficient because it
is a rational unit times an even power of two. In fact
$\nu(\mathcal L(2))\ge-1$ and rational units have integral first
coefficient. Both parenthesized factors on the left are units.
Apply the integral sum rule to them before division. The
multiplier of $\mathcal L(z)$ is
\[
 4+\frac{2z(z^2+z-6)}{(z^2-2z+5)(1+2z)} .
\]
The second term has valuation at least three, and all other
terms in the logarithmic equation are integral, including the
terms involving the ordinary first coefficients of $2,5$.
Hence $\nu(\mathcal L(z))\ge-2$ and $\nu(\partial z)\ge-1$.
Now $\nu(\partial\iota)\ge-1$ and $\partial\alpha,\partial b$
are integral. We get $\nu(t)=-2$ and
$\nu(\mathcal L(t))\ge-1$. Thus $V=1/U$ has valuation $1/2$
and first coefficient of valuation at least $-5/2$. Take
$D=3/2$ on these sixteen rows.

For the last two roots use $z=\alpha+4\iota x$. Then
\begin{equation}\label{sq10:unit}
 x(x+1)=(y/4)(1+2z)/z^4,\quad
 t=-bx/(1+2z),\quad t-1=-a(x+1)/(1+2z).
\end{equation}
After clearing $z^4$, the reduction is a separable quadratic
in $x$, with constant term given by the reduction of $-y/4$.
It supplies two lifts over an unramified extension of
$\Q_2(\iota)$, accounting for both roots. In this field any
integral element has first coefficient of valuation at least
$-1$ by the integral basis $1,\iota$ over the unramified ring.
In fact $\partial x$ is integral. The coefficients of the cleared
equation have integral first coefficients, since
$\partial(4\iota),\partial\alpha$ are integral and $y/4$ is
rational integral. The formal derivative in $x$ is a unit.
The integral sum and product rules give the claim, and hence
$\partial z,\partial t$ are integral.

If $m=2$, both $x,x+1$ are units. Thus $t,t-1$ are units,
$\nu(\partial U)\ge-2$ and $c_0=0$. Take $D=1$ on all eight
lifts. If $m\ge4$, one root has $\nu(x)=m-2$, the other
$\nu(x+1)=m-2$. On the first divide the equation for $x$ by
$2^{m-2}$ and substitute $x=2^{m-2}x'$. The resulting equation
in $x'$ has a unit derivative and coefficients with integral
first coefficients, as $y/2^m$ is a rational unit. Hence
$\partial x'$ is integral. Since $m-2$ is even,
$\nu(\mathcal L(t))\ge0$. Thus $\nu(\partial U)\ge(m-2)/4-2$
and $c_0=0$, permitting $D=1$ on four rows.

On the other root $\nu(t-1)=m-2$. If $m=4$, solve
$B+B^2=(t-1)/4$ by simple lifting in an unramified enlargement.
One square root of $t$ is $1+2B$, and its first coefficient
is integral by $\nu(\partial B)\ge-1$. The same holds for its
negative. From $U^2=\pm(1+2B)$ we have
$\nu(\partial U)\ge-1$. The four valuations of $1-U$ sum to
two and the mutual distances of the fourth roots have valuation
at least $1/2$. Therefore each valuation is $1/2$ and $D=1$
suffices. This proves the stated costs for $m=2,4$ after the
content subtraction.

If $m\ge6$, set $c=m-4\ge2$. In
$(1+2^c B)^4=t$ divide the difference from one by $2^{c+2}$.
The normalized left side reduces to $B$, so a unit solution
lifts. Rotating gives four roots at depth $c$ from their targets.
The row determinant has valuation $c+1$ and the corresponding
row and target have equal content, one on the two axes and
$1/2$ on the diagonals. The primitive contacts are thus $m-5$
on the axes and $m-4$ on the diagonals. Each contact $d'$ is
integral. After division by $2^{d'}$ the measured coordinate
is a unit in an unramified extension of $\Q_2(\iota)$, so the
logarithmic rule gives derivative valuation at least $d'-1$.
Use the $k=6$ weights separately at the two depths. The sum of
the derivative deficits is at most
\[
 2(1-(m-5)/6)_++2(1-(m-4)/6)_+\le3.
\]
The four scores are at least
$(m-5)s_6+2g_{1,6}-3\lambda$. The twenty zero-weight rows
have total $D\le28$ and the content saves five. This gives the
last row of the table.

Suppose now $m=0$ and $n=7$. The sextic in $v$ reads
\[
 (v-1)^4(v-a)(v-b)=-256yv .
\]
Reduction gives $v\equiv1$. If $\nu(v-1)\ge1$ the left side
has valuation at least six, which is impossible. Write
$w=v-1$, $r=\nu(w)=(8-n)/6$, $\delta=(a-1)/w$ and
$\epsilon=(b-1)/w$. The logarithmic equation for
$w^6(1-\delta)(1-\epsilon)/(1+w)=-256y$ has multiplier
\[
 6+\frac{\delta}{1-\delta}+\frac{\epsilon}{1-\epsilon}
       -\frac w{1+w}
\]
on $\mathcal L(w)$. The two middle terms sum to an element
of valuation greater than $r$, since
$\nu(\delta+\epsilon)=2-r$ and $\nu(\delta\epsilon)=2-2r$.
Thus the multiplier has valuation $r$. The remaining terms have
valuation at least $-1$ by the rational logarithmic bound and
$a-1=2\alpha$, $b-1=2\beta$. Here the sum rules act on integral
elements and division in the sums is by units. It follows that
$\nu(\mathcal L(w))\ge-1-r$. In \eqref{sq10:coord} use
$v-a=w(1-\delta)$ and $a-b=8\iota$. We obtain
$\nu(\mathcal L(t))\ge-1-r$ and $\nu(t)=r-3$.
For $V=1/U$ this yields $c_0=0$ and
\[
 \nu(\partial V)\ge (3-r)/4-3-r,\qquad
 D=5(1+r)/4 .
\]
The total $D$ is $35$.

For $n=8$ the sextic reduces to $(v-1)^6+v$ with simple
roots away from zero and one. Then $\nu(t)=-3$ and
$\nu(\mathcal L(t))\ge-1$, so $D=5/4$ works on all rows.
Finally, for $n>8$, write $d=n-8$. Multiplying the
sextic by $2^d$ gives a simple root near zero, rational
locally and of valuation $d$. All other roots have valuation
$-d/5$ by the leading terms. They are tame. In fact for $w=1/v$ the equation is
$(1-w)^4(1-aw)(1-bw)=-256yw^5$. Substituting
$w=2^{d/5}z$ leaves a unit equation in $z$ reducing to a
separable quintic. All five roots lift over an unramified
enlargement of the tame extension generated by $2^{1/5}$.
On the positive-valuation root use the
first formula for $t$ in \eqref{sq10:coord}, and on the five
others use $t=-b(1-a/v)/(a-b)$. In the latter expression
$1/v$ has positive valuation and derivative valuation at least
$\nu(1/v)-1$ by tameness. In both cases,
$\nu(t)\le-3$ and $\nu(\mathcal L(t))\ge-1$.
Thus $D=5/4$ works for $V=1/U$. Summation completes the proof.
\end{proof}

\subsection{Reverse scores at two}
The reverse fourth root is taken over the same sextic.
For an odd output the possible positive product orders start
at seven. A rational coordinate on
the marked line handles the first of these orders.

\begin{lem}\label{pw:rev2}
In the reverse cover $\mathcal S_2^-\ge n_2s_5-T_2$,
where $T_2=-4.69704$ for even $J$ and $-6.1122$ for odd $J$.
This is a common charge for all odd outputs, without any
stronger claim at $v_2(AC)\ge6$.
\end{lem}
\begin{proof}
Use $m=m_2$ and $n=n_2$ again. Suppose $m\ge2$.
On the four sextic roots reducing to $z=0$ in
Lemma~\ref{sq10:two} we have $\nu(t)=-2$ and
$\nu(\mathcal L(t))\ge-1$. Thus $t'-1=1/(t-1)$
has depth two and the same logarithmic lower bound, by
factoring $t-1=t(1-1/t)$. Each $U^4=t'$ has
$\nu(U-1)=1/2$ since these four depths sum to two and
pairwise distances have valuation at least $1/2$.
Put $x=U-1$ and factor
\[
 t'-1=6x^2\big(1+4/(6x)+4x/6+x^2/6\big).
\]
All summands in the parentheses are integral and their
sum is a unit. Taking logarithmic coefficients, the multiplier
of $\mathcal L(x)$ is $4x(1+x)^3/(t'-1)$, of valuation $1/2$.
The other terms have valuation at least $-1$ by the rational
logarithmic bound and the integral sum rule on that unit.
Consequently $\nu(\partial U)\ge-1$ and $D=1$ suffices.

For the two other sextic roots use \eqref{sq10:unit}. At $m=2$
both $t,t-1$ are units with integral first coefficients, so
$\nu(\partial U)\ge-2$ and $c_0=0$. At $m\ge4$ one of
$t,t-1$ has order $m-2$, the other is a unit.
The nonunit has integral logarithmic coefficient, by the same
division by $2^{m-2}$ as in Lemma~\ref{sq10:two}, using $x+1$
in place of $x$ if necessary. Therefore the integral choice
$V_0$ has order $(m-2)/4$ and
$\nu(\partial V_0)\ge(m-2)/4-2$. Again $D=1$ suffices.
The charge is $24(\lambda-Q_2)-10<-4.69704$ by \eqref{pw:disc}.

For $m=0$ replace the variable $T$ of the map table by the
ratio of the Gaussian row, now written
\[
 T=\iota\frac{1+U}{1-U},\qquad
 F(T)=T^4-3T^3-6T^2+3T+1,\qquad G_*(T)=T^3-T .
\]
Substitution of $U=(T-\iota)/(T+\iota)$ gives
$v=-25G_*(T)/F(T)$, since the numerators of $U^4-1$
and $aU^4-b$ over $(T+\iota)^4$ are respectively
$-8\iota G_*(T)$ and $8\iota F(T)$. In particular $T$
is already the ratio in the original Gaussian row. No new
global metric or target is being introduced. The two short
targets are $T=0,\infty$, and the two targets of height
$(\log 2)/2$ are $T=\pm1$.

For $v$ a unit or of negative valuation put
$\rho=25(1-1/v)$ and $z=T-1$. The monic equation becomes
\begin{equation}\label{sh11:poly}
 z^4+(26-\rho)z^3+(66-3\rho)z^2+(36-2\rho)z-4=0 .
\end{equation}

Suppose first $n=7$. Lemma~\ref{sq10:two} gives $\nu(v-1)=1/6$
and $\nu(\mathcal L(v-1))\ge-7/6$. Thus $\nu(\rho)=1/6$
and $\nu(\partial\rho)\ge-1$. The coefficient valuations
in \eqref{sh11:poly}, from constant to leading, are
$2,7/6,1/6,1/6,0$. The lower polygon has vertices
$(0,2),(2,1/6),(4,0)$, giving two roots at depth $1/12$ and two at $11/12$.
At depth $1/12$ the derivative of the polynomial with respect
to $z$ has valuation $1/3$. Its term $3(26-\rho)z^2$
is uniquely minimal. The coefficient of $\partial\rho$
is $-z(z+1)(z+2)$ of valuation $1/6$. Differentiation
modulo integral errors therefore gives
$\nu(\partial z)\ge -1+1/6-1/3=-7/6$.
Rotating $U$ by $\iota$ sends $T$ to $-(T+1)/(T-1)$
and hence $z$ to $-2(1+z)/z$. This bijects the two shallow
roots with the two deep ones. In the latter expression the
three logarithmic coefficients have valuations at least
$-1,-7/6,-7/6-1/12$, respectively. The derivative valuation
at depth $11/12$ is thus at least $11/12-5/4=-1/3$.

For the shallow rows take $D=7/6$. For the deeper ones the
zero-weight score at the diagonal is at least
\[
 S_*=u_{12}+\tfrac53 u_{22}+u_{21}-\lambda/3 .
\]
In fact the proof of Lemma~\ref{hot19:pair} gives one unit
for both $12$ and $21$ with $c=11/12$, $D=1/3$.
For $22$ read the lower slot first. Write $\tau=T-1$,
$d=(-\nu(\partial\tau))_+\le D$. In its kernel the input
bounds are $c+d,d$. Thus the first upper pivot saves at least
$\min(1,c+2d)$ and its second pivot is integral. For
$d\le1/6$ the total saving is at least
$2(D-d)+\min(1,c+2d)+D\ge5/3$.

If $d>1/6$, after imposing the upper first equation write
$\varphi V_1+\langle\tau\rangle\varphi W_1=\xi B$ in the
Witt ring of Section~\ref{dh:sec} for the two inputs $V_1,W_1$.
Their tilt reductions have valuations at least $1,d$,
respectively, by the lower kernel bounds and the evaluation
congruence modulo two. Frobenius doubles both valuations.
Since $\xi$ reduces to an element of valuation one, the
reduction of $B$ has valuation at least
$\min(2,c+2d)-1\ge d$. Thus both $\theta B$ and
$(\partial\tau)\theta_1 W_1$ have valuation at least $d$.
The saving is at least $2(D-d)+1+D+d=2-d\ge5/3$.
There are twelve rows of each depth. The charge for $n=7$
is bounded by
\[
 7s_5-17+14\lambda-12Q_2-12S_*<-6.1122 .
\]

At $n=8$ all sextic roots are unramified with $\rho$ a unit.
The two simple charts described below give integral derivatives
and hence a charge at most $8s_5-18$.

It remains to treat $n>8$ with $d=n-8\ge1$.
At the rational sextic root of order $d$ there are four rational
lifts over $\Q_2$ with contacts $d,d,d+1,d+1$.
The equation $vF(T)+25G_*(T)=0$ has simple roots in
reduction at zero and infinity. For the second use $1/T$
and multiply the equation by $T^{-4}$. In either chart the
constant term is $v$ and the linear coefficient a unit.
The lifts consequently have valuation $d$.
In the chart $T=1+2w$ divide the equation by four to get
\[
 v(4w^4+2w^3-9w^2-7w-1)+25w(w+1)(2w+1)=0.
\]
The roots $0,-1$ of the reduction are simple, and the
factor multiplying $v$ is a unit at both. Thus one of
$w,w+1$ has valuation $d$ and the other is a unit.
This yields depth $d+1$ at the corresponding diagonal.

A rational coordinate at depth $j$ has derivative valuation
at least $j-1$, or $j$ for even $j$ by the logarithmic rule.
Among $d,d+1$ only the odd depth can fall short of
$4j/5$, by at most $4/5$ on each of two rows.
The four scores sum to at least $ds_5-8\lambda/5$.
On the remaining five sextic roots the parameter $\rho$ is
a unit with $\nu(\partial\rho)\ge\min(0,d/5-1)\ge-4/5$.
Modulo the maximal ideal the polynomial in $z$ is
$z^2(z^2+\bar\rho z+\bar\rho)$. Its nonzero roots are
simple. With $z=2w$ divide \eqref{sh11:poly} by four before
reducing. The resulting polynomial is
\[
 4w^4+2(26-\rho)w^3+(66-3\rho)w^2+(18-\rho)w-1.
\]
Its reduction $\bar\rho(w^2+w)+1$ also has two simple roots.
In either chart, integral differentiation and the unit
ordinary derivative give the lower bound $-4/5$ on the
derivative of its variable. Returning from $w$ to $T=1+2w$
raises the negative bound by one up to integral errors.

On the ten rows with $z=2w$ use the diagonal with zero
weight. Each paired pattern saves at least one upper unit
because $c\ge1$ and the derivative is integral. Indeed for
$22$ read the lower slot first. Its first kernel gives the
first input valuation at least one, so the first upper reading
vanishes modulo two and the second is integral. For $12,21$
use Lemma~\ref{hot19:pair} and its proof. Thus the charge is
at most
\[
 8s_5-18+\tfrac{48}{5}\lambda-10(u_{12}+u_{22}+u_{21})<-6.1122.
\]
\end{proof}

\subsection{Averaging the two Gaussian places at five}

The Gaussian matrix is unimodular at five. At the embedding
where $\nu(a)=0$ and $\nu(b)=2$ we have $\nu(a-1)=1$.
The other embedding interchanges $a,b$. Since the sextic in
$v$ is rational, the same six roots can be used at both places.
For fixed $v$ the second parameter is exactly $1-t$. In an
extension containing all the marks each of the two embeddings
has total local degree weight $1/2$. Thus we can use positive
weights at the second embedding on lifts which only receive
zero weight at the first.

\begin{lem}\label{sq10:five}
With the respective profiles,
\[
 \mathcal S_5^+\ge m_5s_{k_5}+1.69303,\qquad
 \mathcal S_5^-\ge n_5s_5-10\lambda .
\]
\end{lem}
\begin{proof}
Take $\nu(5)=1$ and write $m=m_5,n=n_5,j=j_5$.
First suppose $\nu(t)=d>0$ and
$\nu(\mathcal L(t))\ge-\delta$ with $\delta\ge0$.
The four lifts of $t$ at the first embedding have derivative
valuation at least $d/4-\delta$, since four is a unit.
Their total zero-weight loss is at most
$4\lambda(\delta-d/4)_+$. At the other embedding lift
$(U')^4=1-t$ at the four distinct fourth roots of unity.
Each primitive contact has depth $d$ and derivative valuation
at least $d-\delta$. Indeed if $\xi$ is its target, the
difference $U'-\xi$ is $-t$ times the inverse of the unit
$\sum_{i=0}^3 (U')^{3-i}\xi^i$. The logarithmic multiplier
of $U'-\xi$ in the factored fourth-power equation is a unit,
with remaining terms integral because the centre is unramified.
The unimodular change to the measured chart has the same
property. Consequently the second group
of four contributes at least
\[
 d s_k-4\lambda(\delta-d/k)_+ .
\]
All these statements are before division by two. The roles may
also be reversed.

For the reverse cover $t'=t/(t-1)$ the opposite embedding gives
$1/t'$. In every application with $\nu(t)=d>0$ below we have
$\delta\le d$. Thus $\partial t$ is integral and $1-t$ is a
unit with integral logarithmic coefficient. The reverse
parameter has the same depth $d$ and logarithmic bound, so
each embedding costs at most $4\lambda(\delta-d/4)_+$ on
these four rows after inversion if needed.

If $m=n=j=0$, there is a simple unramified root with
$\nu(v)=\nu(v-b)=2$. Both $t,1-t$ are unramified units
and its lifts cost nothing. The five other roots are units
with $v-1$ a unit. Differentiating the sextic at them gives
$\nu(\partial v)\ge-1$, since $\nu(f'(v))=1$ by
$1-f=H^2/(256v)$, $2vH'-H=5(v-1)^3$. Indeed $H(v)$ is a
unit here. Thus $d=2$ and $\delta=1$ suffice, by
$t=-b(1-a/v)/(a-b)$. Taking $k=2$ yields the lower bound
$(10s_2-10\lambda)/2>1.69303$.

Thus the twenty reverse lifts cost at most $10\lambda$.
The simple root has both parameters unramified units.

For $j>0$ we have $j\ge2$. Put $r=\nu(v)\ge0$ by the monic
equation. In $H(v)^2=256v(1-y)$, $r<1/3$ would give
$6r=r+j$ and $r>1/3$ would give $2=r+j$, both impossible.
Thus $r=1/3$.
Thus $d=5/3$. The field of $v$ has tame index $e=3$ or $6$.
After an unramified enlargement choose $\pi^3=5$ by taking a
cube root of the unit $5/\varpi^e$ for a uniformizer
$\varpi$. We have $t=\pi^5 u$ with $u$ a unit there.
The tame unit estimate gives
$\nu(\mathcal L(u))\ge1/e-1\ge-5/6$, and
$5\mathcal L(\pi)$ is integral. Thus $\delta=5/6$ suffices.
The first groups lose at most $24(5/12)\lambda$ and the second
gain at least $6(5/3)s_2$. The average has the same bound.

The reverse charge is at most $24(5/12)\lambda=10\lambda$.

If $n\ge5$, multiply the sextic by $1/y$ and lift near zero.
The simple root has order $n+2$ and belongs to $\Q_5$.
Both forward parameters have order $-n$ there. The inverse
lifts have order $n/4$ in a tame extension and cost nothing.
In the reverse cover $t'-1$ has order $n$ at this root, so
its four simple lifts contribute at least $ns_5$. The remaining
five sextic roots have order $-n/5$ and degree at most five.
By Lemma~\ref{r8:different},
$\nu(\partial(a/v))\ge\min(0,n/5-2)\ge-1$.
For $t=-b(1-a/v)/(a-b)$ use $(d,\delta)=(2,1)$, which gives
the forward gain $5(s_2-\lambda)>1.69303$ and reverse charge
at most $10\lambda$ on those roots.

Finally let $m\ge4$. The unramified root with
$\nu(v)=2$, $\nu(v-b)=m+2$ has $\nu(t-1)=m$.
Its measured lifts contribute at least $ms_{k_5}$ at the first
embedding, and the tame lifts of $1-t$ cost nothing at the
other. The reverse
fourth roots at the simple root have integral inverses of
order $m/4\ge1$, hence no loss. On the other roots put
$r=\nu(v-1)$, $r'=\nu(v-a)$. Then $4r+r'=m$ and
$d=2+r'$. When $m=4$, the relation $\nu(a-1)=1$ forces
$r=r'=4/5$. We need a more precise estimate for this wild
branch. Write
\[
 w=v-1,\qquad \eta=(a-1)/w,\qquad z=b/v .
\]
Then $\nu(\eta)=1/5$, $\nu(z)=2$, and
$w^5(1-\eta)(1-z)=-256y$. The local degree of $v$
is at most five after removing the linear factor. Thus
Lemma~\ref{r8:different} gives $\nu(\mathcal L(w))\ge-2$
and $\nu(\partial v)\ge-6/5$ by the integral sum rule.
As $b\in\Q_5$ and $v$ is a unit, this implies
$\nu(\mathcal L(z))\ge-6/5$. Therefore
$\mathcal L(1-z)$ is integral by the sum rule and $\nu(z)=2$.

Apply the logarithmic rule to the factored equation, using
$\mathcal L(1-\eta)\equiv
 -\eta\mathcal L(\eta)/(1-\eta)$ modulo integral errors.
This last identity uses only the integral sum rule and division
by the unit $1-\eta$. We obtain, modulo integral terms,
\[
 \left(5+\frac{\eta}{1-\eta}\right)\mathcal L(w)
 \equiv \mathcal L(-256y)
 +\frac{\eta}{1-\eta}\mathcal L(a-1)-\mathcal L(1-z).
\]
All multipliers used before this congruence are integral.
The right hand side has valuation at least $-1$ by the rational
logarithmic bound. The multiplier on the left has valuation
exactly $1/5$, hence $\nu(\mathcal L(w))\ge-6/5$.
Now $v-a=w(1-\eta)$ gives
$\nu(\mathcal L(v-a))\ge-6/5$. Moreover
$\nu(\partial v)\ge4/5-6/5=-2/5$ by the sum rule.
Hence $\delta=6/5$ suffices for $t$.
Here $d=14/5$ and $d/\delta=7/3$. The reverse loss is at
most $10\lambda$. At the forward embeddings the first groups
lose at most $10\lambda$ and the second gain at least $14s_{7/3}$.
After crediting the simple root, the excess over $4s_4$ is
at least
\[
 (14s_{7/3}-10\lambda-4s_4)/2>1.766 .
\]

If $m\ge6$, the substitution $v=1+5x$ gives, after division
by $5^5$, one simple nonzero residue root and a factor of
degree four. On the former $r=1$ and $r'=m-4$, and on the
latter $r>1$, $r'=1$. All five lifts are tame, so
$\delta=1$ works. The four depths three give $12s_3$ at the
second embedding. The last depth $m-2$ gives at least
$(m-2)s_{k_5}-8\lambda/k_5$ there, since $k_5\le m$.
At the first embedding the total loss is at most $5\lambda$
as all five depths are at least three. Including the simple
root, averaging and subtracting $ms_{k_5}$ leaves at least
\[
 (12s_3-5\lambda-2s_6-8\lambda/6)/2>3.407 .
\]
For the reverse cover four sextic roots have depth three and the
last has depth at least four, with $\delta=1$, so even
$5\lambda$ suffices. These cases exhaust the possible orders.
\end{proof}

\subsection{What the comparisons give for the input height}
We combine the local estimates only within the cover for which
each was proved. Write $p_*=\log_2P$, $n_*=\log_2N$,
$h=\log_2\max(A,C)$ and $R_*=N/P$. Define the excess
\[
 E_N=(s_6-s_4)\sum_{p:\,m_p\ge6}m_p\log_2p.
\]
Applying \eqref{pw:sum} with Lemmas~\ref{sq10:two},
\ref{pw:rev2} and~\ref{sq10:five} gives
\begin{align}
 .088577030\,n_*+E_N
 &<(p_*-n_*)_++B+24(1-.644029093)\notag\\
 &\qquad+D_2-1.693\log_2 5,\label{pw:nstar}\\
 .126446215\,p_*
 &<(n_*-p_*)_++K(13.472,T_2,10),\label{pw:pstar}\\
 K(B,T,d)&=B+24(1-.638583277)+T\notag\\
 &\qquad +d\cdot.416524524\cdot2.3219281.\notag
\end{align}
Only use \eqref{pw:nstar} when $R_*\ge2$, rounding $1.69303$ down to $1.693$ and using $B=12.509$,
$12.238$ or $11.725$ at lower thresholds $2,4,32$ respectively.
The reverse estimate holds throughout.
On any interval of the second real table the corresponding
$B$ can replace the real constant in \eqref{pw:nstar} or
\eqref{pw:pstar}, retaining $1.69303$ in the former by
Lemma~\ref{sq10:five}. Let $e=[J\text{ odd}]$
and $r=\min(A,C)/\max(A,C)$. Then
\[
 R_*=(1\pm r)^2/(4r),\quad p_*=2h+\log_2 r+2e,\quad
 n_*=2h+2\log_2(1\pm r)-2(1-e).
\]
If $R_*\ge X\ge2$, the minus sign forces $r<1/(4X)$,
and the plus sign only increases $n_*$. Thus for $E\le E_N$
and $D\ge D_2$,
\begin{equation}\label{pw:forward}
 h<\frac{B+24(1-.644029093)+D-E-1.693\log_2 5}{2\cdot.088577030}
     +1-e+\log_2\frac{4X}{4X-1}.
\end{equation}
Conversely, if $R_*\le X$ with $X\ge1$ then
$r^{-1}+r\le4X+2$ and
\begin{equation}\label{pw:reverse}
 h<\tfrac12\left(\frac{K(13.472,T_2,10)+\log_2 X}{.126446215}
             +\log_2(4X+2)-2e\right).
\end{equation}
In \eqref{pw:forward} one may use $D=10.407444$ and $e=1$
for both parities, since $9.812913+2\cdot.088577030<10.407444$.

\section{Progressions from the linear factor}\label{integrated:bridge}
Return to the signed bases $x>|y|>0$ with $\gcd(x,y)=1$.
For a putative powerful $J=x^5+y^5$ take
\[
 A=x^5,\quad C=|y|^5,\quad h=5\log_2 x,\quad R_*=J^2/(4AC).
\]
As in Lemma~\ref{integrated:factor}, factor the output by writing
\[
 u=x+y,\qquad D=x^4-x^3y+x^2y^2-xy^3+y^4,
 \qquad D=5^{[5\mid u]} q w^2.
\]
Here $q$ is squarefree and supported on primes congruent to one
modulo five. Because $\gcd(u,D)\mid5$, every prime of $q$
has order at least three in $D$, and $u$ is powerful outside five.
Consequently $D/(5^{[5\mid u]}q^3)$ is a square and
$u=f a^2 b^3$ with $f=1$ or $5$ and positive $a,b$.

\subsection{The square case before the progression search}
The first comparison uses only $q^3\mid J$ and the fact that
$q$ is odd. Indeed $q^6\mid N$, so
$E_N\ge6\cdot.06204\log_2 q$. With $X=32$,
\eqref{pw:reverse} gives $h<130.524$ if $R_*\le32$.
With the same threshold and $B=11.725$, \eqref{pw:forward}
gives the following upper limits when $R_*\ge32$.
\[
\begin{array}{c|ccc}
 \text{lower bound on }q&1&11&211\\\hline
 h<&150.981&143.712&134.757
\end{array}
\]
We use these columns in succession. The first gives $x<2^{31}$
for every $q$, before any test of the squarefree part.

\begin{lem}\label{pw:square}
In the range $x<2^{31}$ a powerful output as above has $q>1$.
\end{lem}
\begin{proof}
Suppose $q=1$. Apply the quadratic case at five of
Liu \cite[Theorem~1.1 and Section~7]{pw:liu} to
$D=5^{[5\mid u]}w^2$. Its nonvanishing and coprimality
conditions hold since $xyu\ne0$, and $x>|y|$ excludes the
trivial equal pair. Thus $5\nmid u$ and, on
\[
 E:\ V^2=U^3-5U^2+5U,\quad P_0=(5,5),\quad
 (U_m,V_m)=mP_0,
\]
one has $U_m/V_m=a_m/b_m$ in lowest terms, $b_m>0$,
for some $m\ge2$, with
\[
 g_m=\gcd(b_m+a_m,b_m-a_m),\qquad
 x=(b_m+|a_m|)/g_m,\quad u=2b_m/g_m .
\]
In particular with $v=x-y$ the abscissa satisfies
$v^2U_m^2-(5v^2+u^2)U_m+5v^2=0$.
The rational root test gives $H(U_m)\le5v^2<20x^2$,
where $H(a/b)=\max(|a|,|b|)$ in lowest terms.

For completeness we give the bound on the index. Write
$h_U(Q)=\log_2 H(U(Q))$, with $H(\infty)=1$.
Duplication sends $a/b$ to the ratio
\[
 (a^2-5b^2)^2 : 4ab(a^2-5ab+5b^2).
\]
For a primitive pair the gcd divides $100$. An odd common
prime outside five would require $a\equiv2b$ and $a^2\equiv5b^2$,
which is impossible. At five the first entry has order two
when divisible by five, and at two the second has order two
when the first is even. The larger absolute value before
cancellation lies between $H^4/16$ and $44H^4$, where
$H=\max(|a|,|b|)$. The lower estimate is immediate for
$|a|\le|b|$ or $|1-5(b/a)^2|\ge1/4$. Otherwise
$3/8<|b/a|<1/2$ and the second entry suffices.
Hence $|h_U(2Q)-4h_U(Q)|<11$.
The limit $\mathcal H(Q)=\lim_{j\to\infty}4^{-j}h_U(2^jQ)$
is quadratic by \cite[Theorem~VIII.9.3]{pn9:sil}, with the fixed
normalization factor for binary abscissa heights. Telescoping
gives $|\mathcal H-h_U|<11/3$. Since $U(4P_0)=121/16$,
\[
 \mathcal H(P_0)\ge(\log_2 121-11/3)/16>1/5,\qquad
 m^2/5<\log_2(20x^2)+11/3<71 .
\]
Thus $m\le18$. Rational addition gives $x\ge2^{31}$ for
$9\le m\le18$. For $2\le m\le8$ the values of $u$ in order are
\[
 2,\ 19,\ 158,\ 181,\ 64958,\ 2165881,\ 40419202.
\]
In these entries the primes $2,19,2,181,2,619,2$, respectively,
occur to order one, contrary to powerfulness outside five.
\end{proof}

\subsection{The remaining small squarefree parts}
The second height column now gives $x<2^{29}$, since the first
eligible prime is eleven. The next lemma checks the ten small
prime cases at this larger threshold. We retain the earlier
$27$-bit calculation as an independent check in the overlap.

\begin{lem}[Small squarefree parts, computational]\label{pw:smallq}
If $x>|y|>0$, $\gcd(x,y)=1$, $x<2^{27}$ and $x^5+y^5$ is
powerful, then $q\ge211$. For $q>1$ the same conclusion
holds with $x<2^{29}$.
\end{lem}
\begin{proof}
The two smallest eligible primes have product $11\cdot31>211$.
Thus below $211$ the only choices are $1$ and the ten primes
\[
 11,\ 31,\ 41,\ 61,\ 71,\ 101,\ 131,\ 151,\ 181,\ 191.
\]
Generate the $46029$ distinct integers $u=f a^2 b^3<2^{28}-1$
as above. This range suffices since $u\le 2x-1\le2^{28}-3$.
Put $F=5^{[5\mid u]}$, $Q=q^3$ and
\[
 P(X,U)=U^4-5X(U-X)\big(U^2-X(U-X)\big).
\]
Expansion gives $D=P(x,u)$. For $q>1$ we have $q\nmid u$,
so $Q\mid D$ requires $x\equiv tu\pmod Q$ with
$P(t,1)\equiv0\pmod Q$. Testing all $0\le t<Q$ gives four
residues per prime. For $q=1$ there is a single unrestricted
progression. In each case start at the least $x_0>u/2$ in the
class and take $x=x_0+iQ<2^{27}$ for $i\ge0$.

To test the necessary condition $D=FQz^2$, use the primes
\[
 7,13,17,19,23,29,37,43,47,53,59,67,73,79,83.
\]
Each such $p$ is prime to $Q$. Modulo $p$, set
$U=u/Q$ and $X=x_0/Q+i$. By homogeneity,
\[
 P(X,U)=D/Q^4\in Fq\,\{z^2:z\in\mathbf F_p\},
\]
since $Q^{-3}=q(q^{-5})^2$. Discard a residue only if this
test fails or $U=X=0$, which violates coprimality.
For each block of $512$ consecutive indices the code intersects
the fifteen bit vectors for these tests, advancing each initial
residue by $512$ modulo its prime. Remove $x=u$ and indices
outside the interval, then check $D/(FQ)$ by integer squaring
and $\gcd(x,u)=1$. The initial root estimate is corrected in
both directions. All quartics fit in signed $128$-bit integers
since $D<5\cdot2^{108}$.
\[
\begin{array}{c|r|r|r}
 q &\text{positions before removing }x=u&\text{retained}
   &\text{primitive squares}\\\hline
 1&4104568989858&132808295&0\\
 1<q<211&11887178557&256348&0
\end{array}
\]
For the second assertion take $x<2^{29}$ and $u<2^{30}-1$
throughout the same loop, omitting $q=1$. There are $92592$
distinct $u$, $95604241008$ progression positions and
$2061910$ retained pairs before exact squaring. The quartics
are below $5\cdot2^{116}$ and the intermediate products
$u^4$ and $5x(u-x)(u^2-x(u-x))$ have absolute value below
$2^{124}$. The last column is again zero.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hyp:f}]
The two comparisons were derived in Section~\ref{pw:gauss}.
The first column above gives $x<2^{31}$, so
Lemma~\ref{pw:square} excludes $q=1$. The second gives
$x<2^{29}$, so Lemma~\ref{pw:smallq} gives $q\ge211$.
The third now yields $h<135$ in both ratio ranges.
\end{proof}

\subsection{Prime-cube progressions and the signed cutoff}
We now have $x<2^{27}$. For larger squarefree parts the congruences can be solved one prime
at a time, avoiding a search through all residues modulo $q^3$.
For each $p\mid q$, the element $-x/y$ is a nontrivial fifth root
$t$ modulo $p^3$. Conversely the necessary congruence for $x$ at
such a root is
\[
 x\equiv u t/(t-1)\pmod{p^3}.
\]
Generate the four roots by taking a nontrivial fifth root modulo $p$,
raising it to $p^2$ modulo $p^3$ and taking powers one through four.
Combine the residues of $t/(t-1)$ by the Chinese remainder theorem.
For each $0<u<2^{b_0+1}$ of the displayed form and each such residue,
enumerate the progression in $u/2<x<2^{b_0}$, skipping $x=u$.
Form $D$ and verify the square cofactor by exact integer comparisons.
We use all $211\le q<2^k$ with $q$ squarefree on these primes,
without preliminary coprimality restrictions. To see that the lift is correct,
a nontrivial root $t_0$ modulo $p$ has $t_0^5=1+pz$.
The binomial expansion gives $(1+pz)^{p^2}\equiv1\pmod{p^3}$ and
$t_0^{p^2}\equiv t_0\pmod p$. The derivative $5t_0^4$ is a unit,
so these lifts exhaust the nontrivial roots. The factor $t-1$
is invertible and $-x=t(u-x)$ gives the stated residue. Enumerating
the progressions and allowing nonprimitive pairs explains the
nonzero square counts. The complete counts are
\[
\begin{array}{rr|rrr|rrr}
 b_0&q< &\#u&\#q&\#\text{residues}&\#D&\#\text{squares}&
 \#\text{primitive}\\\hline
 27&2^{17}&46029&4019&29588&11610336&369&0\\
 24&2^{19}&16091&14834&118664&506289&73&0
\end{array}
\]
The congruence modulus is below $2^{57}$, and modular products
fit in unsigned 128 bits. The quartic is positive and below
$5\cdot2^{108}$, so the root lies below $2^{57}$. No filtering
of nonprimitive entries precedes the square test.

To pass from this search to the signed test, use
\eqref{pw:forward} with $E=6\cdot .06204\,k$ once $q\ge2^k$,
for $k=17,19$. When $R_*\ge4$ take $X=4,B=12.238$, and take
$e=1,D=10.407444$ for both parities since
$9.812913+2\cdot.088577030<10.407444$. For an even output
at $2\le R_*<4$ take $X=2$, $e=0$, $D=9.812913$ and
$B=12.509$.

In the remaining cases use \eqref{pw:reverse} with
$T_2=-4.69704$ for even output or $-6.1122$ for odd output.
Direct substitution, with upward rounding of the final ceilings
on $h=5\log_2 x$, gives
\[
\begin{array}{l|r|rr}
   & X& k=17&k=19\\\hline
 R_*\ge4 &4&118.236841&114.034397\\
 J\text{ even},\ 2\le R_*<4 &2&117.510108&113.307664\\
 J\text{ even},\ R_*<2&2&112.855915&112.855915\\
 J\text{ odd},\ R_*<4&4&110.638267&110.638267
\end{array}
\]
The first progression test excludes every squarefree $q$ in
$[211,2^{17})$ since a primitive pair must produce a square and
the last column is zero. Thus $q\ge2^{17}$, which permits $k=17$.
Taking the largest ceiling across all four rows gives
$h<120$ and $x<2^{24}$. The signed test of Section~\ref{integrated:fifth} therefore excludes the pair.
The second progression test provides a further check. In the
smaller range $x<2^{24}$ its empty primitive column forces
$q\ge2^{19}$. Substituting $k=19$ gives $h<114.04$ and hence
$x<2^{23}$. This proves the fifth-power assertion of
Theorem~\ref{fronta}.

\section{Equal powers and the threshold at four}\label{fifth:large}
The two comparisons now lead to finite intervals for the larger
base. At exponents at least six the interval is small enough to
test both signs directly, without the cyclotomic filter.

\begin{proof}[Proof of Theorem~\ref{fronta}]
For $m=5$ set $x=a$ and take $y=b$ or $y=-b$.
Proposition~\ref{hyp:f} and the searches in
Sections~\ref{integrated:fifth} and~\ref{integrated:bridge}
exclude a powerful output in both cases.

Let $m\ge6$. Each positive order in $A=a^m$ and $C=b^m$ is at
least six. Both integers are positive, $A>C$, and coprimality
of the bases gives $\gcd(A,C)=1$. If either signed value were powerful, Theorem~\ref{dh:height}
would give $A<2^{66.06}<2^{67}$. In this range $a\ge2$
implies $6\le m\le66$. It is therefore enough to perform the
following small finite verification, independent of the general
full-integer tests used below.

For each $m$ from $6$ through $66$, successively form $a^m$ by
integer multiplication, stopping at the first $a$ with $a^m\ge
2^{67}$. For each earlier $a$ take $1\le b<a$ with $\gcd(a,b)=1$.
Test both positive values $a^m\pm b^m$. For each residual $R$
of either value, remove the whole power of the next trial prime
$p$ if $p^5\le R$, rejecting order one. When $p^5>R$, all remaining
primes are at least $p$ so there are at most four factors counted
with multiplicity. A powerful residual must be a square or a cube,
including $1$, since the only nonempty multiplicity patterns are
$(2),(3),(4),(2,2)$. Conversely a square or cube at this point
certifies powerfulness. Exact integer checks after root estimation
make this decision independent of floating-point rounding.
All initial values are below $2^{68}$ and the prime list through
$2^{20}$ more than suffices. The largest base at $m=6$ is
$2298$. The function \texttt{higher} in the accompanying check
gives
\[
 \#(m,a,b)=1\,830\,697,\qquad
 \#\text{signed values}=3\,661\,394,\qquad
 \#\text{powerful values}=0.
\]
Thus each sign has a simple prime divisor, proving Theorem~\ref{fronta}.
\end{proof}

A prime exponent makes the order of the simple divisor
particularly transparent. This gives prescribed orders for
certain rational bases without an asymptotic height threshold.
For $p\nmid ab$, write $\operatorname{ord}_p(a/b)$ for the
multiplicative order of $ab^{-1}$ modulo $p$.

\begin{cor}[Orders at a prime exponent]\label{pw:orders}
Assume the inputs of Theorem~\ref{fronta} at a prime $q\ge5$.
For coprime $a>b\ge1$, the following implications hold.
\[
\begin{array}{c|c|c}
 \text{condition}&\text{simple divisor}&\operatorname{ord}_p(a/b)\\ \hline
 \operatorname{sp}(a-b)\mid q&p\parallel a^q-b^q&q\\
 \operatorname{sp}(a+b)\mid q&p\parallel a^q+b^q&2q
\end{array}
\]
In each applicable row such an odd prime $p$ exists, and
$v_p(a^{p-1}-b^{p-1})=1$. In particular a powerful linear
factor gives the corresponding order for every prime $q\ge5$
under the indicated inputs. The prime may depend on $q$.
\end{cor}
\begin{proof}
Write $c=b$ in the first row and $c=-b$ in the second.
Take a simple prime divisor of $a^q-c^q$ by
Theorem~\ref{fronta}. It divides neither base. If it divides
$a-c$, it must divide that factor simply, hence must be $q$.
But when $q\mid a-c$ the quotient by $a-c$ is congruent
to $q c^{q-1}$ modulo $q$, contradicting simplicity.
Thus $a/c$ has order $q$, so $p$ is odd and $q\mid p-1$.
Multiplication by $-1$ in the second row gives order $2q$,
since $q$ is odd. With $t=(p-1)/q$, the quotient of
$a^{p-1}-c^{p-1}$ by $a^q-c^q$ is congruent to
$t c^{q(t-1)}\not\equiv0\pmod p$. Since $p-1$ is even,
this is the claimed valuation for the positive bases.
\end{proof}

For example, $a=5$ and $b=4$ meet both conditions since
the two linear factors are $1$ and $9$. For each prime
$q\ge5$ the orders $q$ and $2q$ require distinct witnesses.
The argument uses the equal-power theorem alone. For a lower bound
on the number of orders shared by many rational bases,
\cite[Theorem~H]{pw:neighbour} uses a separate Witt argument.

The two coprime examples below at exponent four come from \cite{eg,w15:simple}. Direct multiplication gives
\begin{align*}
1322049209^4+427511122^4&=17^3\cdot73993169^2\cdot338837713^2,\\
10113607^4-4319999^4&=6\cdot41056761311940^2 .
\end{align*}
In the second identity $6$ divides the number being squared. Thus both signs can give powerful outputs at four.

\section{The residual direction for mixed powers}\label{mixed}
To pass from equal to unequal exponents, we first use the minimum
prime orders of the inputs. Divisibility of the orders by the
exponents then gives a stronger restriction at two.

\begin{prop}[Reduction without exclusions for mixed powers]\label{pw:split}
Let $a,b$ be coprime positive integers, $4\le r\le s$ integers
and $r+s\ge10$. Use the inputs of
Theorems~\ref{fronta} and~\ref{frontd}, the fourth-full case at distance one
\cite[Proposition~7.3]{pw:neighbour}, and
\cite[Corollary~7.3]{Beal9} and \cite[Theorem~1.4]{Hotta9}.
If a positive $J\in\{a^r+b^s,|a^r-b^s|\}$ is powerful, then
$a,b>1$, and the following are necessary.
\begin{enumerate}
\item $J$ has a prime of order two and a distinct prime of odd
order at least three.
\item Either $r=4$, $s\ge6$ and some odd $p$ satisfies $p\parallel a$,
or $r=5$, $s\ge6$, $5\nmid s$ and some $p\ne5$ satisfies $p\parallel a$.
\end{enumerate}
\end{prop}
\begin{proof}
The perfect-power obstruction follows directly from Hotta's
classification. If $J=z^t$ with $t\ge2$, then
$1/r+1/s+1/t\le1/4+1/6+1/2<1$. The three values form a primitive
sum in some order. In \cite[Table~1]{Hotta9} the unit row has
other exponents three and two. In each of the other nine rows
the displayed bases have prime orders with gcd one, as direct
division verifies. Hence their displayed exponents are maximal.
Only two rows have two exponents at least four, namely
$2^5+7^2=3^4$ and $3^5+11^4=122^2$. In each the two exponents
sum to nine. This proves the perfect-power assertion for both
signs independently of the mixed inputs.

If $J$ were cube-full, \cite[Corollary~7.3]{Beal9} would force
a prime of order three in each of two distinct terms. Neither
input has such an order. Thus a powerful $J$ has an order two,
and being nonsquare it has an odd order as well.
A unit input would give a powerful neighbour of a fourth-full
integer larger than one, or $J=2$. The first alternative is excluded by
\cite[Proposition~7.3]{pw:neighbour}, using the relative
comparison \cite[Theorem~10.2 and Lemma~10.3]{ASH9}
and the separate test below $2^{68}$. Alternatively the
rational route through \cite[Corollary~C]{pw:neighbour}
suffices, since each exceptional cube has a prime of order
three. Only the chosen route is needed.

Theorem~\ref{fronta} excludes $r=s=5$ and also $r=5$ with
$5\mid s$, by replacing $b$ by $b^{s/5}$. For $s\ge6$
every order on $b^s$ is at least six. Thus by
Theorem~\ref{frontd} an order $rv_p(a)<6$ not divisible by $p$
must occur on the other input. It has $v_p(a)=1$ and
$p\nmid r$, proving the two alternatives. The proof of
Theorem~\ref{frontd} in Section~\ref{extra:six} uses only
the dihedral comparison and its own tests.
\end{proof}

Proposition~\ref{pw:split} gives useful information even without
the exclusions for mixed powers. We now prove the corollary
directly, so it needs neither the unit-distance classification
nor the enlarged test in Theorem~\ref{frontd}.

\begin{proof}[Proof of Corollary~\ref{frontb}]
Set $A=a^r$, $C=b^s$. If a positive output is powerful,
Lemma~\ref{hyp:m} reduces the problem to $r=4$ and $s=6,7$.

When $s=7$, $A$ is fourth-full and $C$ is seventh-full. Use the
$(4,7)$ assertion of \cite[Theorem~B]{reflection} on the given
sign. Its inputs include the initial reductions, the local
comparisons and coverage of the projected lists. The sum uses
the averaged reflection rule and the finite test in
\cite[Exhausting the reflected sum at seven]{reflection}.
For a difference the larger list and the sieve in
\cite[The remaining difference at seven]{reflection} suffice
without that rule. Each sign gives a contradiction.

For $s=6$ apply \cite[Lemma~2.2, Orientation for exact powers]{reflection}
to $A=a^4$ and $C=b^6$. It gives odd bases and $J=A-C>0$.
We recall the scope of the inputs. The preliminary parity and
orientation tests need only be used at orders
\[
 v_2(A)=4v_2(a),\qquad v_2(C)=6v_2(b).
\]
A sum of odd inputs is two modulo four. The positive orders
five on $A$ and seven on $C$ allowed in the general forward
difference are impossible here. For the reverse difference it
suffices to use the upper cut $C<2^{109.50}$ and the finite
square test of the cited lemma, since $C=(b^3)^2$.
This application needs no projection count and no exclusion
for arbitrary nonsquare six-full $C$.

If $J=x^2$, then $x^2+b^6=a^4$ with $x,b,a>0$. A common
prime of $x,b$ would divide $a$, so \cite[Theorem~4.1]{zelator12}
excludes the equation. If $J$ were cube-full, the three
pairwise coprime cube-full terms in $J+b^6=a^4$ would include
two distinct terms with a prime of order three by
\cite[Corollary~7.3]{Beal9}. Neither input can supply one.
Thus some prime has order exactly two in $J$. It is odd
because $a^4\equiv b^6\equiv1\bmod8$. Every perfect power
of exponent at least two is either a square or cube-full.
\end{proof}

The output argument applies to any powerful $a^4-b^6>0$ with
coprime bases, independently of the orientation tests. If one
base is even then $J$ itself is odd, so the prime of order two
is again odd. Nonsquareness also forces a distinct prime of odd
order at least three. For the prime $p$ of order two there is
a unique $\epsilon\in\{1,-1\}$ such that
\[
 a^2\equiv\epsilon b^3\pmod{p^2},
 \qquad a^2\not\equiv\epsilon b^3\pmod{p^3}.
\]
Indeed $p$ cannot divide both $a^2-b^3$ and $a^2+b^3$ by
coprimality. For odd bases those factors have greatest common
divisor two. One may have order one at two even when their
product is powerful.

\paragraph{What exact powers leave undecided.}
For this paragraph use both full-integer exclusions at $(5,6)$
and $(4,7)$ in \cite[Theorem~B]{reflection}, with their respective
inputs, and Theorem~\ref{fronta} at five. Both inputs of a
$(2,5,5)$ witness must have minimum order five, since raising
either minimum to six would violate the first exclusion.
If one is an $e$th power, $e>1$, then $e$ divides five and
$e=5$. Both cannot be fifth powers by Theorem~\ref{fronta}.
Hence at least one has an order five and another order at least
six indivisible by five. Likewise a $(2,4,6)$ witness must have
minima exactly four and six. Even with a different assignment
of the three terms the two signatures cannot share a witness.
Indeed two terms would have minima at least five, one of the
three at least six, and every term at least two. Ordering the
minima then gives the excluded $(2,5,6)$.

\section{The exceptional orders below six}\label{extra:six}
Theorem~\ref{fronta} used only exact powers in its last finite
step. The small box invoked in Lemma~\ref{pw:nonrat} is
the independent computation below. To allow arbitrary six-full integers and even some smaller
orders, we regenerate the full lists of inputs and test both signs at every
admissible pair. The input exponents now vary from prime to prime.

\subsection{An exhaustive test at the six-full boundary}\label{sub:r5box}
This calculation isolates the part of the argument that concerns finite sets
of integers. It uses no comparison theorem. In particular the bound in each
row is on the two inputs. We also test sums above that bound.

\begin{lem}[Finite boxes, computational]\label{lem:r5box}
Let $A,C$ be coprime positive integers with $A$ $k$-full and $C$ $\ell$-full.
For $A,C<2^b$ the following table gives the exact number $s$ of positive
powerful values $J$ of the form $A+C$ or $|A-C|$, counted with their
input pairs. When $k=\ell$ identify pairs under exchange.
Here $n_k,n_\ell$ count the two input lists, including the unit.
\[
\begin{array}{ccc|rr|r}
k&\ell&b&n_k&n_\ell&s\\\hline
4&4&56&123936&123936&12\\
4&6&62&367274&19195&0\\
5&5&68&154837&154837&0\\
5&6&72&280705&71198&0\\
5&9&87&2532350&28311&0\\
5&10&88&2928022&17049&0\\
6&6&72&71198&71198&0\\
6&6&80&199006&199006&0\\
6&7&84&330702&104277&0
\end{array}
\]
\end{lem}

\begin{proof}
For each list start with $1$. After choosing $x$, adjoin $xp^m<2^b$
for all primes $p$ larger than the last prime of $x$ and every $m$ at
least the prescribed threshold. A prime sieve up to $2^{\lceil b/k\rceil}$
suffices for both lists. Unique factorization proves completeness and
uniqueness. Equal entries can occur in a primitive pair only at $(1,1)$,
giving $0$ and $2$, so they can be omitted.

Write $N=|a-C|$ with $a=A$ or $-A$, so $0<N<2^{b+1}$. Let
$\mathcal P_b=\{p\text{ prime}:7\le p,\ p^5<2^{b+1}\}$.
If no member divides $N$, strip the factors at $2,3,5$. Otherwise
choose the largest member $p$ dividing $N$ and strip all primes through
$p$. Reject an order one during this removal. In both alternatives the
remainder $D$ has at most four prime factors counted with multiplicity.
Indeed five such factors would give $D\ge 2^{b+1}$. If all orders are at
least two, the only nonempty partitions are $(2),(3),(4),(2,2)$. Thus a
necessary and sufficient test on this remainder is that it be a square
or a cube, including $1$. Conversely, at any cutoff, success of the same
test after stripping with no order one certifies a powerful number.
This permits the two passes to overlap and removes the need to check
maximality of the chosen prime.

\smallskip\noindent\emph{First pass.}
If $N$ is powerful and the prescribed cutoff is five, $N=2^u3^v5^w z^e$ with $e\in\{2,3\}$.
For each indicated exponent take all the moduli in its row.
\[
\begin{array}{c|l}
 e& m\\ \hline
 2&241,409,601,769,1009,1129,1201\\
 3&643,997,1597,2287
\end{array}
\]
For each pair $(e,m)$, forming $\{x^e\bmod m:0\le x<m\}$ verifies
that $-1,2,3,5$ all belong. Closure under multiplication gives the test
on $a-C$ with either sign. Take the intersection within each row and the
union between rows. For a block of at most $512$ consecutive columns, each modulus and each residue of $a$ specify a bit vector of admissible columns.
Bits beyond the last column are zero. The logical operations just
described are applied to these vectors. For a symmetric box only
columns strictly before the row index are tested. Each surviving bit
leads to the stripping test at five, unless the inputs share one
of the first $64$ primes or are equal. The latter case under
coprimality gives only $(1,1)$, with outputs zero and two.

\smallskip\noindent\emph{Prime-indexed pass.}
For each $p\in\mathcal P_b$ put $m=p^2$. A primitive match requires $p^2\mid N$,
with $p$ dividing neither entry. To test both signs, store for $x=A,C$
the representative $r_x$ in $[0,m)$ of $2^{-64}x\bmod m$.
Omit zero residues and group the columns by $\min(r_C,m-r_C)$.
Matching the corresponding key for $A$ gives exactly $r_A=r_C$ or
$r_A+r_C=m$. The first tests the difference and the second the sum.
The two cases are disjoint since $m$ is odd. A hash bucket stores the
entire linked list of its columns, and each member is checked for the
exact congruence. Strip through $p$ at every match.

To compute $r_x$ put $u=-xm^{-1}\bmod 2^{64}$,
$0\le u<2^{64}$. Then $(x+um)/2^{64}$ is an integer representing $r_x$
and is reduced modulo $m$. For all rows, $x<2^{88}$ and $m<2^{36}$, so
$x+um<2^{101}$. All unsigned products for the input lists fit as well,
since each multiplication starts with an integer below $2^{88}$ and
the prime sieve need not exceed $2^{18}$. Inverses modulo a power of
two can be computed from an inverse modulo two by iterating
$t\mapsto t(2-mt)$, since $1-mt(2-mt)=(1-mt)^2$.

\smallskip\noindent\emph{Verification and counts.}
A mask for the first $64$ primes discards shared factors. For an odd
prime $q$, the word $y=xq^{-1}\bmod 2^{128}$ represents an exact
quotient precisely when $y\le\lfloor(2^{128}-1)/q\rfloor$.
In that case $qy$ and $x$ are congruent integers in the same word
interval and hence equal. If $q\mid x$, the ordinary quotient is in
the specified interval, proving the converse. The factor at two is
removed by shifts. A table of all square and cube residues
modulo $64\cdot9\cdot5\cdot7\cdot13$ discards impossible values of
$D$. For each $e=2,3$ the remaining test is integer bisection on
$[0,2^{\lceil(b+1)/e\rceil}]$, since $D<2^{b+1}$.
Euclid's algorithm verifies coprimality at every successful test.

In the first row of the table the two passes return $12$ and
$17$ records respectively. Their union consists of the twelve
triples below, with repeated detections removed. In every other
row each pass returns the empty set. As an independent check
on the input count for the six-full case, use
\[
 x=d^6\prod_{i=7}^{11}b_i^i
\]
with squarefree pairwise coprime $b_i$ and arbitrary positive $d$.
For a prime of order $6t+r$, $0<r<6$, put one copy in $b_{6+r}$ and
$t-1$ in $d$. For order $6t$ put $t$ in $d$. Thus this representation
is unique even when $d$ shares factors with the $b_i$.
\end{proof}

\subsection{What the finite test finds at order four}
At order four, the positive controls in Lemma~\ref{lem:r5box}
also describe the low end of the spectrum of examples.
Here are all the primitive pairs at $A,C<2^{56}$ with both entries
four-full and a powerful output, represented with $A>C$.
The sign column gives $J=A\pm C$. Each entry is factored enough
to check its required multiplicities directly.
\[
\begin{array}{rcr|r}
A&\pm&C&J\\\hline
3^4&-&2^5&7^2\\
2^7 3^4&+&7^4&113^2\\
11^4&+&3^5&122^2\\
3^6 11^4&-&47^4&2^3(23\cdot37)^2\\
113^4&-&2^9 3^4 7^4&7967^2\\
5^4 17^5&-&43^4&29732^2\\
7^4 17^5&+&2^5 19^4&58423^2\\
2^5 3^4 5^4 11^6&+&(7\cdot167)^4&2176561^2\\
3^6(11\cdot47)^4&+&(2\cdot23\cdot37)^4&7776485^2\\
5^5 401^4&-&(29\cdot79)^4&7297558^2\\
(23\cdot313)^4&+&3^5(2\cdot11\cdot61)^4&58941127^2\\
2^{11}(3\cdot7\cdot113)^4&+&(31\cdot257)^4&262621633^2
\end{array}
\]
In particular exactly the first and third rows allow a five-full
entry. They already establish existence for $(2,4,5)$ without any
height hypothesis. These two classical identities are listed in \cite[Introduction]{front:ds}. The fourth row illustrates why a square test on
the full output would be insufficient. No global classification at
order four is implied by the table.

\subsection{Exclusion with two six-full entries and two allowed short orders}
The same dihedral comparison can absorb two short orders on either side. The fifth order at five
has zero logarithmic derivative loss. The fourth order at two has a
positive but affordable loss in the measured position. We write
$\mathcal D_6$ for the set of admissible integers, retaining $D_6(C)$
for the numerical pole charge in Proposition~\ref{dh:prop}.

Explicitly, $\mathcal D_6$ permits exponents at least six, together
with four at two and five at five. Define $\mathcal B_6$ by permitting
also two at two and three at three. We state the finite calculation
for the larger set first. It uses only the two search passes and their coverage proof.

\begin{lem}[Common finite exclusion]\label{r5:common}
For coprime $A,C\in\mathcal B_6$ with $1\le C<A<2^{72}$,
both $A+C$ and $A-C$ have a simple prime divisor.
\end{lem}
\begin{proof}
The enlarged computation \texttt{boundary.cpp} with arguments
\texttt{0 0 72} uses both passes of Lemma~\ref{lem:r5box}.
Start the powers at two, three and five at exponents two, three
and five respectively, and at six elsewhere. Keep each positive
exponent precisely if it is at least six or divisible by its
prime. The least powers increase since $2^2<3^3<5^5<7^6$.
There are $126424$ inputs including one. The first pass tests $33\,943\,996$ signed pairs after discarding
inputs sharing one of the first $64$ primes. The second pass makes
$641\,624\,137$ signed matches and tests $67\,633\,175$ after
the same filter. Neither pass has a coprime hit.
\end{proof}

\begin{thm}[Symmetric exclusion with exceptional orders]\label{r5:six}
Let $A,C$ be coprime positive integers. For each
$p^m\parallel AC$ with $m>0$ suppose that
\[
 m\ge 6\qquad\text{or}\qquad(m\ge4\ \text{and}\ p\mid m).
\]
Then every positive member of $\{A+C,|A-C|\}$ has a prime divisor
of order exactly one. In particular there is no weak sum of signature
$(2,6,6)$, or of any signature dominating it up to permutation.
\end{thm}

\begin{proof}
Equality of the inputs would give $A=C=1$, leaving only $2$ as a
positive output. Exchange the inputs if needed to have $A>C$.
Suppose a positive output $J$ is powerful. For two ordinary
six-full entries, Theorem~\ref{dh:height} gives
$C<A<2^{66.06}$. The row $(6,6,72)$ of Lemma~\ref{lem:r5box}
already rules this out. We prove that the same height cutoff survives
the exceptional orders and then enlarge the finite test.

The only extra prime-order pairs $(p,m)$ are $(2,4)$ and $(5,5)$.
Use $h=3$ and the profile of Theorem~\ref{dh:height}. All marks are
nonrational by $A>C$. We apply the proof of
Proposition~\ref{dh:prop} place by place, replacing its estimates
at the following exceptional orders. At all other primes its local
hypotheses remain valid, including the condition on $J$.

\smallskip\noindent\emph{An order five at five.}
If $v_5(A)=5$, then $\mathcal L(y)$ is integral by the factorization
$y=5^5u$ with $u$ a rational unit at five. At a sixth root of unity
$\omega$, take $t=U-\omega$. The identity $y=t^2 H(t)$ has
$H(0)$ a unit since $5\nmid 6$. Its logarithmic multiplier
$2+tH'(t)/H(t)$ is a unit. Thus $\mathcal L(t)$ is integral and
$\nu(\partial_{\rm W} t)\ge\nu t=5/2$. In the measured chart the
coordinate is $t$ times an unramified unit function. Its logarithmic
coefficient stays integral by the product rule since $\partial_{\rm W} t$
is integral. Hence at the contact $d=5/2$ we may use the derivative
bound $d-d/3$. Two branches at each of the six targets contribute
at least $2d(3g_0+3g_1)=5s$ in total.
If $v_5(C)=5$, use $1/y$ instead. At each pole the corresponding
parameter $W=U$ or $1/U$ satisfies
\[
 1/y=-4W^6/(1-W^6)^2 .
\]
Its logarithmic multiplier reduces to six, a unit at five. Again
$\mathcal L(W)$ is integral, even though $\nu W=5/6<1$.
In a unit chart all zero-weight coefficients are integral and the
pole charge vanishes. Thus $D_6(C)=0$ throughout the enlarged class.

\smallskip\noindent\emph{An order four at two.}
If $v_2(A)=4$, write $U^3=z+w$ as in Proposition~\ref{dh:prop},
with $z^2=1-y$ and $w^2=-y$. Both choices of $z$ lie in $\Q_2$
by Hensel lifting. Choose $\delta=\pm1$ with
$\nu(z-\delta)=3$, using $(z-1)(z+1)=-y$ and the difference
of the two factors. We have $\nu\mathcal L(z-\delta)\ge-1$,
$\nu w=2$ and $\nu\mathcal L(w)\ge-1$. For the last bound,
$2\mathcal L(w)$ is integral because the order of $-y$ is even.
The quotient $b=(z-\delta)/w$ has valuation one and
$\nu\mathcal L(b)\ge-1$, so $\partial_{\rm W} b$ is integral.
Consequently $U^3-\delta=w(1+b)$ has depth two with derivative
valuation at least one. Cubing is unramified here, and $\partial_{\rm W} U$
is integral by the equation $U^3=z+w$. Factoring out the two unit
factors in $U^3-\delta$ and passing to the target chart preserves
the derivative bound as in Proposition~\ref{dh:prop}. Each target
again occurs twice. The reference derivative bound at depth two is
$2-2/3=4/3$, so the total loss is at most
$12\lambda(4/3-1)=4\lambda$.
If $v_2(C)=4$, equation~\eqref{dh:pole} gives
$\nu W=1/3$ and $\nu\mathcal L(W)\ge-1$ since $4-2$ is even.
The zero-weight loss parameter $2/3$ can be increased to $7/6$ to
apply Lemma~\ref{hot19:pair}. The content saves two, giving the
same bound $14\lambda-12Q_2-2$ as for an ordinary even denominator.

These changes leave $B_3$ unchanged. The extra measured cost at two
is less than $10\lambda$, the allowance for order seven in
\eqref{dh:budget}. Thus the upper bound $66.06$ holds for
$\log_2 A$ in every case.

\smallskip\noindent\emph{The enlarged test.}
We count the restricted list and test a larger list containing it.
The only change to the two passes of Lemma~\ref{lem:r5box} is
the input list. Adjoin $2^4$ or $2^m$ for $m\ge6$ at two,
$5^m$ for $m\ge5$ at five, and $p^m$ for $m\ge6$ elsewhere,
always using strictly increasing primes. Early termination at the
first prime whose least allowed power exceeds the residual bound
is valid since $2^4<3^6<5^5<7^6$. This gives the following counts
below $2^{72}$.
\[
\begin{array}{l|r}
\text{exceptional orders present}&\text{integers}\\\hline
\text{neither}&71198\\
\text{four at two only}&8913\\
\text{five at five only}&9922\\
\text{both}&1239\\\hline
\text{total}&91272
\end{array}
\]
For a separate count, strip $2^u5^v$ first. With
$L=2^{72}-1$, sum over the allowed $u,v$ including zero with
$2^u5^v\le L$. The number for a given pair is
$N(\lfloor L/(2^u5^v)\rfloor,1)$ where $p_i$ lists primes other
than two and five in increasing order and
\[
 N(B,i)=1+\sum_{j\ge i}\ \sum_{a\ge6,\ p_j^a\le B}
 N(\lfloor B/p_j^a\rfloor,j+1).
\]
This partitions the remaining integers by their least prime and
its order, with the unit counted separately. For the actual search we allow two further orders,
$2$ at two and $3$ at three. The resulting set of $126424$
integers below $2^{72}$ contains every input just counted.
Lemma~\ref{r5:common} thus contradicts the hypothetical
powerful output for either sign. The statement
for stronger signatures follows by inclusion.
\end{proof}

\subsection{Removing the lower cutoff on divisible orders}
Two remaining local cases extend the symmetric conclusion to
$\mathcal B_6$, allowing every positive order divisible by its prime.
One occurs at the boundary of the strict Hensel condition for the
cubic root. A change of scale gives a separable residue equation.

\begin{thm}[Symmetric exclusion without a lower cutoff]\label{r5:bsix}
For coprime positive
$A,C$ suppose that every order $p^m\parallel AC$ with $m>0$
satisfies $m\ge6$ or $p\mid m$. Then every positive member of
$\{A+C,|A-C|\}$ has a prime of multiplicity one.
\end{thm}
\begin{proof}
Use the larger entry as $A$, excluding equality as before, and
suppose $J$ is powerful. Relative to Theorem~\ref{r5:six} the
two new possibilities are order two at two and order three at
three. We verify both orientations.

If $v_2(A)=2$, the expression $U^3=z+w$ in the proof of
Proposition~\ref{dh:prop} has $z$ a unit and $\nu w=1$.
Since $z^2$ is a rational unit and $w^2$ has even order,
$\nu(\partial_{\rm W} z)\ge-1$ and $\nu(\partial_{\rm W} w)\ge0$.
Hence $U$ is a unit with $\nu(\partial_{\rm W} U)\ge-1$.
Use zero weights and $D=1$ on all twelve branches.
Including the forfeited active gain gives the cost
$2s+12\lambda-12Q_2<10\lambda$ by the bounds of
Theorem~\ref{dh:height} and $Q_2>.30075$ by substitution.
If $v_2(C)=2$, the quadratic $(T-1)^2+4yT$ reduces to
$T^2+T+1$ over $\mathbf F_2$. Its roots are unramified units,
so $\nu(\partial_{\rm W} U)\ge-1$ by taking sixth roots.
The same zero weights cost $12\lambda-12Q_2-2$ including
the polynomial content, again below $10\lambda$.

If $v_3(C)=3$, equation~\eqref{dh:pole} gives
$\nu W=1/2$ and $\nu\mathcal L(W)\ge-1$ because three divides
the order of $W^6$. Thus the translated chart has depth at least
$1/2$ and derivative valuation at least $-1/2$.
The cost remains $b_3=6\lambda-12Q_3$.

Finally let $v_3(A)=3$. Choose $\delta=\pm1$ with
$\nu(z-\delta)=3$. For $V=z+w$ we have
$\nu(V-\delta)=3/2$ since $\nu w=3/2$.
Adjoin $z,w$ and $\pi=\sqrt{-3}$ to $\Q_3$, obtaining a tame
field of ramification index two. Writing $U=\delta+\pi X$
in $U^3=V$ gives
\[
 X^3+(3\delta/\pi)X^2-X-(V-\delta)/\pi^3=0 .
\]
The reduction has nonzero constant term and derivative $-1$.
After unramified extension all three roots lift to units.
Thus $\nu(U-\delta)=1/2$, and all computations are in a tame
field of ramification index two. Each sign of $\delta$ occurs
on six branches, from the two signs of $w$ and three cube roots.

On the six branches with $\delta=1$ the marked row has content
$1/2$. In a unit chart the integral coordinate has derivative
valuation at least $-1/2$ by tameness. On the other six branches
the content is zero. Use the target $P_{-1}$, also of content
zero. The determinant has valuation
$\nu(\zeta-\zeta^2)+\nu(U+1)=1$, so the chart coordinate has
depth one and integral derivative. With zero weights throughout,
the total cost relative to $3s$ is at most
$3s+3\lambda-3$, the last subtraction coming from the six
positive contents.

Using these costs simultaneously in \eqref{dh:budget}, replacing
$b_3$ by $\max(b_3,3s+3\lambda-3)$ when necessary, gives
\[
 \log_2 A <
 66.06+\frac{(3\cdot1.169872+3\cdot.375684-3-1.372224)
                 \cdot1.585}{.169871}<68.53.
\]
Here $\log_2 3<1.585$ follows from $3^{200}<2^{317}$.
Since $68.53<72$, Lemma~\ref{r5:common} now applies to either
sign, giving the required contradiction.
\end{proof}

Theorem~\ref{r5:bsix} proves the first assertion of
Theorem~\ref{frontd}. Indeed, the only exceptional orders below
six are two and four at two, three at three and five at five.
If $N\mid\partial N$, the rational number
$\sum_{p\mid N}v_p(N)/p$ is integral. For each prime divisor
$p$, all summands except the one at $p$ are $p$-integral.
Thus $p\mid v_p(N)$. Applying this to both coprime inputs
proves the last assertion of Theorem~\ref{frontd}.

We next ask what remains at exponent six when we omit the
height and computational premises. An independent argument gives
congruence information on primes of odd multiplicity.
\section{Two-isogeny descent}\label{six:sec}
We give the local descent calculation needed for the cyclotomic factors. We use the isogeny formula in \cite{glob18:st}.
\begin{lem}[Descent in square classes]\label{glob18:descent}
Let $E(a,b)$ be $y^2=x(x^2+ax+b)$ with $a,b\in\Z$ and
$b(a^2-4b)\ne0$. Write $a'=-2a$, $b'=a^2-4b$. Define
$\alpha$ to be the square class of $x$ off $O,(0,0)$,
setting $\alpha(O)=1$, $\alpha(0,0)=[b]$.
Define $\alpha'$ in the same way for $E(a',b')$. Then
\begin{equation}\label{glob18:index}
  2^{\rk E(a,b)(\Q)+2}=|\operatorname{im}\alpha|\,
                          |\operatorname{im}\alpha'|.
\end{equation}
Every class in the first image has a signed squarefree
representative $b_1\mid b$ satisfying
\begin{equation}\label{glob18:quartic}
 N^2=b_1u^4+a u^2v^2+(b/b_1)v^4,\qquad
 u,v,N\in\Z,\quad\gcd(u,v)=1 .
\end{equation}
The analogous condition holds for the second image.
\end{lem}
\begin{proof}
For a nonvertical line $y=mx+n$ meeting the cubic away from
$(0,0)$ the product of the three abscissas counted with
multiplicity is $n^2$. When $n=0$ the other two have product $b$.
Vertical lines pair opposite points. The chord and tangent law
therefore gives a homomorphism.

For completeness the two isogenies have affine expressions
\[
 \phi(x,y)=\big(y^2/x^2,\ y(1-b/x^2)\big),\qquad
 \widehat\phi(X,Y)=
 \big(Y^2/(4X^2),\ Y(1-b'/X^2)/8\big).
\]
Substitution gives the indicated target curves, and the maps
extend at $O,(0,0)$ with value $O$. The usual group law for
morphisms of pointed elliptic curves gives homomorphisms. Each
kernel has order two. Their composite has the duplication
abscissa $(x^2-b)^2/(4y^2)$ and so has image $2E(\Q)$.
Here $E=E(a,b)$ and $E'=E(a',b')$.

The image of $\widehat\phi$ lies in $\ker\alpha$. Conversely,
if $x=s^2\ne0$ solve
$X^2-(2a+4s^2)X+b'=0$. The discriminant is $16(y/s)^2$,
and $b'\ne0$. Taking $Y=\pm2sX$ gives a preimage with
the required sign. A preimage of $(0,0)$ exists precisely when
$X^2-2aX+b'=0$ has a rational root, equivalently when $b$ is
a square. This proves $\ker\alpha=\widehat\phi E'(\Q)$.
Applying the same argument to $E'$ gives
$\ker\alpha'=\phi E(\Q)$, since the twice transformed
coefficients are $4a,16b$ and the change of coordinates is
$(x,y)\mapsto(4x,8y)$.
The map induced by $\widehat\phi$ from
$E'(\Q)/\phi E(\Q)$ onto $\widehat\phi E'(\Q)/2E(\Q)$
has kernel of size
$2/|\phi(E(\Q)[2])|=4/|E(\Q)[2]|$.
Multiplying indices and using the Mordell--Weil equality
$|E(\Q)/2E(\Q)|=2^{\rk E(\Q)}|E(\Q)[2]|$
gives \eqref{glob18:index}.

At a prime of negative $x$-valuation the cubic term controls
$y^2$, so the valuation of $x$ is even. At a prime of positive
$x$-valuation outside $b$, the linear term gives the same
conclusion. Thus $x=b_1u^2/v^2$ with the stated support.
Substitution yields \eqref{glob18:quartic} with
$N=yv^3/(b_1u)$, an integer since its square is integral.
The exceptional classes $1,[b]$ use $v=0,u=0$ respectively.
\end{proof}

\subsection{A consequence for sixth powers with a full third entry}

For an application with no support hypothesis on the bases, one
can descend on a cyclotomic factor instead of the entire sum.
The output below concerns odd multiplicity. This distinction
matters for weak Campana conditions, which allow arbitrarily
large odd multiplicities.

\begin{prop}\label{glob18:six}
For distinct coprime positive $u,v$, the sum $u^6+v^6$ has a
prime $p\equiv1\pmod{12}$ to odd order. The absolute difference
$|u^6-v^6|$ has a prime $p\equiv1\pmod3$ to odd order.
Consequently, if the respective value is $h$-full with $h\ge2$,
it contains such a prime to exponent at least
$2\lfloor h/2\rfloor+1$.
\end{prop}
\begin{proof}
Set $Q_\pm=u^4\pm u^2v^2+v^4$. We exclude
$Q_\pm=z^2$ and $Q_+=3z^2$. An equality $Q_\pm=k z^2$
would give
\[
 (X,Y)=(k u^2/v^2,k^2u z/v^3),\qquad
 Y^2=X^3\pm k X^2+k^2X .
\]
For $k=1$ the first descent image is trivial by positivity and
the second has at most four classes, supported on $-1,3$.
Thus the rank is zero by Lemma~\ref{glob18:descent}.
For $k=3$ with the plus sign, the first image has at most two
classes, $1,[3]$. The second curve has coefficients $-6,-27$
and contains the class $[-3]$. Exclude $b_1=-1$ in the second
quartic. Reduction modulo three forces $u_1=3w$, $3\nmid v_1$
for the coprime variables of that quartic. Its right side becomes
$27(-3w^4-2w^2v_1^2+v_1^4)$, of valuation exactly three.
Thus the second image has at most two classes, and the rank
is again zero.

The points are torsion. For coefficients $a,b$ of the displayed
curve the coordinates $X'=9X+3a$, $Y'=27Y$ give a short integral
Weierstrass equation, by expanding the translated cubic.
The Nagell--Lutz theorem \cite{glob18:st} implies that $X'$
is integral, so $v^2\mid9k$. Interchanging $u,v$ gives
$u^2\mid9k$. The only distinct coprime possibilities have
$\{u,v\}=\{1,3\}$. Then $Q_-=73,Q_+=91$, neither of the
required forms.

Both factors $Q_\pm$ are odd. The factor $Q_-$ is prime to
three by reduction, so it has a prime $p>3$ to odd order.
Modulo such a prime $(u/v)^2$ has order six, by
$T^2-T+1=0$ and $p>3$. Hence $u/v$ has order twelve, and
$p\nmid u^2+v^2$. This prime retains its valuation in
$(u^2+v^2)Q_-$. For $Q_+$, excluding both a square and
three times a square gives a prime $p>3$ to odd order.
Here $(u/v)^2$ has order three, and $p\nmid u^2-v^2$.
The factorization $(u^2-v^2)Q_+$ proves the difference claim.
Finally the least odd integer at least $h$ is as stated.
\end{proof}

In particular both values have a cube divisor of the specified
prime type whenever they are powerful. The assertion extends to
any common multiple of six in the exponents by replacing $u,v$
by powers. It does not assert a prime of multiplicity one.
The argument uses classical elliptic descent and does not require
a rank conjecture or a numerical evaluation of an
$L$-function. We make no priority claim for the classical quartic
exclusions used here.

This completes Theorem~\ref{frontc}. For example, at $(u,v)=(2,1)$
the prime $13$ divides $65$ once, while $7$ divides $63$ once.

\subsection{Signed twists and the squarefree parts of cube pairs}
The same descent can test the entire sum when the two inputs are cubes.
We first record the point for a general primitive sum, since its
denominator also constrains the mixed case in Section~\ref{mixed}.
This is the Type~3 construction of Khadjavi and Scharaschkin,
following Elkies, in the setting of $abc$ triples
\cite{glob18:ks,glob18:hhpr}. We give the signed construction here.

\begin{prop}[Oriented torsion test]\label{glob18:torsion}
Let $A,C,J$ be pairwise coprime positive integers satisfying
$J=\epsilon A+\eta C$, $\epsilon,\eta\in\{1,-1\}$. Write
\[
 A=f S^3,\qquad C=j T^6,\qquad J=d R^2
\]
with $f,j,d$ respectively cube-free, sixth-power-free and squarefree,
all factors positive. Put $B=\eta f^2j d^3$. The integral
coefficient $B$ is sixth-power-free and the curve
$E_B:\ y^2=x^3+B$ has the point
\begin{equation}\label{glob18:point}
 P=\left(\frac{\epsilon f S d}{T^2},
         \frac{f d^2 R}{T^3}\right)
\end{equation}
with both fractions reduced. Its order is infinite except for
\[
 (A,C,J,\epsilon,\eta)=(4,1,3,+,-),\quad(8,1,9,+,+),
\]
where the orders are three and six respectively.
\end{prop}
\begin{proof}
Multiplication of the sum by $A^2J^3$ gives
$(AJ^2)^2=(\epsilon AJ)^3+\eta A^2CJ^3$. Divide by
$(SRT)^6$ to obtain \eqref{glob18:point}. Pairwise coprimality
gives the two denominator assertions, and no prime occurs in more
than one of $f,j,d$. Also $x(P)^3/B=\epsilon A/(\eta C)$.

We recall the torsion argument to avoid invoking a classification of
twists. At a prime $p>3$ of good reduction with $p\equiv2\pmod3$
the cube map is bijective, so each $y$ gives exactly one $x$ and
$\#E_B(\mathbb F_p)=p+1$. Prime-to-$p$ torsion injects under good
reduction \cite{glob18:st}. For a torsion point of order $n$ use
Dirichlet's theorem to choose such primes avoiding $nB$, first with
$p\equiv5\pmod{36}$. This bounds the $2$- and $3$-parts of $n$
by two and three. For any prime $\ell>3$ dividing $n$, impose also
$p\equiv1\pmod\ell$ by the Chinese remainder theorem. This would
give $\ell\nmid p+1$. Hence $n\mid6$.

The given point has $xy\ne0$. Duplication by the tangent gives
\[
 x(2P)=\frac{x(x^3-8B)}{4(x^3+B)}.
\]
For order three the equality $x(2P)=x(P)$ forces $x^3=-4B$
as $x\ne0$. Thus $A=4,C=1$ by coprimality, and positivity of $J$
fixes the signs. For order six the point $3P$ gives rational two-torsion,
so $B$ is a rational cube. The point $2P$ has order three and
cannot have abscissa cubing to $-4B$ since $4$ is not a cube.
Hence $x(2P)=0$, so $x^3=8B$ and $A=8,C=1$ with positive signs.
Conversely the first ratio gives $2P=-P$. The second gives
$2P$ of order three by the same duplication formula, with $P$
neither two- nor three-torsion.
\end{proof}

For any coprime $a,b$ with $a^4-b^6>0$ powerful, write
$a^4=fS^3$ and $a^4-b^6=dR^2$. The curve
\[
 y^2=x^3-f^2d^3
\]
must have a point of infinite order with reduced abscissa
$fSd/b^2$. Indeed $C=b^6$ gives $j=1$ and $T=b$, and neither
exception in Proposition~\ref{glob18:torsion} has a fourth power
as its first entry. If $f=1$, then $a^4$ is a twelfth power.
Both inputs are then sixth powers, contrary to
Theorem~\ref{fronta} at six. This argument needs no
mixed-signature assumption.
Thus $f>1$, and $-f^2d^3$ is not a cube. This explains why the
following family alone leaves that case open.

For related descent calculations on negative twists see
Feng and Xiong \cite{glob18:fx}.

\begin{thm}[A signed family of twists]\label{glob18:rankzero}
Let $D$ be a nonzero signed squarefree integer. Suppose every
prime $p>3$ dividing $D$ is $5\pmod{12}$. If $D$ is even, assume also that $D/2\equiv3\pmod4$.
Then $y^2=x^3+D^3$ has rank zero over $\Q$.
\end{thm}
\begin{proof}
Set $X=x+D$. The two coefficient pairs are
$(-3D,3D^2)$ and $(6D,-3D^2)$. In either quartic, if
$p>3$ divides both $b_1$ and $D$, the right side is divisible
by $p$, so $p\mid N$. Divide by $p$ and reduce modulo $p$.
The leading and constant coefficients are units, so neither
$u$ nor $v$ is divisible by $p$. This is a quadratic in
$(u/v)^2$ with discriminant $-3(D/p)^2$ or $48(D/p)^2$,
respectively. Neither is a square for $p\equiv5\pmod{12}$
by quadratic reciprocity.

On the first curve the quadratic factor of the cubic is positive
everywhere since its discriminant is $-3D^2$. This leaves positive
classes only. If $D$ and $b_1$ are even, division of the quartic
by two gives the odd residue $u^4+u^2v^2+v^4$ modulo two, impossible
for $N^2/2$. The first image is therefore exactly $\{1,[3]\}$.

On the second curve we may multiply by the known class $[-3]$
to remove $3$ from $b_1$. A representative $b_1\equiv2\pmod3$
forces $3\mid u$, $3\nmid v$ in \eqref{glob18:quartic}.
The last term then has odd valuation $1+2v_3(D)$, strictly less
than the other two, a contradiction. Here $v_3(D)\le1$, while the first two terms have
valuations at least $4$ and $3+v_3(D)$ respectively.
Thus only $1$ and possibly
$-2$ remain, the latter only for $D=2d_0$ even.
For $b_1=-2$ the second quartic is
\[
 N^2=2(-u^4+6d_0u^2v^2+3d_0^2v^4).
\]
Both $u,v$ must be odd or the valuation is one. The parentheses
then have residue $2+6d_0\equiv4\pmod8$, again giving odd
valuation. The second image is $\{1,[-3]\}$.
Equation~\eqref{glob18:index} proves the theorem.
\end{proof}

\begin{cor}[Two tests for a cube pair]\label{glob18:cubes}
Suppose $J=\epsilon U^3+\eta V^3>0$ with $U,V$ coprime
positive integers. Let $a,c,d$ be the squarefree parts of
$U,V,J$, respectively. Outside the unordered triple
$\{1,8,9\}$, neither $D=\eta cd$ nor $D'=\epsilon ad$
can satisfy the assumptions of Theorem~\ref{glob18:rankzero}.
\end{cor}
\begin{proof}
For $A=U^3,C=V^3$, the coefficient in
Proposition~\ref{glob18:torsion} is $\eta c^3d^3$.
Interchanging the two powers gives $\epsilon a^3d^3$.
Both twists are by squarefree integers by coprimality. The
exception involving $4$ cannot have two cube entries.
\end{proof}

For example, let $a$ be even and $m\ge9$ an odd multiple of three.
Each of $a^m+1$ and $a^m-1$ has a prime $p>3$ of odd multiplicity
with $p\not\equiv5\pmod{12}$. Indeed, take $U=a^{m/3}$ and $V=1$.
The exceptions are impossible, and the squarefree part $d$ of the
output is odd. The first twist in Corollary~\ref{glob18:cubes}
has $D=\pm d$, so the prime condition must fail. This applies in
particular to $m=9$, beyond the reach of the sixth-power
factorization. It gives no upper bound on the odd multiplicity.

\section{Local defects of arithmetic derivatives and the cyclic estimate}
\label{cb16:sec}

The elementary derivative bound loses one order of jet
precision at every nonzero integral valuation. At two this loss
matters even for large valuations. We determine when a labelled
cut removes it, then use the resulting derivative bounds in
the two-root argument. The global estimate still requires the
cyclic spectral inequality of \cite{w15:oai} in the coordinates
of \cite{w15:full}.

\subsection{A profile measuring divisibility of the exponent}
For $N\in\Q^\times$ put $e_p=v_p(N)$ and form the truncated
power series
\[
 L_N(T)=\prod_{p\mid\operatorname{num}(N)\operatorname{den}(N)}
                (1+T/p)^{e_p}\pmod {T^{b+1}},\qquad b\ge1.
\]
Here numerator and denominator are taken in lowest terms.
Negative exponents are expanded at zero. Multiplication by
$L_N$ on $\Q[T]/(T^{b+1})$ has a lower triangular matrix $V_b(N)$
in increasing powers of $T$, with diagonal one. These matrices
satisfy $V_b(NM)=V_b(N)V_b(M)$. The coefficient of $T$ is the
logarithmic arithmetic derivative $\sum_p e_p/p$. For the
classical arithmetic derivative see \cite{r16:bar}.
The approximate derivations used for jets below have different
axioms.

Use the columns $v_i$ of $V_b(N)$ as marked points. We give
the exterior description of their profile explicitly. Put $n=b+1$,
take the maximum norm at $p$ and set
\[
 d_I=\frac{\|\bigwedge_{i\in I} v_i\|_p}{\prod_{i\in I}\|v_i\|_p}
 \qquad(\varnothing\ne I\subseteq\{1,\ldots,n\}).
\]
Use all weights $z_I\ge0$ with $\sum_{I\ni i}z_I=1/n$ for each $i$.
Then $u_j=\sum_{|I|\ge j}z_I$ is a probability vector, by summing
the constraints. Define the column defect at the uniform mean by
\[
 \mathcal D_{p,b}(N)=\log n-\max_z
 \left\{-\sum_{j=1}^n u_j\log u_j+\sum_I z_I\log d_I\right\}.
\]
All $d_I$ are positive since the matrix is invertible. Independent
rescalings of the columns cancel. At first order the prescribed mean is $(1/2,1/2)$. At higher orders the condition for
vanishing detects progressively longer strings of divisibilities.

\begin{thm}[Divisibility read from a prescribed mean]\label{cb16:cut}
For every rational $N\ne0$, every $b\ge1$ and every prime $p$,
\[
 \mathcal D_{p,b}(N)=0
 \quad\Longleftrightarrow\quad
 v_p(e_p)\ge \max_{1\le i\le b}\{i+v_p(i)\},
 \qquad v_p(0)=+\infty.
\]
In particular, set $\rho_p(N)=\mathbf1_{\{\mathcal D_{p,1}(N)>0\}}$.
Then
\[
 \rho_p(N)=\mathbf1_{\{p\nmid e_p\}},\qquad
 \mathcal D_{p,1}(N)=\log 2-\log(1+p^{-\rho_p(N)}).
\]
\end{thm}
\begin{proof}
The full set of columns is independent. Giving this set mass
$1/(b+1)$ realizes the maximum entropy $\log(b+1)$ in
the defining maximum. It is the only way to do so.
Indeed the entropy vector $u$ defined above must be
uniform, and the differences $u_j-u_{j+1}$ are the masses
on sets of size $j$. Each normalized exterior norm is at most
one. Compactness of the feasible set now gives zero defect
exactly when the normalized determinant of the full set has
absolute value one. Its determinant is one and each column
has norm at least one. Thus zero defect means precisely that
$V_b(N)$ is integral at $p$. The first column lists all the
coefficients, and the others are truncated shifts of it.

All factors at primes $\ell\ne p$ and their inverses have
integral coefficients at $p$ by the integral binomial expansion.
It remains to test
$v_p\binom{e_p}{i}\ge i$ for $1\le i\le b$. For $e_p=0$
the result follows immediately. Write $h=v_p(e_p)<\infty$.
For $1\le i\le p^h$ one has
\[
 v_p\binom{e_p}{i}=h-v_p(i)
\]
by extracting $e_p/i$ and using $v_p(e_p-j)=v_p(j)$ for
$1\le j<i$. This works also for negative $e_p$. If $b\ge p^h$,
the test fails at $p^h$, and the stated bound on $h$ fails
there as well. If $b<p^h$, the formula proves the equivalence.

At $b=1$ the normalized determinant has absolute value
$p^{-\rho_p(N)}$ since the columns are $(1,\sum e_\ell/\ell)^t$
and $(0,1)^t$. With mass $s$ on this pair, the mass on
either singleton is $1/2-s$. Thus the normalized local profile
is the maximum of
\[
 -(1-s)\log(1-s)-s\log s-s\rho_p(N)\log p,
      \qquad 0\le s\le1/2 .
\]
Its maximizer $s=1/(1+p^{\rho_p(N)})$ gives the formula.
\end{proof}

This proves Proposition~\ref{fronte}. To compare the marked columns
with the single-block criterion in \cite[Propositions 7.1 and 8.1]{adelic},
write
\[
 V_1(N)=\begin{pmatrix}1&0\\ \sum_\ell e_\ell/\ell &1\end{pmatrix}.
\]
Multiplying the first column by $p^{\rho_p(N)}$ makes both
columns primitive at $p$. The second contains a unit and the determinant
has valuation $\rho_p(N)$. Thus the Smith exponents are $0,\rho_p(N)$
and the normalized price at scale one is $(1+p^{-\rho_p(N)})/2$.
Its negative logarithm equals $\mathcal D_{p,1}(N)$.
Only the vanishing indicator enters Lemma~\ref{cb16:jet}.
For a positive integer $N$ all these defects
vanish exactly when $N\mid\partial N$, by the primewise test at
the end of Section~\ref{extra:six}. This is the condition used in
Theorem~\ref{frontf}.

At greater depth we keep the marked columns and the prescribed
mean in the definition above. For example, $v_2(N)=4$ and
$v_2(N)=8$ both give zero defect at $b=1$. At $b=2$ the threshold
is $3$, so only the second gives zero defect. The first-order
estimates below use only the first profile.

\subsection{The two-root normalization}\label{cyclic:frame}
Hereafter a weak sum means pairwise coprime positive integers
$A,J,C$, one equal to the sum of the other two.
Choose signed integers $X,Y$ with $|X|=A$, $|Y|=J$ and
$Y-X=C$. The three possibilities use $(A,J)$ if $J=A+C$,
$(-A,-J)$ if $A=J+C$, and $(-A,J)$ if $C=A+J$.
In an algebraic closure choose
\[
 x^2=X,\quad y^2=Y,\quad u^2=y+x,\quad v^2=y-x,\quad r=u/v.
\]
All denominators are nonzero since $C>0$. The two branches
are $r,-r$. The other choices of signs of $x,y$ add at most
their inverses. None is zero or $\pm1$ since $A>0$.
Use the hexagonal frame of \texttt{TwinFrame.lean} with
degree parameter three. For the absolute valuation
$\nu=v_p$ with $\nu(p)=1$ set
\[
        w_p=v_p(2),\quad d_p=\tfrac12 v_p(3),\quad
        b_p=\tfrac23\min(\nu(u),\nu(v)).
\]
In this formula $v_p$ is extended to the chosen algebraic
closure at each embedding.

We specify the input in a form allowing the verification of
every hypothesis with the new weights. Write $E(z;a,b)$ if
$\nu(z)=a$ and $\nu(Dz)\ge b$ for every approximate derivation
$D$ in the sense of \cite{w15:oai}, and $\mathsf B(z;a,b)$ if the
first condition is weakened to $\nu(z)\ge a$. Such a map
from the algebraic closure of $\Q_p$ to its completion satisfies
\begin{align*}
 \nu(D(z+t)-Dz-Dt)&\ge\min(\nu z,\nu t),\\
 \nu(D(zt)-zDt-tDz)&\ge\nu z+\nu t .
\end{align*}

For each prime, let $g_p$ be a lower bound for the normalized
mean of two scores, common to all embeddings. Explicitly, for
each embedding there must exist scores $d_+,d_-$ at $r,-r$
such that
\[
 g_p\le(d_++d_-)/2+b_p+d_p+w_p,\qquad b_p\le w_p/3.
\]
Each score must pass the local tests below, and $g_p$ must
vanish outside a finite set. Use a common $q>1$. Write
$\mathcal A_{\rm cyc}=\log((|y+x|^{1/3}+|y-x|^{1/3})/2)$ at infinity.
Its value is unchanged by the choices of roots. Then
\begin{equation}\label{eq:cyclic-global}
 \sum_p g_p\log p\le B(q)+\max\{\mathcal A_{\rm cyc},9-\tfrac23\log2\},
\end{equation}
where
\[
 \begin{aligned}
 B(q)&=\log12+\max(0,\log6+\operatorname{budget}(q)),\\
 \operatorname{budget}(q)&=2(1+q/(q-1))\log q-2\log(q-1)-4.83 .
 \end{aligned}
\]

\begin{proof}[Proof of Proposition~\ref{hyp:c}]
We give the reduction to the external result, including its
convention for an unweighted branch. The predicates $E,\mathsf B$
above are respectively \texttt{JExact} and \texttt{JBound}
of \path{Jets.lean} in \cite{w15:oai}. The ordinary local
test is \texttt{Shape.Local} of \path{Cyclic/Local.lean} with
shape \texttt{hex} and argument $t=r$ or $-r$. For example,
$E(t;s,s-D_0)$ with $D_0\ge0$ allows the inactive score
\[
 \min\{-d_p,d_p-2d_p-D_0+|s|/3\}.
\]
For a sign $\epsilon=\pm1$ set $v_+=d_p$, $v_-=0$.
The active test accepts $\mathsf B(t-\epsilon;M,M-1)$ when
$M>3d_p$. For $T=M-d_p-2v_\epsilon$ and
$0\le d\le c\le T$, $d\le T-1$, it gives
\[
 2v_\epsilon+
 \frac{2}{q-1}\big(k_\epsilon\sqrt{q d(2c-d)}-c\big),\qquad
 k_+=(4/3)^{-1/8},\quad k_-=12^{-1/8}.
\]
Indeed the wild parameter is $2d_p$ and the penalties in
\path{Cyclic/Cover.lean} are $-2\log k_\epsilon$.

We use \texttt{global\_of\_spectral} in
\path{Cyclic/Bridge.lean} with \texttt{Spectral.inequality}
and \texttt{localBridge} of \cite{w15:oai}. This is also
\texttt{cyclic\_global} in \path{FermatMain.lean} of
\cite{w15:full}. Its conclusion is the predicate
\texttt{Global} of \path{Cyclic/Global.lean}. Take the two
pairs $(u,v)$ and $(-u,v)$, a primitive cube root $\omega$
and the set $\mathcal R=\{r,-r,1/r,-1/r\}$.
Changing the signs of $x,y$ preserves $r^2$ or inverts it,
so $\mathcal R$ is stable under conjugation and inversion,
as required whether or not a conjugation fixes $\omega$.
The set avoids $0,\pm1$. The size parameter is
$3|\mathcal R|/2\le6$.

At each embedding the minimum of the two valuations,
multiplied by $2/3$, equals $b_p$ for either pair. Use
$\operatorname{cap}_p=w_p/3$ and the raw lower bound
$g_p-d_p-w_p$. Both have finite support. The logarithm of the
sum of the $2/3$ powers of the two absolute values at infinity
is $\log2+\mathcal A_{\rm cyc}$. Thus the choice
\[
 H=\log2+\max\{\mathcal A_{\rm cyc},9-\tfrac23\log2\}
 \ge 9+\sum_p\operatorname{cap}_p\log p
\]
meets both height requirements. The cited theorem gives
\[
 \sum_p(g_p-d_p-w_p)\log p\le
 H+\log\sqrt3+\max(0,\log6+\operatorname{budget}(q)).
\]
Moving the two subtractions to the right adds
$\log\sqrt3+\log2$ and yields \eqref{eq:cyclic-global}.

For sharper local tests one may also give the flag witnesses
directly. Here is the precise extension. For a local argument
$t$ and proposed score $d$, require
\texttt{Shape.Witness} of \path{Cyclic/LocalWitness.lean}
for every $\omega$ satisfying the shape equation and every
$z$ with $z^3=t$. The ordinary test implies this predicate
for admissible $t$ by \texttt{localBridge}. Conversely this
predicate supplies exactly the conclusion of
\texttt{LocalBridge} at the chosen root by specialization.
In the proof of \texttt{choose\_flags} in
\path{Cyclic/BridgeBounds.lean}, replace the application of
\texttt{localBridge} by that specialization at each place.
The correction bound, fitted flag, credibility, nonvanishing
and null-flag requirements are identical. The proof of
\texttt{single\_bound} then uses the resulting flags and the
same cap. In \texttt{field\_bound} the only use of the local
predicate is to pass each chosen score to this one-mark
argument. Finally \texttt{global\_of\_spectral} transports
the tests along embeddings of the splitting field, which is
valid because the witnesses are required for every root and
embedding. This proves the same normalized inequality for
the direct tests. This last implication is an argument here
using the cited proof, with no claim of a formal verification
of the extension.
\end{proof}

\begin{lem}[From a cut to a radical]\label{cb16:jet}
With the notation $E$ of Section~\ref{cyclic:frame}, for $n\ge1$
and $z^n=N\in\Q^\times$ one has
\[
 E\left(z;\frac{e_p}{n},
       \frac{e_p}{n}-\rho_p(N)-v_p(n)\right).
\]
\end{lem}
\begin{proof}
Write $N=p^e u$ with $u$ a rational $p$-unit. The integer
and quotient rules give $v_p(Du)\ge0$ and $v_p(Dp)\ge0$.
The product rule modulo its error yields
\[
 v_p\big(D(p^e)-e p^{e-1}D p\big)\ge e .
\]
For $e\ge1$ use induction, multiplying by $p$ and observing
that the error of the new multiplication has valuation at
least $e+1$ at the step from $e$ to $e+1$. At zero use
$v_p(D1)\ge0$. For $e<0$ apply the product rule to
$p^e p^{-e}=1$, then divide by $p^{-e}$. It follows that
$D(N)$ agrees with $u e p^{e-1}Dp$ up to an error of valuation
at least $e$. By Theorem~\ref{cb16:cut} its valuation is at least
$e-\rho_p(N)$. Iterating the product rule on $z^n$ gives
$v_p(DN-nz^{n-1}Dz)\ge e$, since at each step the previous
error is multiplied by $z$. Division by $nz^{n-1}$ proves
the bound. In particular at $p=2$, even $e$ gives
$v_2(D\sqrt N)\ge e/2-1$ including the approximation error.
\end{proof}

\subsection{A local refinement for both orientations}

Keep the notation $x,y,u,v,r,b_p$ of Section~\ref{cyclic:frame}.
Write $a=v_p(A)$, $c=v_p(C)$ and $w_p=v_p(2)$.
For $q>1$ and $s=+,-$ set
\[
 k_+=(4/3)^{-1/8},\quad k_-=12^{-1/8},\qquad
 F_s(t)=\frac{2}{q-1}
          \left(k_s\sqrt{q(t^2-1)}-t\right)\quad(t\ge1).
\]
These are the short and long scores at jet parameters $(t,t-1)$
from \texttt{Cyclic/Local.lean} and \texttt{Cyclic/Cover.lean}
of \cite{w15:oai}. For $m=a/2$, $a\ge5$, write
\begin{align*}
 g_q(a)&=\tfrac12(F_+(m)+F_-(m))=\tfrac a2 j(a,q),\\
 D_{q,2}(a)&=1+\tfrac12(F_+(m-1)+F_-(m-1))-g_q(a),\\
 D_{q,3}(a)&=1+\tfrac12(F_+(m-3/2)+F_-(m-1/2))-g_q(a).
\end{align*}
The unrounded rate is $j(a,q)=((k_++k_-)\sqrt{q(1-4/a^2)}-2)/(q-1)$.
Define the active adjustment $U_p(a)$ for $a\ge5$ by
\[
 U_p(a)=
 \begin{cases}
  1,&p=2,\ \rho_2(A)=0,\\
  D_{q,2}(a),&p=2,\ \rho_2(A)=1,\\
  D_{q,3}(a),&p=3,\\
  0,&p>3 .
 \end{cases}
\]
For $c>0$ the inactive contribution is
\[
 V_p(c)=\min\{4w_p/3,\ c/6-\rho_p(C)\}.
\]
Set $\mathcal A_{\rm cyc}=\log((|y+x|^{1/3}+|y-x|^{1/3})/2)$ at
a complex embedding. Changing either square root only exchanges
the summands. Write $B(q)=\log 12+\max(0,\log 6+\operatorname{budget}(q))$
as in Section~\ref{cyclic:frame}.

\begin{thm}[Cut corrections for the cyclic comparison]\label{cb16:local}
For a weak sum $(A,J,C)$ in any placement with $A$ $5$-full
and arbitrary positive $J,C$, one has
\begin{align}
 &\sum_{p\mid A}\big(g_q(v_p(A))+U_p(v_p(A))\big)\log p
   +\sum_{p\mid C}V_p(v_p(C))\log p
   -\tfrac12\log\operatorname{sp}(J)\notag\\
 &\hspace{28mm}\le B(q)+\max\{\mathcal A_{\rm cyc},9-\tfrac23\log2\}.
 \label{cb16:ineq}
\end{align}
In particular every inactive contribution is nonnegative if $C$
is $6$-full away from $2,3,5$ and at these three primes the
additional positive orders $\{2,4\}$, $\{3\}$ and $\{5\}$,
respectively, are allowed.
\end{thm}
\begin{proof}
Normalize each local gain by adding
$d_p+w_p$ after taking the mean over $r,-r$ and including
$b_p$, where $d_p=v_p(3)/2$. We check the normalized gains.
At $p\mid A$ the other two entries are units and $b_p=0$.
By Lemma~\ref{cb16:jet}, $x$ and $y$ have respective pairs
$(m,m-\rho_p(A)-w_p)$ and $(0,-w_p)$. Since $y-x$ is a
unit, the quotient $2x/(y-x)=r^2-1$ has valuation $m+w_p$
and derivative valuation at least $m-\rho_p(A)$.
Indeed differentiation of $2x$ costs at most the smaller
of the two lower bounds $m$ and $m-\rho_p(A)$, and the
denominator contributes a bound $m+w_p-w_p=m$.
Set $M_0=m+1$ if $p=2$ and $\rho_2(A)=0$, and $M_0=m$
otherwise. We have $\mathsf B(r^2-1;M_0,M_0-1)$.

Of $r-1,r+1$ choose the factor of larger valuation. The other
has valuation at most $w_p$ by their difference. The square
peeling rule \texttt{JBound.peel\_one} in \cite{w15:oai}
applied to $r$ or $-r$ gives
$\mathsf B(\pm r-1;M_0-w_p,M_0-w_p-1)$ for the chosen sign.
The opposite branch has the same estimate at $-1$.
The hypothesis $M_0>w_p$ follows from $a\ge5$. The two depths
in \texttt{Shape.Local.active} are therefore
\[
     t_+=M_0-w_p-3d_p,\qquad t_-=M_0-w_p-d_p .
\]
Indeed the wild loss is $2d_p$ and the two flag contents
are $d_p,0$. The required strict inequality
$M_0-w_p>3d_p$ holds, and $t_\pm\ge1$. Insert
$(t_s,t_s-1)$ for each branch. Its unnormalized gain is
$2d_p+F_+(t_+)$ on the short branch and $F_-(t_-)$ on
the long branch. Averaging and restoring $d_p+w_p$ gives
precisely $g_q(a)+U_p(a)$.

Now let $p\mid C$ with $c\ge2w_p$. The two factors $y\pm x$
have pairs $(w_p,w_p-1)$ and $(c-w_p,c-w_p-1)$ in some
order by \texttt{JExact.peel\_sq}, as in \cite{w15:oai}.
At odd primes the smaller factor in valuation is a unit with
derivative valuation at least zero, since both $x$ and $y$
have pair $(0,0)$. At $2$ the factor of valuation one has
derivative valuation at least zero by the peeling rule.
Thus in all cases we can choose $f=y\pm x$ with pair
$(w_p,0)$ and $b_p=w_p/3$. As $(uv)^2=C$, either $r$
or $1/r$ equals $f/(uv)$. Lemma~\ref{cb16:jet} and the
quotient rule, followed if necessary by inversion, give
\[
 E(r;s,s-\rho_p(C)-w_p),\qquad |s|=c/2-w_p.
\]
The same holds for $-r$. The inactive constructor in
\texttt{Cyclic/Local.lean} allows the unnormalized gain
$-d_p+\min(0,|s|/3-\rho_p(C)-w_p)$.
Including the content and restoring $d_p+w_p$ gives $V_p(c)$.

For the remaining cases use the inactive estimate as in
\cite{w15:full}. Given $E(r^2;s,s-D_0)$ with $D_0\ge0$,
the square-root rule gives
$E(\pm r;s/2,s/2-D_0-w_p)$. Insert this in the inactive
formula in the proof of Proposition~\ref{hyp:c}. After
normalization the lower bound is
$\min\{b_p+w_p,b_p+|s|/6-D_0\}$. In particular a normalized
score $-\ell$ with $\ell\ge0$ is admissible whenever
$6D_0\le |s|+6b_p+6\ell$.
At $p=2,c=1$, both $x,y$ are units and
$\nu(y+x)+\nu(y-x)=1$. Unequal valuations would give
$\nu(2x)<1/2$, so both are $1/2$ and $b_p=1/6$.
The denominator $y-x$ has pair $(1/2,-1)$ and $2x$ has
pair $(1,0)$. The quotient rule gives
\[
 E(r^2-1;1/2,-1),\qquad E(r^2;0,-1),
 \qquad 6b_p+6\cdot(5/6)=6.
\]
This proves the required normalized gain $-5/6$.

If $a=c=0$, both $y\pm x$ are units and $b_p=0$. Put $j=v_p(J)$.
By Lemma~\ref{cb16:jet} we have
$E(y;j/2,j/2-\rho_p(J)-w_p)$ and $E(x;0,-w_p)$.
In $r^2-1=2x/(y-x)$ the factor two cancels the loss $w_p$,
so the derivative order is at least
$\min(0,j/2-\rho_p(J))\ge-\mathbf1_{\{j=1\}}/2$.
The inactive criterion gives the last term of \eqref{cb16:ineq}.
Every embedding admits the same cap $w_p/3$. With the common
parameter $q$ and real input
$\log 2+\max(\mathcal A_{\rm cyc},9-\tfrac23\log 2)$,
Proposition~\ref{hyp:c} yields \eqref{cb16:ineq}.
The last assertion follows from the test $p\mid c$ of
Theorem~\ref{cb16:cut} for the listed orders.
\end{proof}

We shall also need $a=3$ at $p=3$. Here $y\pm x$ are units,
$E(x;3/2,3/2)$ and $E(y;0,0)$. Hence $E(r^2;0,0)$ by the
quotient rule. The inactive criterion with $D_0=\ell=0$
allows the weight zero, leaving all other local terms unchanged.

\begin{cor}[A further active correction at tame primes]\label{cb16:tame}
For any $p>3$ dividing $A$ with $\mathcal D_{p,1}(A)=0$,
the left hand side of \eqref{cb16:ineq} can be increased by
\[
 \frac{(k_++k_-)\sqrt q}{q-1}
       \big(m-\sqrt{m^2-1}\big)\log p,\qquad m=v_p(A)/2 .
\]
All such increases may be made simultaneously.
\end{cor}
\begin{proof}
The active constructor in the ordinary test restricts the
derivative parameter to at most the depth minus one. We use
the direct flag criterion from the proof of
Proposition~\ref{hyp:c} to reach equality with the depth.
The verification applies to every choice of roots and changes
only finitely many places.

At the indicated prime Lemma~\ref{cb16:jet} gives $E(x;m,m)$
and $E(y;0,0)$. Consequently $E(r^2-1;m,m)$ holds. Both
$r,-r$ are units with derivative valuation at least zero by
the square-root rule since $p>3$. For the branch $t$ close
to $\epsilon\in\{1,-1\}$, the factor $t+\epsilon$ is a unit
with derivative valuation at least zero. Division gives
$E(t-\epsilon;m,m)$. The two branches use opposite signs.

Let $z^3=t$. The three roots $\alpha$ of $\alpha^3=\epsilon$
are units with distinct residues and derivative valuation at
least zero, as is $z$ by the power rule with $3$ a unit.
Exactly one $\alpha$ has the residue of $z$. Dividing
$t-\epsilon$ by the two other unit factors $z-\alpha'$ yields
$E(z-\alpha;m,m)$. For $\omega^2+\omega+1=0$ take the
hexagonal row
\[
 R(z)=(1-z,\omega+(\omega+1)z).
\]
Use the target flags constructed in the file
\texttt{Cyclic/Directions.lean} of \cite{w15:oai}.
At $\alpha=1,-1$ take respectively
\[
 H_{1}=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 H_{-1}=\begin{pmatrix}2&-1\\1&0\end{pmatrix}.
\]
To rotate the target by $\omega^2$ multiply the flag on
the right by $\left(\begin{smallmatrix}-1&1\\-1&0\end{smallmatrix}\right)$.
All three matrices have determinant $+1$, and the rotation
preserves the norm $a^2+ab+b^2$ of a row $(a,b)$.
Denote by $F$ the resulting flag.
At the target we have $R(\alpha)=M F_{1,*}$ with $M$ a
unit. Indeed $M=2\omega+1$ or $1$ at the two initial
targets and is multiplied by $\omega$ on rotation. Write
$P$ for the coefficient of the first row and $Q$ for that
of the second in the expansion of $R(z)$ in this flag.
Then $P(\alpha)=M$ and
\[
 M Q(z)=(2\omega+1)(z-\alpha).
\]
Both $M$ and $2\omega+1$ have derivative valuation at least
zero, since $\omega^3=1$ and $3$ is a unit.
Thus $E(P(z);0,0)$ by reduction and the integral expression
for $P$, and $E(Q(z)/P(z);m,m)$ by division. The cross
$Q(z)$ is nonzero since $t\ne\epsilon$. The row has norm
one, so the row correction is zero.

The flag penalty of \texttt{Cyclic/LocalBridge.lean} is
$-2\log k_s$ for the corresponding short or long sign $s$.
The lemma \texttt{Witness.mark} now applies with parameters
$(m,m)$, nonnegative penalty, unit pivot, nonzero cross and
$|z^3-\epsilon|_p<1$. Its score is
$2(k_s\sqrt q-1)m/(q-1)$. The difference between the mean
of these two scores and $g_q(a)$ is the coefficient claimed.
The proof supplies witnesses within the cited spectral comparison.
All local witnesses use the same value of $q$ and combine by addition in \eqref{eq:cyclic-global}.
\end{proof}

For a quantitative comparison with the preceding estimates put
$s_0=uv$, so $s_0^2=C$, $r=(y+x)/s_0$.
For the marked flag on the branch with sign $\epsilon$, use the
witness score of \cite{glob18:beal}
\[
 S_\epsilon(c,d)=
 \frac{2}{q-1}\left(k_\epsilon\sqrt{q d(2c-d)}-c\right),
 \qquad 0\le d\le c .
\]
The raw contribution is $2e_v/\log p+S_\epsilon(c,d)$, with
$e_v/\log p$ the row content, $d_p$ on the short branch and zero
on the long branch. The parameters must be lower bounds for the
slope valuation and its derivative valuation, respectively.
\subsection{The derivative left after extracting a wild root}

There is a second reason to keep the individual flags. At a wild
prime, the first derivative after division by the pivot can be
better than the bound obtained by subtracting one from the ordinary
depth. We compute the residue that decides this improvement. All
the following estimates are uniform over the approximate
derivations $D$ of \cite{glob18:beal}. Their additive and product
errors have valuations at least the minimum and the sum,
respectively, of the two input valuations.

For a nonzero element $b$ write $\Lambda b=Db/b$ modulo the
valuation ring $\mathcal O$ of the completed algebraic closure.
The product rule makes $\Lambda$ additive on products. In particular
$\Lambda(b^n)=n\Lambda b$, also for negative integers. For a rational
$b$ of order $e$,
$\Lambda b\equiv e\,Dp/p\pmod{\mathcal O}$ by
Lemma~\ref{cb16:jet} and its proof. Division of this congruence
by an integer divisible by $p$ need not be valid. We perform the
dyadic division separately.

\begin{prop}[Refined active flags at two and three]\label{glob18:wild}
Let $a=v_p(A)\ge5$, $m=a/2$, for $p=2,3$. Use $\epsilon=+,-$ to
denote the short and long directions of the two branches. Set
\[
 t_+=m-3d_p,\qquad t_-=m-d_p.
\]
The slope at the target flag has valuation $t_\epsilon$ and its
derivative has valuation at least $t_\epsilon-\lambda_\epsilon$.
At $p=3$ the losses are
\[
 \lambda_+=\one_{3\nmid a},\qquad
 \lambda_-=\one_{3\nmid(a-1)} .
\]
At $p=2$ both losses are the same. For even $a$ let
$U=X/(2^a C)$ as a dyadic unit. Then
\begin{equation}\label{glob18:dyad}
 \lambda_+=\lambda_-=
 \begin{cases}
  2,&a\text{ odd},\\
  0,&a\text{ even},\ U\equiv1\pmod4,\ m\text{ even},\\
  1/2,&a\text{ even},\ U\equiv3\pmod4,\ m\text{ odd},\\
  1,&\text{otherwise}.
 \end{cases}
\end{equation}
Here the two branches have the same ordinary depths at $2$ even
when the loss is two.
\end{prop}
\begin{proof}
Write $b=x/s_0$ and $y/s_0=\epsilon_0+h_0$ with
$\epsilon_0\in\{1,-1\}$ chosen to maximize $\nu(h_0)$. The identity
\[
 h_0(2\epsilon_0+h_0)=b^2=X/C
\]
gives $\nu(h_0)=2m-v_p(2)$. Indeed the smaller valuation of
the two factors is at most $v_p(2)$, and once the larger is
greater than $v_p(2)$ the smaller equals $v_p(2)$.
Differentiating the expanded left side modulo errors of valuation
at least $2m$ gives
\[
 2(h_0+\epsilon_0)Dh_0+h_0 D(2\epsilon_0)
       \equiv D(X/C)\pmod{\{z:\nu(z)\ge2m\}}.
\]
Thus $\nu(Dh_0)\ge2m-1-v_p(2)\ge m$. For $t=\pm r$ and the
corresponding sign $\epsilon$ we have
$t-\epsilon=\pm(b+h_0)$ of valuation $m$. The additive error on
$b+h_0$ is at least $m$. The change in the logarithmic derivative
from replacing $b$ in the denominator by $b+h_0$ costs a term of
valuation at least
$\nu(Db)-m+(m-v_p(2))$. This is nonnegative for $p=3$ or for
even $a$ at $p=2$, by Lemma~\ref{cb16:jet}. In these cases
$\Lambda(t-\epsilon)=\Lambda b$ modulo $\mathcal O$.
For odd $a$ at $2$, the direct bound
$\nu(D(t-\epsilon))\ge m-2$ suffices.

At $2$ and even $a$, put $b=2^m w$, $w^2=U$ and $j=w-1$.
If $U\equiv1\pmod4$, then $\nu(j)\ge1$ by $j(j+2)=U-1$.
Applying $D$ to $j^2+2j$ yields $\nu(2wDj)\ge1$, so $Dw$ is
integral and $\Lambda b\equiv m D2/2$. This also covers $U=1$
directly. If $U\equiv3\pmod4$, then $\nu(j)=1/2$, and now
\[
 2wDw\equiv ((U-1)/2-j)D2
       \pmod{2\mathcal O}.
\]
In fact the error on $j^2$ has valuation at least one, the error
on $2j$ at least $3/2$, and $Dj-Dw$ is integral. Hence
\[
 \Lambda b\equiv
 \left(m+\frac{(U-1)/2-j}{U}\right)\frac{D2}{2}
 \pmod{\mathcal O}.
\]
When $m$ is odd the rational terms in parentheses sum to an even
dyadic integer and the remaining term has valuation $1/2$.
When $m$ is even a loss of one suffices. This proves the dyadic
bounds for $t-\epsilon$.

We pass to $z^3=t$. At $2$, the derivative of $t$ is integral
since $m-2\ge0$ and $D\epsilon$ is integral. The power rule gives
integral $Dz$. The three targets $\alpha^3=\epsilon$ have distinct
residues and integral derivatives. Dividing by the other two unit
factors as in Corollary~\ref{cb16:tame} gives the same valuation
and derivative bounds for the closest difference $z-\alpha$.
Both the pivot and the constant multiplying $z-\alpha$ in the
cross are units of integral derivative. This proves
\eqref{glob18:dyad} for the slope.

At $3$ the congruence for $b^2$ can be divided by two. We obtain
$\Lambda(t-\epsilon)\equiv m D3/3$. There is a unique closest target
$\alpha$ since the sum of the three difference valuations is
$m>3/2$ and the target differences have valuation $1/2$. Put
$z=\alpha(1+h)$, $n=\nu(h)=m-1\ge3/2$. Then
\[
 (t-\epsilon)/\epsilon=h(3+3h+h^2).
\]
The peeling rule \texttt{JBound.peel\_one} of
\cite{glob18:beal} gives $\nu(Dh)\ge n-1$, applied to
$(z/\alpha)^3-1$ with exponent three and root depth $m-1$.
For $B=3+3h+h^2$, $\nu(B-3)\ge1+n$ and
$\nu(D(B-3))\ge\min(n,2n-1)\ge1$. The error on adding $3$
has valuation at least one. Consequently
$\Lambda B\equiv D3/3$ and
$\Lambda h\equiv(m-1)D3/3$.

It remains to differentiate the pivot. We can rotate the target to
$\epsilon$ by the integral matrices of Corollary~\ref{cb16:tame}.
Indeed $y_{\omega^2 z}=\omega y_z
\left(\begin{smallmatrix}-1&1\\-1&0\end{smallmatrix}\right)$,
so the ratio of the two coefficients is unchanged if we rotate
the flag with the row. Put $W=2\omega+1$. Then $W^2=-3$ and
$\Lambda W\equiv\tfrac12D3/3$. For $\epsilon=+$ the slope is
$h/(W+(\omega+1)h)$, and for $\epsilon=-$ it is
$-Wh/(1+(\omega+1)h)$. In the first denominator the perturbation
has valuation at least $n$ and derivative valuation at least
$n-1\ge1/2$, using $\nu(D\omega)\ge-1$.
Replacing that denominator by $W$ preserves the logarithmic
derivative modulo $\mathcal O$, since
$\nu(DW)\ge-1/2$ and $n\ge3/2$. The second denominator is a
unit with integral derivative. The two logarithmic derivatives
are therefore $(m-3/2)D3/3$ and $(m-1/2)D3/3$ modulo
$\mathcal O$. Reading the residues proves the stated losses.
\end{proof}

\begin{cor}[Choice of parameters]\label{glob18:opt}
In \eqref{cb16:ineq} the normalized active coefficient of
$\log p$, for $p=2,3$, can be taken to be
\[
 1+\tfrac12\sum_{\epsilon=\pm}S_\epsilon(c_\epsilon,d_\epsilon),
 \qquad d_\epsilon=t_\epsilon-\lambda_\epsilon,\qquad
 c_\epsilon=\min\{t_\epsilon,(1+q k_\epsilon^2)d_\epsilon/2\}
\]
when $q k_\epsilon^2\ge1$ for both signs. For any sign with
$q k_\epsilon^2<1$ use $c_\epsilon=d_\epsilon=0$ instead.
These choices maximize each score within the rectangle of bounds
from Proposition~\ref{glob18:wild} subject to $0\le d\le c$.
They dominate the earlier active scores.
\end{cor}
\begin{proof}
For fixed $c$ the expression $d(2c-d)$ increases up to $d=c$.
Thus below the derivative limit one uses $d=c$, giving a linear
score in $c$. Above that limit $d$ is fixed. For $d>0$ the
derivative in $c$ has the sign of
$k_\epsilon\sqrt{qd/(2c-d)}-1$. This proves the optimization,
including the case $d=0$ by direct evaluation. The earlier
parameter pairs are feasible, including $(m-1,m-2)$ at $2$ for
odd $a$. The correction $2e_v/\log p$ contributes one on the
short branch at $3$ and zero otherwise. Averaging and restoring
$d_p+v_p(2)$ contributes the displayed constant one. The direct
flag criterion gives the result at all these places simultaneously.
\end{proof}

For instance, when $a=7$ the old and new normalized active
coefficients at $3$ are approximately $1.80183$ and $1.89594$
at $q=7/2$. At $a=8$ and the same frequency the improvement
at $3$ is zero. Figure~\ref{glob18:chart} gives the changes in
the weighted sums, so each difference of coefficients has
already been multiplied by $\log p$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.925cm,y=.66cm,font=\sffamily\scriptsize]
\node[anchor=east] at (0,0) {Order $a$};
\foreach \a in {5,...,16} \node at (\a-4.47,0) {\a};
\node[anchor=east] at (0,-1) {$2,\ U\equiv1$};
\node[fill=TealBlue!36,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (0.5300000000000002,-1) {.065};
\node[fill=TealBlue!3,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (1.5300000000000002,-1) {.001};
\node[fill=TealBlue!20,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (2.5300000000000002,-1) {.021};
\node[fill=TealBlue!47,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (3.5300000000000002,-1) {.112};
\node[fill=TealBlue!35,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (4.53,-1) {.062};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (5.53,-1) {0};
\node[fill=TealBlue!44,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (6.53,-1) {.098};
\node[fill=TealBlue!38,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (7.53,-1) {.074};
\node[fill=TealBlue!50,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (8.530000000000001,-1) {.129};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (9.530000000000001,-1) {0};
\node[fill=TealBlue!55,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (10.530000000000001,-1) {.155};
\node[fill=TealBlue!33,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (11.530000000000001,-1) {.055};
\node[anchor=east] at (0,-2) {$2,\ U\equiv3$};
\node[fill=TealBlue!36,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (0.5300000000000002,-2) {.065};
\node[fill=TealBlue!47,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (1.5300000000000002,-2) {.114};
\node[fill=TealBlue!20,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (2.5300000000000002,-2) {.021};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (3.5300000000000002,-2) {0};
\node[fill=TealBlue!35,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (4.53,-2) {.062};
\node[fill=TealBlue!36,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (5.53,-2) {.067};
\node[fill=TealBlue!44,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (6.53,-2) {.098};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (7.53,-2) {0};
\node[fill=TealBlue!50,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (8.530000000000001,-2) {.129};
\node[fill=TealBlue!31,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (9.530000000000001,-2) {.047};
\node[fill=TealBlue!55,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (10.530000000000001,-2) {.155};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (11.530000000000001,-2) {0};
\node[anchor=east] at (0,-3) {$3$};
\node[fill=TealBlue!96,text=white,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (0.5300000000000002,-3) {.468};
\node[fill=TealBlue!78,text=white,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (1.5300000000000002,-3) {.311};
\node[fill=TealBlue!45,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (2.5300000000000002,-3) {.103};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (3.5300000000000002,-3) {0};
\node[fill=TealBlue!52,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (4.53,-3) {.136};
\node[fill=TealBlue!36,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (5.53,-3) {.068};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (6.53,-3) {0};
\node[fill=TealBlue!42,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (7.53,-3) {.089};
\node[fill=TealBlue!31,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (8.530000000000001,-3) {.051};
\node[fill=TealBlue!0,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (9.530000000000001,-3) {0};
\node[fill=TealBlue!36,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (10.530000000000001,-3) {.067};
\node[fill=TealBlue!28,text=black,minimum width=.90cm,minimum height=.60cm,inner sep=.5pt] at (11.530000000000001,-3) {.040};
\end{tikzpicture}
\caption{Additional active gain from Corollary~\ref{glob18:opt}
relative to \eqref{cb16:ineq} at $q=7/2$, by prime and order.
The first two rows give $U=X/(2^aC)$ modulo four. For odd $a$ their
values coincide. Areas have equal size and the tint is proportional
to the square root of the gain. Entries are rounded to three decimals.
}
\label{glob18:chart}
\end{figure}
\subsection{The gain at an even highly full entry}

For the explicit bounds we will use only Theorem~\ref{cb16:local}.
Thus the additional witness construction of
Corollary~\ref{cb16:tame} can be omitted from the numerical
application.

\begin{lem}[Uniform local savings]\label{cb16:table}
For $a\ge a_0$ the entries in the last two columns are strict
lower bounds for $D_{q,2}(a)$ and $D_{q,3}(a)$ respectively.
\[
\begin{array}{c|r|r|r}
 q&a_0&D_{q,2}&D_{q,3}\\\hline
 3.50&8&.472&.373\\
 3.50&9&.487&.392\\
 3.60&7&.452&.346\\
 3.82&6&.419&.292
\end{array}
\]
\end{lem}
\begin{proof}
The function $\sqrt{t^2-1}$ is concave on $[1,\infty)$
since its second derivative is $-(t^2-1)^{-3/2}$ on the
interior. Hence $F_s(t-h)-F_s(t)$ is nondecreasing on
$t\ge1+h$ for each $h\ge0$. This proves monotonicity for
both displayed differences. For explicit rational checks of
the four initial values write
\[
 R_s(m,h)= k_s
   \left(\sqrt{q(m^2-1)}-\sqrt{q((m-h)^2-1)}\right).
\]
Each difference is $1+(2-R_+(m,h_+)-R_-(m,h_-))/(q-1)$,
with $(h_+,h_-)=(1,1)$ or $(3/2,1/2)$. For either
square root of $z$ use the endpoints $i/10^8,(i+1)/10^8$
where $i=\lfloor\sqrt{\lfloor10^{16}z\rfloor}\rfloor$.
Subtract the lower endpoint for the smaller root from the
upper one for the larger root. Use the upper bounds $.964679$ and $.732998$ on $k_+,k_-$,
checked by eighth powers. The resulting upper bounds for
$R_++R_-$ in the two columns, rounded outwards, are respectively
\[
 (3.3177,3.5662),\quad(3.2822,3.5193),\quad
 (3.4235,3.7002),\quad(3.6380,3.9945).
\]
Substitution proves the table.
\end{proof}

To turn the local corrections into a height bound we separate the
dependence of the real term on $A$ from its dependence on $C/A$.

\begin{lem}[Real contribution]\label{pw:arch}
For $A>C$ put $t=C/A$. If $J=A-C$ then
$\mathcal A_{\rm cyc}\le(\log A)/6$. For $J=A+C$ the excess over
$(\log A)/6$ is less than $.04255$, or less than $.0358$
when $t\le19/20$. Also $j(8,3.5)>.43008$ and $B(3.5)<3.6274$.
\end{lem}
\begin{proof}
The excess for the difference is the logarithm of the mean of
$(1+\sqrt{1-t})^{1/3}$ and $(1-\sqrt{1-t})^{1/3}$, at most zero
by concavity. For the sum it is
\[
 \log\left(\frac{(\sqrt{1+t}+1)^{1/3}+(\sqrt{1+t}-1)^{1/3}}{2}\right),
\]
increasing in $t$. Substitution of $1$ and $19/20$ gives the two
bounds. For these evaluations and those of $j,B$, enclose each
positive root between consecutive multiples of $10^{-14}$ by
raising the endpoints to its degree. For $z\ge1$ use $u=(z-1)/(z+1)$
and sum the series for $\log z$ with the geometric tail bound
\[
 0\le\log z-2\sum_{h=0}^{79}\frac{u^{2h+1}}{2h+1}
 \le\frac{2u^{161}}{161(1-u^2)} .
\]
\end{proof}

The two possible positions of the even input give different gains.
A further exchange of the inputs will be useful when $C/A$ is close
to one, where the preceding bound for a sum is least favourable.

\begin{cor}[The even part of the search]\label{cb16:even}
Suppose $A>C\ge1$ are coprime $8$-full integers,
$J\in\{A-C,A+C\}$ is $2$-full and $AC$ is even. Then
\[
 A<2^{99},\qquad M=\max(A,J,C)<2^{100}.
\]
If $v_2(A)>0$ is even the first bound improves to $2^{89}$.
If $v_2(C)>0$ is even it improves to $2^{82}$.
\end{cor}
\begin{proof}
Use $q=3.5$, $j_0=.43008$, $B_0=3.6274$ as in
Lemma~\ref{pw:arch}. The left hand side of \eqref{cb16:ineq} is at least
$.21504\log A+L\log 2$. We give the relevant choices of $L$.
For $2\mid A$ with even order take $L=1$.
If its order $a$ is odd, it is at least nine. Since
$j(9,3.5)>.43865$ by direct squaring or the certificate
of \cite{w15:full}, we can take
\[
 L=.525< .487+\tfrac92(.43865-.43008).
\]
For $2\mid C$ with even order take $L=4/3$ and with odd
order take $L=1/2$ as $c\ge9$. All other adjustments are
nonnegative by the table and $6$-fullness at the inactive odd
primes. The same lower estimate holds on interchanging $A,C$
with the corresponding choices of $L$ for the new orientation.

Set $d=.21504-1/6>0$. If the floor in \eqref{cb16:ineq}
is used, then $.21504\log A\le B_0+9-(2/3+L)\log2$.
For $L\ge1/2$ this gives $\log_2 A<80$. Otherwise the
archimedean calculation of Lemma~\ref{pw:arch}
gives
\[
 \log_2 A\le\frac{B_0+.04255-L\log2}{d\log2}.
\]
At $L=1,4/3,.525,1/2$ the right side is respectively
below $88.781,81.890,98.601,99.117$. This proves the two
stronger assertions and already gives $A<2^{100}$,
$M<2^{101}$ for the entire even part.

For the sharper uniform bound it remains to consider
$v_2(C)$ odd. If $J=A-C$, the term $.04255$ can be
replaced by zero and the bound is below $98$.
If $J=A+C$ and $t=C/A\le19/20$, the increasing expression
of Lemma~\ref{pw:arch} at $t=19/20$ is
below $.0358$. This gives $\log_2 A<98.916$.
If $19/20<t<1$, make $C$ active, hence use $L=.525$.
The archimedean term in this orientation is
\[
 \frac{\log A}{6}
 +\log\frac{(\sqrt{1+t}+\sqrt t)^{1/3}
                 +(\sqrt{1+t}-\sqrt t)^{1/3}}{2}.
\]
The two bases in the numerator have product one.
The half-sum is $(z+1/z)/2$ with increasing
$z=(\sqrt{1+t}+\sqrt t)^{1/3}\ge1$, hence the logarithm is
below $.04255$. Since $\log C>\log A-.0513$, the floor
would give $\log_2 A<81$. The other term gives
\[
 \log_2 A\le
 \frac{B_0+.04255+.21504\cdot.0513-.525\log2}{d\log2}
 <98.930 .
\]
All these comparisons use $.693147<\log2<.693148$,
$\log(20/19)<.0513$ and the same rational root bounds and
logarithm series as in Lemma~\ref{pw:arch}.
Finally $M\le A+C<2A$.
\end{proof}

We can quantify the effect of using the profiles while keeping
the same archimedean envelope and the larger entry active.
In the less precise test with $\rho_p=1$ at every positive
order, the uniform dyadic adjustment for $AC$ even is $1/3$,
by the table and $V_2(8)=1/3$ in that test. Substitution gives
$\log_2 A<102.563$. The first profile gives the uniform
adjustment $1/2$ and $\log_2 A<99.117$ before the change of
orientation. These are comparisons of explicit upper bounds.

The effect of the profile can be isolated at order eight.
For an active dyadic order eight, using only the two depths
decreased by one gives $D_{3.5,2}(8)$ between $.472$ and
$.474$. The zero defect restores a full unit in the
normalization, so the additional saving exceeds $.526\log2$.
For inactive dyadic order eight, replacing $\rho_2(C)$
by the constant one would give $1/3$ in $V_2(8)$,
whereas the profile gives $4/3$. These comparisons keep the
global spectral inequality and its parameter fixed. In this
application the profile test is also computable directly by
the divisibility $p\mid v_p(N)$ and the elementary product
rule. The savings quantify the improvement over the specified
uniform jet estimate. They establish no separation from all
methods using the original spectral inequality.

\section{Simple divisors and the arithmetic derivative}
\label{cb16:extra}

The zero-defect condition of Theorem~\ref{cb16:cut} gives a
family in which even very small orders can be admitted. For a
positive integer $N$ write $\partial N=N\sum_{p\mid N}v_p(N)/p$.
The familiar prime-power criterion for $\gcd(N,\partial N)$
is recorded, for example, in
\cite{r16:oeis}. Directly, at a
prime $p$ every term in the logarithmic derivative except
$v_p(N)/p$ is integral. Consequently
\[
 N\mid\partial N
 \quad\Longleftrightarrow\quad
 p\mid v_p(N)\quad\text{for all }p\mid N
 \quad\Longleftrightarrow\quad
 \mathcal D_{p,1}(N)=0\quad\text{for all }p.
\]
Such integers form the multiplicative monoid generated by the
$p^p$ for primes $p$, including the empty product $1$.

\begin{thm}[An exclusion for integral logarithmic derivatives]
\label{cb16:derivative}
Let $A>C\ge1$ be coprime with $A\mid\partial A$.
Each of $A+C$ and $A-C$ has a simple prime divisor in either
of the following cases.
\begin{enumerate}
\item $C\mid\partial C$.
\item $\gcd(A,6)=1$ and $C$ is $6$-full with the exceptional
orders $2,4$ at $2$, $3$ at $3$, and $5$ at $5$ also allowed.
\end{enumerate}
\end{thm}
\begin{proof}
Suppose one of the two values $J$ is powerful. The inactive
terms $V_p$ are all nonnegative in both cases. Use $q=3.2$ and
put
\[
 j_\infty=\frac{(k_++k_-)\sqrt q-2}{q-1}.
\]
For $p>3$ in the active support, $a=v_p(A)$ is a positive
multiple of $p$, so $a\ge5$. Corollary~\ref{cb16:tame} gives
the full coefficient $a j_\infty/2$ at each such prime. We
check the two small primes separately, keeping $m=a/2$.

If $p=2$ divides $A$, the order $a$ is even.
The argument of Theorem~\ref{cb16:local} at $M_0=m+1$
works down to $m=1$, since $M_0>1$ and both depths equal
$m\ge1$. At $m=1$ the two light tests give normalized
weight one, hence at least $j_\infty$. For $m\ge2$ the
normalized weight exceeds or equals $m j_\infty$ because
\[
 1-\frac{(k_++k_-)\sqrt q}{q-1}
            (m-\sqrt{m^2-1})>0 .
\]
Indeed the parenthesis decreases and at $m=2$ the subtracted
quantity is less than $.39$.

If $p=3$ divides $A$, the order $a$ is a multiple of three.
At $a=3$ take the zero normalized weight of the inactive test
following Theorem~\ref{cb16:local}. At $a\ge6$ the weight is
$1+(F_+(m-3/2)+F_-(m-1/2))/2$. Its difference from
$m j_\infty$ is nondecreasing in $m\ge3$, since
$(\sqrt{t^2-1})'\ge1$ for $t>1$. At $m=3$ this weight
is greater than $1.424$ while $3j_\infty<1.415$.
This proves the required bound at the remaining places.

Write $e=3$ when $v_3(A)=3$ and $e=0$ otherwise. The
cyclic comparison now reads
\[
 \frac{.4713}{2}(\log A-e\log 3)
 \le 3.58+\max\{(\log A)/6+.04255,9-(2/3)\log 2\}.
\]
Here $j_\infty>.4713$, $B(3.2)<3.58$ and $A\ge3^e$.
The real term uses Lemma~\ref{pw:arch}.
For the numerical comparisons one can take
$.964678<k_+<.964679$, $.732997<k_-<.732998$ and the
root and logarithm bounds of Lemma~\ref{cb16:table} and
Lemma~\ref{pw:arch}. Solving the two linear
inequalities separately gives
\[
\begin{array}{c|r|r|r}
 e &\text{first term, bits}&\text{floor, bits}&
           \text{resulting bound}\\\hline
 0&75.762&74.189&A<2^{76}\\
 3&92.005&78.944&A<2^{93}
\end{array}
\]
where each entry in the two middle columns is an upper bound
on $\log_2 A$ on that branch.

The remaining verification uses the integer code
\texttt{check\_powers.cpp}. To reproduce it, generate the monoid
products below $2^{93}$, appending powers of each $p^p$ to
the list already obtained at smaller primes. The last possible
prime is $19$ since $23^{23}>2^{93}$. Unique factorization
proves completeness and uniqueness. In the first case filter
the active list by $A<2^{76}$ or $v_3(A)=3$.
In the second keep just $A<2^{76}$ coprime to six.
For the second inactive list start from one, append primes in
strictly increasing order and at each chosen prime allow all
positive exponents starting at six together with the indicated
exceptions. Omit products at least $2^{76}$. The least positive
allowed prime powers increase with the prime, so one may stop
the loop at the first prime whose least allowed power would
exceed the remaining budget. Every integer is recorded once
at the last prime in its support.

For each pair with $A>C$ and $\gcd(A,C)=1$ test both signs.
Starting with the positive residual $R=J$, visit primes $p$ in
increasing order while $p^5\le R$. At a divisor reject order
one, otherwise remove the whole prime power. At termination
all remaining prime divisors are at least the next prime,
so $R$ has at most four prime factors counted with multiplicity.
The possible nonempty powerful patterns are $(2),(3),(4)$ and
$(2,2)$. Thus the final test accepts exactly a square or a cube,
including one. It suffices to generate primes below $2^{19}$
as $J<2^{94}$ and $(2^{19})^5>2^{94}$. If the list is
exhausted the same conclusion holds. The power tests use
integer bisection with upper endpoints $2^{47}$ and $2^{32}$.
The array of fifth powers, the squarings and cubings and the
initial sixth powers of the trial primes all fit within
$128$ bits. In the inactive enumeration a prime power is
advanced only after a successful size check, so the new power
is less than $2^{76}\cdot2^{19}$. The monoid enumerator tests
by division before multiplying.

The counts below are per case and may overlap. The signs
column counts after the order and coprimality tests.
\[
\begin{array}{c|r|r|r|r}
 \text{case}&\#A&\#C&\text{signs}&\text{powerful values}\\\hline
 1&2098&3905&113208&0\\
 2&29&211120&1129980&0
\end{array}
\]
This contradicts the assumed powerful value in either case.
\end{proof}

For instance, $A=5^5$ and $C=3^3$ already exhibit orders
below eight within the first assertion. The result applies to
coprime products of the generators with arbitrary multiplicities.
Its proof uses the stronger witness estimate in
Corollary~\ref{cb16:tame}. That step has a separate status from
the numerical application in Corollary~\ref{cb16:even}.

The explicit exceptions in Theorem~\ref{cb16:derivative} list
exactly the pairs $p\mid e$ with $0<e<6$. This proves
Theorem~\ref{frontf}.
\section{Scope and open questions}
The fifth-power proof uses distinct inputs at two stages.
The dihedral comparison excludes a rational mark on the reverse
cover. The two Gaussian comparisons then give the preliminary
range for the small cyclotomic factors. These estimates use
\cite[Theorem~3.3]{ASH9} in the form proved there for nonrational
marks. They require no averaged reflection at real marks.

An independent application of the author's Witt estimates
illustrates the distinction between finiteness and a finite
test that can be run. Let $T_0(t)=t$, $T_{i+1}(t)=2^{T_i(t)}$.
If $J$ is powerful, the three entries $J,|y|^5,x^5$ are
pairwise coprime and one is the sum of the other two. They have
multiplicities at least $2,4,5$ in this order. The combined
Witt estimate \texttt{campana245Merged} of \cite{wcount}, using
the counted vanishing theorem of Alp\"oge, Anonymous and Claude,
therefore gives $x^5<T_3(52.017)$. This applies to both signs
and allows $|y|=1$. It gives a finite exceptional set, with an
upper limit far beyond the two searches. For mixed powers with $a,b>1$ apply the same
Witt estimate to $J,a^r,b^s$ in that order. The thresholds
$2,4,5$ still hold and the result bounds the maximum by the
same $T_3(52.017)$. Thus even the exponents are confined to
a finite set, since $\max(r,s)\le\log_2\max(a^r,b^s)$.
This argument uses no mixed-signature exclusion. At exponent
five the signed test verifies the finite part
once Proposition~\ref{hyp:f} and the prime-cube progressions give the cutoff. For $m\ge6$ the
comparison follows from \cite[Theorem~3.3]{ASH9}, and the
cyclic argument uses the spectral theorem and local constructions
of \cite{w15:oai}. Their applications also use the specified
finite checks. For mixed powers, Lemma~\ref{hyp:m}
uses the exclusions at $(4,8)$ and $(5,6)$ separately. Of the
two remaining exponent pairs, $(4,7)$ uses averaged reflection
only for the sum. At $(4,6)$ the exact-power orientation lemma
in \cite{reflection} retains its local and finite inputs.
The output restrictions after the orientation step are
independent of these inputs.

Two questions remain open here. Can
$a^4-b^6>0$ be powerful for odd coprime bases? Can both inputs
of a primitive weak sum be five-full when at least one fails
to be a fifth power? The local test in Proposition~\ref{fronte}
identifies the primes where an additional estimate is needed.
It supplies no height bound at those primes.

\section{Code and reproducibility}
The computational material used here is available in the public
repository \cite{campanacode}. Paths are relative to the root of
that repository at the cited revision of the main branch, unless
a different directory or historical revision is specified. Use
the archived versions of the programs, not the most recent
substitute for a specific search. Run all programs with assertions
enabled. The finite tests use separate programs for signed powers,
prime-cube progressions, squarefree parts and mixed-power
boxes; the rational certificates check the numerical
constants in the corresponding analytic reductions. The
following descriptions identify the computation that supplies
each finite or numerical input, together with its comparison
record. The programs do not establish the general spectral
inequalities.

\paragraph{External input and mixed-power domains}
For the separate finiteness argument,
\path{paper/series/v12/Reproduction/witt/check.py}
compares the three multiplicities and the numerical constant
with the combined declaration in \cite{wcount}. This check
does not execute the external proof. Run it with the path to
the separate checkout at the revision specified in \cite{wcount};
compare \path{paper/series/v12/Reproduction/witt/check.log}.

The mixed-power reduction in Lemma~\ref{hyp:m} is algebraic.
For the finite tests used in its two full-integer cases,
\cite{reflection} reports independent computations in
\path{paper/series/v11/Reproduction/boxes/}.
At $(5,6)$, \path{sweep.py} tests the lower range and uses
\path{domains.py} for the other sixteen tests. At $(4,8)$,
\path{four.py} uses the same output test for both searches.
The logs are \path{boxes.log} and \path{four.log}, respectively. These checks concern the specified domains.
The tests at seven and the exact-power orientation at six
are separate inputs to Corollary~\ref{frontb}.

\paragraph{Signed powers and prime-cube progressions}
For the full signed sieve we ran \path{fifth.py} in
\path{paper/series/v6/Reproduction/gpu/} with Python 3.14,
NumPy and CUDA on a GeForce RTX 3050 Laptop GPU.
The original log is \path{fifth.log}. A second run, recorded in
\path{paper/series/v10/Reproduction/fifth/fifth_gpu.log},
agreed at all three cutoffs in counts and digests. A public entry point
\path{paper/series/v6/Reproduction/gpu/public.py} supplies the
independently checked prime list without requiring the original
PrimeLabCUDA installation. The invocation, environment and
digest conventions are specified in
\path{paper/series/v6/Reproduction/gpu/README.md}.
This entry point still executes the CUDA kernels; it is not a
CPU-only replay.
The direct power tests and the larger prime-cube progressions use
\href{https://github.com/sapinedamo/weak-campana-sums/blob/a2703f9e534b4ec6e1d1228a04b62e448d6cfd17/paper/series/Reproduction/V/check_powers.cpp}{\nolinkurl{paper/series/Reproduction/V/check_powers.cpp}}.
The reference output is
\href{https://github.com/sapinedamo/weak-campana-sums/blob/a2703f9e534b4ec6e1d1228a04b62e448d6cfd17/paper/series/Reproduction/V/replay.log}{\nolinkurl{paper/series/Reproduction/V/replay.log}}.
From that directory, use a compiler with signed and unsigned
$128$-bit integers and leave assertions enabled.
\begin{verbatim}
g++ -O3 -std=c++17 check_powers.cpp -o check
./check | diff -u replay.log -
\end{verbatim}
The program rebuilds the prime supports. The function
\texttt{linear} counts signed positions at $B=7,8,23,24,27$ and
tests fifth powers directly at $B=7,8$. The function \texttt{crt}
checks both prime-cube searches in Section~\ref{integrated:bridge},
including nonprimitive squares as controls. The function
\texttt{higher} tests both signs on all $1\,830\,697$ triples
with $m\ge6$ and $a^m<2^{67}$. The functions \texttt{full}
and \texttt{derivative} regenerate the three input lists below
$2^{72}$ and check the two derivative cases in
Section~\ref{cb16:extra}. Integer comparisons correct the root
estimates in both directions.
\paragraph{Cyclic and dihedral certificates}
For Lemma~\ref{pw:smallq}, run the following commands in
\path{paper/series/v7/Reproduction/cyclic/}. The log records
the ten prime cases separately and the unrestricted case last.
\begin{verbatim}
g++ -O3 -std=c++17 -march=native -fopenmp smallq.cpp -o smallq
./smallq 27 | diff -u smallq.log -
\end{verbatim}

For the real and local certificates of Section~\ref{pw:gauss},
the index calculation of Lemma~\ref{pw:square} and the enlarged
search of Lemma~\ref{pw:smallq}, run the following commands
in \path{paper/series/v10/Reproduction/fifth/}. The rational
checks use the Python standard library. Decimal approximations
in the real table of the log are for display only.
\begin{verbatim}
python3 verify.py | diff -u verify.log -
g++ -O3 -std=c++17 -march=native -fopenmp smallq29.cpp -o smallq29
./smallq29 29 | diff -u smallq29.log -
\end{verbatim}

The script \path{paper/series/v7/Reproduction/cyclic/dihedral.py}
recomputes the rational enclosures in Theorem~\ref{dh:height} using
Python's \texttt{fractions} module. Running \texttt{python3 dihedral.py}
with assertions enabled reproduces \path{dihedral.log}.

\paragraph{Boundary searches}
The exhaustive tests in Lemma~\ref{lem:r5box} and the enlarged
$72$-bit search of Lemma~\ref{r5:common} use \path{paper/series/v7/Reproduction/cyclic/boundary.cpp}.
The arguments specify $k,\ell,b$, with $0,0$ denoting the enlarged class
$\mathcal B_6$. From that directory the following commands regenerate
the input counts, counts by pass, and the complete list of successful pairs.
\begin{verbatim}
g++ -O3 -std=c++17 -fopenmp boundary.cpp -o boundary
for args in '0 0 72' '4 4 56' '4 6 62' '5 10 88' '5 5 68' \
            '5 6 72' '5 9 87' '6 6 72' '6 6 80' '6 7 84'
do ./boundary $args; done | diff -u boundary.log -
\end{verbatim}

\section*{Provenance}
The spectral comparisons and their local constructions are credited
at the points of use. The finite tests used a CPU. The signed fifth powers also have an
independent GPU check at $B=24$. ChatGPT and Codex assisted with the
mathematical synthesis, proof review, programming and typesetting.

\end{document}